\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\cle}{\preccurlyeq}
\newcommand{\cge}{\succcurlyeq}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\Brev}{B_0}

\title[The upper matching conjecture for large orders]{The upper matching conjecture for all but finitely many regular graphs}

\author{Sidhartha Mani}
\author{Pranjal Mittal}
\address{Coresource AI, Inc., San Francisco, CA, USA}
\email[S. Mani]{sid@coresource.ai}
\email[P. Mittal]{pranjal@coresource.ai}


\begin{document}

\begin{abstract}
The upper matching conjecture of Friedland, Krop and Markstr\"om states that, among
$d$-regular graphs on $n$ vertices with $2d\mid n$, the disjoint union of $n/(2d)$ copies of
the complete bipartite graph $K_{d,d}$ has the largest number of matchings of each size $k$.
We prove that there is an absolute constant $n_0$ such that this holds for every $n\ge n_0$,
every $d$ with $2d\mid n$ and every $k$. The graphs are not assumed to be bipartite. The
constant $n_0$ does not depend on $d$, in contrast with the theorem of Davies, Jenssen and
Perkins, which establishes the conjecture for each $d$ when $n$ is larger than a threshold
depending on $d$. Our proof does not give a value for $n_0$, and the conjecture remains open
for the finitely many orders below it. The argument has two parts. In the first we compare
the coefficients of the two matching polynomials by Fourier inversion at a saddle point; the
error is measured against the logarithmic deficit between the two polynomials, which we
control by an exact formula for its derivative. This shows that a counterexample has a
bounded number of components in the extremal graph and leaves a bounded number of vertices
uncovered. In the second part we treat these finitely many remaining regimes as the degree
tends to infinity, by showing that a graph with many near-perfect matchings is close to a
union of complete bipartite graphs and then expanding the number of matchings over the
edges in which the two graphs differ. The theorem has been formally verified in the Lean~4
proof assistant.
\end{abstract}

\maketitle

\section{Introduction}

All graphs in this paper are finite, simple and undirected. A \emph{matching} of a graph $G$
is a set of edges no two of which share a vertex. We write $m_k(G)$ for the number of
matchings with exactly $k$ edges, and
\[
  F_G(z)=\sum_{k\ge0}m_k(G)\,z^k
\]
for the \emph{matching polynomial} of $G$; thus $m_0(G)=1$, $m_1(G)$ is the number of edges,
and $m_k(G)=0$ when $2k$ exceeds the number of vertices. The matching polynomial is
multiplicative over disjoint unions.

Let $d\ge1$ and $r\ge0$ be integers. We write $K_{d,d}$ for the complete bipartite graph with
$d$ vertices on each side and $rK_{d,d}$ for the disjoint union of $r$ copies of it; this is
a $d$-regular graph on $2dr$ vertices. A matching of $K_{d,d}$ with $j$ edges is given by
$j$ vertices on each side and a bijection between them, so that
\begin{equation}\label{eq:block}
  F_{K_{d,d}}(z)=b(z):=\sum_{j=0}^{d}\binom dj^{2}j!\,z^j,
  \qquad
  F_{rK_{d,d}}(z)=b(z)^r .
\end{equation}
Throughout the paper $G$ denotes a $d$-regular graph on $n=2dr$ vertices and
$H=rK_{d,d}$; we put $N=dr=n/2$, the largest possible size of a matching.

\subsection*{Background}

Friedland, Krop and Markstr\"om \cite{FKM08} studied the maximum of $m_k(G)$ over
bipartite regular graphs of a given degree and order. They determined the maximum for
$d=2$, and this led them to the following conjecture.

\begin{conjecture}[Upper matching conjecture]
Let $d\ge1$ and $r\ge1$ be integers and let $G$ be a $d$-regular graph on $2dr$ vertices.
Then $m_k(G)\le m_k(rK_{d,d})$ for every $k$.
\end{conjecture}

In \cite{FKM08} the conjecture is the displayed equation (1.4) of the introduction, where it
is stated for bipartite regular graphs; the inequality for regular graphs that are not
bipartite is conjectured in the same passage. The bipartite form is restated as
Conjecture~7.1 in \cite{FKLM08}, with the remark that the bipartite assumption can plausibly
be dropped. The form given above, for all regular graphs, is Conjecture~1.2 of Carroll,
Galvin and Tetali \cite{CGT09} and Conjecture~2 of Davies, Jenssen and Perkins \cite{DJP21}.
The conjecture for independent sets in place of matchings, with the same extremal graph, is
due to Kahn \cite{Kah01}.

\subsection*{What was known}

For $k=N$ the conjecture concerns perfect matchings. For bipartite graphs it follows from
Br\`egman's theorem on permanents \cite{Bre73}, as noted in \cite{FKM08}; for general graphs
it follows from the bound $\prod_v(d_v!)^{1/(2d_v)}$ for the number of perfect matchings of a
graph with degrees $d_v$, which is due to Kahn and Lov\'asz (unpublished) and for which
proofs were published by Friedland \cite{Fri08}, Alon and Friedland \cite{AF08} and Cutler
and Radcliffe \cite{CR11}. The case $d=2$ was proved in \cite[Theorem~2.2]{FKM08}, and the
case $k\le4$ for bipartite graphs in \cite[Corollary~8.3]{FKM08}.

For general $d$ and $k$, Carroll, Galvin and Tetali \cite[Theorem~1.3]{CGT09} and Ilinca and
Kahn \cite[Theorem~1.2]{IK13} proved upper bounds for $\log m_k(G)$ by entropy methods; the
bound of \cite{IK13} agrees with $\log m_k(H)$ up to an error of the form $o_d(1)\,n$, where
$o_d(1)\to0$ as $d\to\infty$. Davies, Jenssen, Perkins and Roberts
\cite[Theorem~3]{DJPR17} proved that the edge occupancy fraction
$xF_G'(x)/(|E(G)|F_G(x))$ of a $d$-regular graph is at most that of $K_{d,d}$ for every
$x>0$. This implies $F_G(x)\le F_H(x)$ for every $x>0$. They also proved
\cite[Theorem~4]{DJPR17} that
\begin{equation}\label{eq:djpr}
  m_k(G)\le 2\sqrt n\; m_k(H)
\end{equation}
for all $d$, $n$ and $k$. The same four authors then proved
\cite[Theorem~5]{DJPR18} that $m_k(G)\le m_k(H)$ when $k>\eps n$ and $n\ge N(d,\eps)$.
Finally, Davies, Jenssen and Perkins \cite[Theorem~3]{DJP21} proved the conjecture for large
graphs of each fixed degree: for every $d\ge2$ there is $N(d)$ such that
$m_k(G)\le m_k(H)$ for all $n\ge N(d)$ divisible by $2d$, all $d$-regular graphs $G$ on $n$
vertices and all $k$, with strict inequality for $4\le k\le n/2$ when $G$ is not isomorphic
to $H$. Their proof combines a cluster expansion for $k\le\eps(d)n$ with the stability
theorem of \cite{DJPR18} for the remaining sizes; no bound for the threshold $N(d)$ is
given. In particular these results do not apply when the degree grows with the number of
vertices, for instance when $n=2d$ or $n=4d$, and to our knowledge no previous result gives
the conjecture for all sufficiently large $n$ with a threshold that does not depend on $d$.

The theorem of \cite{DJP21} also contains the corresponding statement for independent sets.
For independent sets the conjecture of Kahn has since been proved for all $d$ and $r$ in
\cite{MM26}, by an induction on the number of vertices. As noted in \cite{MM26}, the
direct analogue for matchings of the statement proved there by induction is false. The
present paper does not use \cite{MM26}.

\subsection*{The result}

\begin{theorem}\label{thm:main}
There is an absolute constant $n_0$ with the following property. Let $n\ge n_0$, let $d\ge1$
be an integer such that $2d$ divides $n$, and let $G$ be a $d$-regular graph on $n$ vertices.
Then, for every integer $k\ge0$,
\[
  m_k(G)\le m_k\bigl(\tfrac{n}{2d}K_{d,d}\bigr).
\]
\end{theorem}

The graph $G$ is not assumed to be bipartite. The constant $n_0$ is the same for all
degrees: the theorem covers every pair $(d,n)$ with $2d\mid n$ and $n\ge n_0$, including
the dense graphs with $n=2d,4d,\dots$. Theorem~\ref{thm:main} is thus the upper matching
conjecture for all but finitely many orders $n$, and hence for all but finitely many graphs
up to isomorphism. It does not prove the conjecture. Two limitations should be stated
plainly. First, the constant $n_0$ is not effective: several steps of the proof argue by
contradiction along sequences of graphs, and no explicit value of $n_0$ can be extracted
from them. Second, for $n<n_0$ the conjecture remains open, apart from the cases listed
above. Compared with
\eqref{eq:djpr}, the theorem removes the factor $2\sqrt n$ when $n\ge n_0$; compared with
\cite[Theorem~3]{DJP21}, it replaces the threshold $N(d)$ by an absolute constant, but it
does not give the strict inequalities proved there.

\subsection*{Method}

Write $L=N-k$ for the number of \emph{vacancies} of a matching of size $k$; such a matching
leaves $2L$ vertices uncovered. The proof of Theorem~\ref{thm:main} shows that a violation
of the conjecture is confined in two steps:
\begin{equation}\label{eq:plan}
  m_k(G)>m_k(H)\quad\Longrightarrow\quad
  \begin{cases}
    1\le r\le C_*\ \text{and}\ 1\le L\le C_* &\text{for an absolute constant } C_*,\\
    d<d_0(r,L) &\text{for a function } d_0 \text{ of } r \text{ and } L.
  \end{cases}
\end{equation}
Since only finitely many pairs $(r,L)$ survive the first step, the two together bound
$n=2dr$.

The starting point of the first step is the comparison of $F_G$ and $F_H$ at a positive
argument. In Section~\ref{sec:prelim} we prove that the polynomial
$r\,b'F_G-b\,F_G'$ has nonnegative coefficients (Proposition~\ref{prop:oneblock}). For a
positive argument this is the theorem of Davies, Jenssen, Perkins and Roberts on the
occupancy fraction mentioned above; what we need from our proof is an exact formula for the
polynomial, as a sum over matchings of $G$ of nonnegative terms that measure how far the
neighbourhoods of the two ends of a matching edge are from being matched alike. It follows
that the \emph{deficit} $D(x)=\log\bigl(F_H(x)/F_G(x)\bigr)$ is nonnegative and
nondecreasing for $x\ge0$. An inequality between polynomials at positive arguments does not
give an inequality between coefficients. To pass to coefficients we use the theorem of
Heilmann and Lieb \cite{HL72} that matching polynomials have real roots: under the
probability measure on matchings with weights proportional to $x^{|M|}$, the size of the
matching is then a sum of independent indicator variables, in $G$ and in $H$. Choosing $x$
so that the mean size in $H$ is $k$, we write $m_k(H)-m_k(G)$ as the main term
$(F_H(x)-F_G(x))\,x^{-k}$ times the probability of size $k$ in $H$, minus an error given by
a Fourier integral of the difference of the two characteristic functions. The work of
Section~\ref{sec:interior} is to bound this error by a small multiple of the main term. When
the deficit is at least an inverse power of $\min(k,N-k)$, this follows from an analytic
continuation of the deficit to a neighbourhood of $x$ and from the decay of the
characteristic functions. When the activity $x$ is at most a small constant multiple of
$1/d$, it follows from an expansion of
$\log F_H-\log F_G$ in terms of the numbers of triangles and of paths with three edges which
are not closed by an edge. In the remaining range a small deficit forces, through the
exact formula, the graph $G$ to be obtained from $H$ by changing a number of edges which is
small compared with $d$, and then the difference of the two polynomials can be expanded
over the changed edges, with a positive leading term. In Section~\ref{sec:few} the same
scheme, with the local limit theorem replaced by a Poisson approximation for the number of
vacancies, is extended to a bounded number of vacancies provided that the number $r$ of
blocks is large; together with a direct treatment of bounded $k$ this gives the first line
of \eqref{eq:plan} (Corollary~\ref{cor:localization}).

The second step, in Section~\ref{sec:fixed}, concerns fixed $r$ and $L$ and $d\to\infty$,
where $m_k(H)$ is of order $(d!)^rd^{L}$ and the Fourier method no longer applies. We show
first that a $d$-regular graph $G$ with at least a constant multiple of this number of
matchings of size $k$ has a partition of its vertices into $2r$ classes of size $d+O(1)$,
each with a partner class, such that all but $O(d)$ edges of $G$ join a class to its
partner (Lemma~\ref{lem:partition}); a class which is its own partner is excluded
afterwards by a direct count. This is proved by an entropy argument for the number of
permutations supported on a graph, which refines the proof of the bound of Kahn and
Lov\'asz and gives control of the spectrum of the adjacency matrix. For graphs with such a
partition, we expand $m_k(G)$ over the matchings contained in the set of changed edges and
compute the terms asymptotically. If the number of edges of $G$ which do not join partner classes is at least $\eta d$, the
resulting series is smaller than its value for $H$ by a positive constant; if it is smaller
than $\eta d$, a first-order analysis gives $m_k(G)\le m_k(H)$ directly. This gives the
second line of \eqref{eq:plan} (Theorem~\ref{thm:fixed}), and Theorem~\ref{thm:main} follows
in Section~\ref{sec:conclusion}.

Theorem~\ref{thm:main} has been formally verified in Lean~4 with Mathlib; see
Section~\ref{sec:conclusion}.

\subsection*{Outline}

Section~\ref{sec:prelim} contains the preliminaries: the cases $k\le2$ and $k=N$, the
factorization of the matching polynomial, and the coefficientwise inequality for
$r\,b'F_G-b\,F_G'$. Section~\ref{sec:interior} proves the conjecture when $k$ and $N-k$ are
both larger than an absolute constant. Section~\ref{sec:few} treats bounded $k$ and bounded
$N-k$ with many blocks, and deduces the localization of violations.
Section~\ref{sec:fixed} treats fixed $r$ and $N-k$. Section~\ref{sec:conclusion} completes
the proof and discusses what remains open.

\subsection*{Notation}

We write $[z^j]P$ for the coefficient of $z^j$ in a polynomial or power series $P$. For
polynomials $P,Q$ with rational coefficients, $P\cle Q$ and $Q\cge P$ mean that every
coefficient of $Q-P$ is nonnegative. Logarithms are natural. For a graph $A$ we write $V(A)$ and $E(A)$ for
its sets of vertices and edges, $u\sim v$ for adjacency, and $A-S$ for the graph obtained by
deleting a set $S$ of vertices. The indicator of an event or condition $\mathcal A$ is
written $\one_{\mathcal A}$. The letters $G$, $H$, $d$, $r$, $n$, $N$ keep the meaning
given above, and so does the polynomial $b$ in
Sections~\ref{sec:prelim}--\ref{sec:few}; it does not occur in Section~\ref{sec:fixed}. The
letters $c$ and $C$, with or without indices or primes, denote constants. They are absolute
unless their dependence on parameters is indicated, and unless stated otherwise each of them
is fixed within the statement or the proof in which it is introduced.

\section{Preliminaries}\label{sec:prelim}

Recall that $G$ is a $d$-regular graph on $2N=2dr$ vertices and $H=rK_{d,d}$. If $r=0$ both
graphs are empty, and if $d=1$ both consist of $r$ disjoint edges; in these cases
$F_G=F_H$.

\subsection{The smallest sizes}

\begin{lemma}\label{lem:low}
For $k\le2$ we have $m_k(G)=m_k(H)$. More precisely,
\[
  m_0(G)=1,\qquad m_1(G)=Nd,\qquad m_2(G)=\binom{Nd}{2}-2N\binom d2 .
\]
\end{lemma}

\begin{proof}
The empty set is the only matching without edges, and a matching with one edge is an edge.
The graph $G$ has $Nd$ edges, because its $2N$ degrees add up to $2Nd$. A pair of distinct
edges fails to be a matching exactly when the two edges share a vertex; they then share
exactly one vertex, so that the number of such pairs is the number of choices of a vertex
and of two edges at it, which is $2N\binom d2$. The three values depend only on $N$ and $d$,
and $H$ is also $d$-regular on $2N$ vertices.
\end{proof}

\subsection{Perfect matchings}

\begin{proposition}\label{prop:perfect}
We have $m_N(G)\le (d!)^r=m_N(H)$.
\end{proposition}

The equality for $H$ holds because a perfect matching of $H$ consists of a perfect matching
of each of its $r$ blocks, and a perfect matching of $K_{d,d}$ is a bijection between the
two sides. The inequality is the case of regular graphs of the bound of Kahn and
Lov\'asz mentioned in the introduction. The proof below is the one of Alon and Friedland
\cite{AF08}, who deduce the bound from Br\`egman's theorem \cite{Bre73} through the first
inequality in \eqref{eq:pmsq}; we include a proof of the bound for permanents, which is the
second inequality in \eqref{eq:pmsq}, by entropy (for entropy proofs of these theorems see
\cite{Rad97,CR11}), because both steps will be used again, in a quantitative form, in
Section~\ref{sec:fixed}.

\begin{proof}
Let $A$ be a graph on a finite set $V$ of $2k$ vertices with all degrees $d_v\ge1$. Call a
permutation $\sigma$ of $V$ \emph{supported} on $A$ if $\sigma(v)\sim v$ for every $v$, and
let $P$ be the number of supported permutations. We prove
\begin{equation}\label{eq:pmsq}
  m_k(A)^2\le P
  \qquad\text{and}\qquad
  P\le\prod_{v\in V}(d_v!)^{1/d_v}.
\end{equation}
For $A=G$, $k=N$ and $d_v=d$ this gives $m_N(G)^2\le (d!)^{2N/d}=(d!)^{2r}$, which is the
proposition.

For the first inequality, let $(M_1,M_2)$ be an ordered pair of perfect matchings of $A$.
The multiset $U=M_1+M_2$ is a $2$-regular multigraph on $V$: its components are doubled
edges, where $M_1$ and $M_2$ agree, and cycles of even length at least $4$ whose edges
alternate between $M_1$ and $M_2$. Let $U$ be a multigraph which arises in this way, and
let $q$ be the number of its cycles. There are exactly $2^q$ ordered pairs of perfect
matchings with sum $U$: both matchings of such a pair contain every doubled edge, and on
each cycle each of them contains one of the two alternating classes of edges, the two
matchings taking different classes. On the other hand, every permutation $\sigma$ of $V$
without fixed points determines the multiset $U_\sigma=\{v\sigma(v):v\in V\}$ of $2k$ pairs,
in which every vertex $v$ lies on the two pairs $v\sigma(v)$ and $\sigma^{-1}(v)v$. The
equality $U_\sigma=U$ holds for exactly $2^q$ permutations: $\sigma$ must exchange the two
ends of every doubled edge; on a cycle of $U$ it must map every vertex to one of its two
neighbours on the cycle, and since every edge of the cycle occurs only once in $U$, we
have $\sigma(\sigma(v))\ne v$ there, so that $\sigma$ moves all vertices of the cycle one
step in one of the two directions; conversely each of these $2^q$ choices gives a
permutation with $U_\sigma=U$. These permutations are supported, since the edges of $U$ are
edges of $A$, and permutations with different multisets are different. Summing over $U$
gives $m_k(A)^2\le P$.

For the second inequality we may assume $P>0$. We use three standard facts about the
entropy of random variables with finitely many values. A variable which is uniformly
distributed on a set of $P$ elements has entropy $\log P$. The entropy of a tuple
$(X_1,\dots,X_\ell)$ is the sum over $i$ of the conditional entropies of $X_i$ given
$(X_1,\dots,X_{i-1})$. If on every event $\{Y=y\}$ of positive probability the variable $X$
takes at most $s(y)$ different values, then the conditional entropy of $X$ given $Y$ is at
most $\E\log s(Y)$.

Let $\pi=(\pi_1,\dots,\pi_{2k})$ be an ordering of $V$. For a supported permutation $\tau$
and a vertex $v=\pi_i$ let $s_v(\tau,\pi)$ be the number of neighbours of $v$ which are not
among $\tau(\pi_1),\dots,\tau(\pi_{i-1})$. This number is determined by $\pi$ and by the
values $\tau(\pi_1),\dots,\tau(\pi_{i-1})$, and $\tau(\pi_i)$ is one of the neighbours which
are counted, because $\tau$ is supported and injective. Now let $\sigma$ be a supported
permutation chosen uniformly at random. It is determined by the tuple
$(\sigma(\pi_1),\dots,\sigma(\pi_{2k}))$, so the three facts, applied with
$X_i=\sigma(\pi_i)$, give
\[
  \log P\le\sum_{v\in V}\E_\sigma\log s_v(\sigma,\pi) .
\]
This holds for every ordering $\pi$, and therefore also on average over the $(2k)!$
orderings: if $\pi$ is a uniformly random ordering, then
$\log P\le\sum_{v}\E_\sigma\E_\pi\log s_v(\sigma,\pi)$. Now fix a supported permutation
$\tau$ and a vertex $v$, and let $T$ be the set of the vertices $u$ such that $\tau(u)$ is a
neighbour of $v$. The set $T$ has $d_v$ elements, and $v\in T$ because $\tau$ is supported.
The neighbour $\tau(u)$ of $v$ is counted in $s_v(\tau,\pi)$ exactly when $u$ does not
precede $v$ in $\pi$. Hence $s_v(\tau,\pi)=d_v-j+1$ if $v$ is the $j$-th element of $T$ in
the ordering $\pi$. In a uniformly random ordering of $V$ the position $j$ of $v$ among the
$d_v$ elements of $T$ is uniform, so $s_v(\tau,\pi)$ is uniform on $\{1,\dots,d_v\}$ and
\[
  \E_\pi\log s_v(\tau,\pi)=\frac1{d_v}\sum_{j=1}^{d_v}\log j=\frac{\log(d_v!)}{d_v}.
\]
This gives $\log P\le\sum_v\log(d_v!)/d_v$, the second inequality of \eqref{eq:pmsq}.
\end{proof}

\subsection{Real factors}

The next lemma is the theorem of Heilmann and Lieb \cite{HL72} on the zeros of the
matching polynomial, together with a bound on the zeros in terms of the maximum degree. We
give the short proof.

\begin{lemma}\label{lem:roots}
Let $d\ge1$ and $\ell\ge0$ be integers, and let $A$ be a graph with at most $2\ell$ vertices
and all degrees at most $d$. Then there are real numbers $0\le x_1,\dots,x_\ell\le d^2$ such
that
\[
  F_A(z)=\prod_{i=1}^{\ell}(1+x_iz).
\]
In particular this holds with $\ell=N$ for $A=G$ and for $A=H$, and with $\ell=d$ for
$A=K_{d,d}$.
\end{lemma}

\begin{proof}
For a graph $A$ put $\Psi_A(y)=\sum_{j\ge0}(-1)^jm_j(A)\,y^{|V(A)|-2j}$, a monic polynomial
of degree $|V(A)|$ with real coefficients; for the graph without vertices, $\Psi_A=1$. Let
$v$ be a vertex of $A$. Sorting the matchings of $A$ according to whether $v$ is uncovered
or covered by an edge $vw$ gives $m_j(A)=m_j(A-v)+\sum_{w\sim v}m_{j-1}(A-v-w)$, and
therefore
\begin{equation}\label{eq:psi}
  \Psi_A(y)=y\,\Psi_{A-v}(y)-\sum_{w\sim v}\Psi_{A-v-w}(y).
\end{equation}

Let $y$ be a complex number with $\im y>0$. We show that, for every graph $A$,
\begin{equation}\label{eq:psi-upper}
  \Psi_A(y)\ne0,\qquad\text{and}\qquad
  \im\frac{\Psi_A(y)}{\Psi_{A-v}(y)}\ge\im y\quad\text{for every vertex $v$ of $A$.}
\end{equation}
We use induction on the number of vertices. For the graph without vertices the first
assertion holds and the second is empty. Let $A$ have at least one vertex, assume
\eqref{eq:psi-upper} for all graphs with fewer vertices, and let $v$ be a vertex of $A$. By
the induction hypothesis for $A-v$ and for the graphs $A-v-w$, the numbers $\Psi_{A-v}(y)$
and $\Psi_{A-v-w}(y)$ are different from zero, and for each neighbour $w$ of $v$ the number
$\Psi_{A-v}(y)/\Psi_{A-v-w}(y)$ has imaginary part at least $\im y>0$, so that its inverse
has negative imaginary part. Dividing \eqref{eq:psi} by $\Psi_{A-v}(y)$ we obtain
\[
  \im\frac{\Psi_A(y)}{\Psi_{A-v}(y)}
  =\im y-\sum_{w\sim v}\im\frac{\Psi_{A-v-w}(y)}{\Psi_{A-v}(y)}\ge\im y>0,
\]
and in particular $\Psi_A(y)\ne0$. This proves \eqref{eq:psi-upper}. Since $\Psi_A$ has
real coefficients, it has no zero with $\im y<0$ either: all its zeros are real.

Next let $y>d$ be real. We show that, for every graph $A$ with all degrees at most $d$,
\[
  \Psi_A(y)>0,\qquad\text{and}\qquad
  \frac{\Psi_A(y)}{\Psi_{A-v}(y)}\ge y-\deg_A(v)\quad\text{for every vertex $v$ of $A$,}
\]
again by induction on the number of vertices; the graphs $A-v$ and $A-v-w$ also have all
degrees at most $d$. Let $v$ be a vertex of $A$. By the induction hypothesis,
$\Psi_{A-v}(y)>0$ and $\Psi_{A-v-w}(y)>0$ for every neighbour $w$ of $v$. Such a neighbour
has degree at most $d-1$ in $A-v$, so the induction hypothesis for $A-v$ and its vertex $w$
gives $\Psi_{A-v}(y)/\Psi_{A-v-w}(y)\ge y-(d-1)>1$. Thus each of the $\deg_A(v)$ quotients
$\Psi_{A-v-w}(y)/\Psi_{A-v}(y)$ is less than $1$, and \eqref{eq:psi} divided by
$\Psi_{A-v}(y)$ gives $\Psi_A(y)/\Psi_{A-v}(y)\ge y-\deg_A(v)>0$; in particular
$\Psi_A(y)>0$.

Now let $A$ be as in the lemma. By the last paragraph $\Psi_A$ has no zero in $(d,\infty)$,
and since $\Psi_A(-y)=(-1)^{|V(A)|}\Psi_A(y)$ it has no zero in $(-\infty,-d)$. Hence all
complex zeros of $\Psi_A$ are real and lie in $[-d,d]$. Let $s$ be the largest size of a
matching of $A$, so that $2s\le|V(A)|\le2\ell$, and put
$Q(u)=\sum_{j=0}^{s}(-1)^jm_j(A)\,u^{s-j}$. Then $Q$ is a monic polynomial of degree $s$
with $Q(0)=(-1)^sm_s(A)\ne0$, and
\[
  \Psi_A(y)=y^{|V(A)|-2s}\,Q(y^2),\qquad F_A(z)=(-z)^s\,Q(-1/z)\quad(z\ne0).
\]
If $u$ is a complex zero of $Q$ and $y$ is a complex number with $y^2=u$, then $y\ne0$ and
$\Psi_A(y)=0$, so $y$ is real with $0<|y|\le d$, and $0<u\le d^2$. Therefore
$Q(u)=\prod_{i=1}^{s}(u-x_i)$ with $0<x_i\le d^2$, and
$F_A(z)=(-z)^s\prod_{i=1}^{s}(-1/z-x_i)=\prod_{i=1}^{s}(1+x_iz)$. We put $x_i=0$ for
$s<i\le\ell$. Finally, $G$ and $H$ are $d$-regular graphs with $2N$ vertices, and $K_{d,d}$
is a $d$-regular graph with $2d$ vertices.
\end{proof}

The number of nonzero $x_i$ in Lemma~\ref{lem:roots} is the degree of $F_A$, which is the
largest size of a matching of $A$; thus all $x_i$ are positive for $A=K_{d,d}$ with
$\ell=d$, and for $A=H$ with $\ell=N$.

Lemma~\ref{lem:roots} has the following probabilistic meaning, which we use constantly. Let
$x>0$ and let $M$ be a random matching of $A$ with $\Pr(M=M_0)=x^{|M_0|}/F_A(x)$. Then
$\E t^{|M|}=F_A(xt)/F_A(x)=\prod_i\bigl(1-p_i+p_it\bigr)$ with $p_i=x_ix/(1+x_ix)$, so that
the size $|M|$ has the distribution of a sum of $\ell$ independent indicator variables with
success probabilities $p_i\in[0,1)$. This is a statement about the distribution of $|M|$
only; the events that given edges belong to $M$ are not independent.

\subsection{The one-block inequality}

In this subsection $x$ is the variable of all polynomials. For integers $a,c\ge0$ let
\[
  \mu_{a,c}(x)=\sum_{j\ge0}\binom aj\binom cj j!\,x^j
\]
be the matching polynomial of the complete bipartite graph $K_{a,c}$; thus $b=\mu_{d,d}$.
Sorting the matchings of $K_{a+1,c}$ according to the partner, if any, of one vertex on the
first side gives
\begin{equation}\label{eq:mu-rec}
  \mu_{a+1,c}=\mu_{a,c}+c\,x\,\mu_{a,c-1}\qquad(a\ge0,\ c\ge0),
\end{equation}
where the last term is omitted for $c=0$, and $\mu_{a,c}=\mu_{c,a}$. We put
\begin{equation}\label{eq:betagamma}
  \beta=\frac{b'}{d}=d\,\mu_{d-1,d-1},\qquad \gamma=b-x\beta=\mu_{d,d-1}.
\end{equation}
Here the formula for $b'$ holds because $b'(x)=\sum_M|M|x^{|M|-1}$ counts the pairs of an
edge of $K_{d,d}$ and a matching of the graph $K_{d-1,d-1}$ which remains when its ends are
deleted, and the formula for $\gamma$ is \eqref{eq:mu-rec} for $\mu_{d,d}$.

For a matching $M$ of $G$ we call a vertex \emph{free} if it is not covered by $M$, and for
a vertex $v$ we let $c_M(v)$ be the number of free neighbours of $v$. For an edge
$uv\in M$ we let $t_M(u,v)$ be the number of free common neighbours of $u$ and $v$. We
write $F=F_G$.

\begin{lemma}\label{lem:exchange}
The following identities hold, where the sums run over all matchings $M$ of $G$ and all
vertices $w$ that are free in $M$:
\begin{equation}\label{eq:freesums}
  \sum_{M}\sum_{w}x^{|M|}=2NF-2xF',
  \qquad
  \sum_{M}\sum_{w}c_M(w)\,x^{|M|}=2F'.
\end{equation}
Moreover, let $f_0,\dots,f_{d-1}$ be polynomials with rational coefficients and put
$z_j=f_{j-1}-f_j$ for $1\le j\le d-1$. Then
\begin{multline}\label{eq:exchange}
  \sum_{M}\sum_{w}x^{|M|}\Bigl((d-c_M(w))\,f_{c_M(w)}-x\,c_M(w)(c_M(w)-1)\,f_{c_M(w)-1}\Bigr)\\
  =\sum_{M}x^{|M|}\sum_{uv\in M}\Bigl(\bigl(c_M(u)-c_M(v)\bigr)\bigl(f_{c_M(v)}-f_{c_M(u)}\bigr)
    +t_M(u,v)\bigl(z_{c_M(u)}+z_{c_M(v)}\bigr)\Bigr),
\end{multline}
where products with a factor zero are omitted; thus $f_d$, $f_{-1}$ and $z_0$ do not occur,
because $c_M(u)\le d-1$ and $c_M(v)\le d-1$ for an edge $uv\in M$, and $c_M(u)\ge1$ and
$c_M(v)\ge1$ if $t_M(u,v)>0$. In particular, if $z_j\cge0$ for $1\le j\le d-1$, then the
polynomial \eqref{eq:exchange} has nonnegative coefficients.
\end{lemma}

\begin{proof}
A matching with $j$ edges has $2N-2j$ free vertices, which gives the first identity of
\eqref{eq:freesums}. The second sum counts triples $(M,w,w')$ with $w,w'$ free and adjacent.
Such triples correspond to pairs of a matching $M'=M\cup\{ww'\}$, with $|M'|=|M|+1$, and an
orientation of one of its edges, and $\sum_{M'}2|M'|x^{|M'|-1}=2F'$.

For \eqref{eq:exchange}, call a triple $(M,u,w)$ \emph{admissible} if $u$ is covered by $M$,
$w$ is free, and $u\sim w$. For an admissible triple, $c_M(w)\le d-1$ because $u$ is a
covered neighbour of $w$, and $c_M(u)\le d-1$ because the partner of $u$ is a covered
neighbour of $u$. Since $G$ is $d$-regular, a free vertex $w$ has $d-c_M(w)$ covered
neighbours, so
\[
  \sum_M\sum_wx^{|M|}(d-c_M(w))f_{c_M(w)}=\sum_{(M,u,w)}x^{|M|}f_{c_M(w)},
\]
the sum on the right being over admissible triples. Next, for a matching $M$ and a free
vertex $w$, the number $c_M(w)(c_M(w)-1)$ counts ordered pairs $(w_1,w_2)$ of distinct free
neighbours of $w$. Put $M'=M\cup\{ww_1\}$. Then $(M',w,w_2)$ is admissible, $|M'|=|M|+1$,
and $c_{M'}(w)=c_M(w)-1$; conversely every admissible triple $(M',u,w_2)$ arises exactly
once in this way, with $w=u$ and $w_1$ the partner of $u$. Hence
\[
  \sum_M\sum_wx^{|M|+1}c_M(w)(c_M(w)-1)f_{c_M(w)-1}=\sum_{(M,u,w)}x^{|M|}f_{c_M(u)},
\]
and the left side of \eqref{eq:exchange} equals
$\sum_{(M,u,w)}x^{|M|}\bigl(f_{c_M(w)}-f_{c_M(u)}\bigr)$.

Now let $(M,u,w)$ be admissible, let $v$ be the partner of $u$, and put
$M^*=(M\setminus\{uv\})\cup\{uw\}$. Then $(M^*,u,v)$ is admissible, $|M^*|=|M|$, and the map
$(M,u,w)\mapsto(M^*,u,v)$ is an involution of the set of admissible triples. The free
vertices of $M^*$ are those of $M$ with $w$ replaced by $v$, so that
$c_{M^*}(v)=c_M(v)-\one_{v\sim w}$. Applying the involution to the terms $f_{c_M(w)}$ we get
\[
  \sum_{(M,u,w)}x^{|M|}\bigl(f_{c_M(w)}-f_{c_M(u)}\bigr)
  =\sum_{(M,u,w)}x^{|M|}\bigl(f_{c_M(v)-\one_{v\sim w}}-f_{c_M(u)}\bigr),
\]
where $v$ denotes the partner of $u$ in $M$. If $v\sim w$ then $w$ is a free neighbour of
$v$, so that $1\le c_M(v)\le d-1$, and we have
$f_{c-1}-f_{c'}=(f_c-f_{c'})+z_c$ for $1\le c\le d-1$. For a fixed matching $M$ and a fixed
covered vertex $u$
with partner $v$ there are $c_M(u)$ admissible triples, and $t_M(u,v)$ of them have
$v\sim w$. The sum is therefore
\[
  \sum_Mx^{|M|}\sum_{u}\Bigl(c_M(u)\bigl(f_{c_M(v)}-f_{c_M(u)}\bigr)+t_M(u,v)\,z_{c_M(v)}\Bigr),
\]
the inner sum being over the covered vertices $u$. Adding the contributions of the two ends
of each edge $uv\in M$ gives \eqref{eq:exchange}. If all $z_j\cge0$, then
$f_i-f_j=z_{i+1}+\dots+z_j\cge0$ for $0\le i\le j\le d-1$; hence
$(c-c')(f_{c'}-f_c)\cge0$ for all $0\le c,c'\le d-1$, and both terms on the right of
\eqref{eq:exchange} have nonnegative coefficients.
\end{proof}

\begin{lemma}\label{lem:dual}
For every $d\ge1$ there are polynomials $f_0,\dots,f_{d-1}$ with rational
coefficients such that
\begin{align}
  (d-i)\,f_i-x\,i(i-1)\,f_{i-1}&=\beta-i\gamma\qquad(0\le i\le d),\label{eq:dual}\\
  f_{j-1}-f_j&\cge0\qquad(1\le j\le d-1).\label{eq:dualmono}
\end{align}
In \eqref{eq:dual} the terms containing $f_{-1}$ or $f_d$ have the coefficient zero and are
omitted.
\end{lemma}

\begin{proof}
Put $\nu_a=\mu_{a,a-1}$ for $a\ge1$ and $\nu_0=1$. By \eqref{eq:mu-rec} and the symmetry of
$\mu$,
\begin{equation}\label{eq:mu3}
  \mu_{a+1,a}=\mu_{a,a}+a\,x\,\nu_a,\qquad
  \mu_{a,a}=\nu_a+a\,x\,\mu_{a-1,a-1},\qquad
  \nu_a=\mu_{a-1,a-1}+(a-1)\,x\,\nu_{a-1},
\end{equation}
the first for $a\ge0$ and the other two for $a\ge1$. For integers $s,a\ge0$ define
\[
  \varphi_s(a)=\sum_{t=0}^{\min(s,a)}s(s-1)\cdots(s-t+1)\,x^t\,\nu_{a-t},
\]
where the product of the $t$ factors $s(s-1)\cdots(s-t+1)$ is $1$ for $t=0$. Thus
$\varphi_0(a)=\nu_a$, and $\varphi_{s+1}(a)=\nu_a+(s+1)\,x\,\varphi_s(a-1)$ for $a\ge1$, as
one sees by separating the term with $t=0$. We claim that for all
integers $s,\delta\ge0$, with $a=s+\delta$,
\begin{equation}\label{eq:phi}
  (s+1)\,\varphi_s(a)-x\,\delta(\delta-1)\,\varphi_{s+1}(a)
  =(a+1)\,\mu_{a,a}-\delta\,\mu_{a+1,a}.
\end{equation}
We prove \eqref{eq:phi} by induction on $s$. For $s=0$ we have $a=\delta$. If $\delta=0$
both sides are $1$. If $\delta\ge1$ then $\varphi_1(\delta)=\nu_\delta+x\nu_{\delta-1}$, and
by the first two relations of \eqref{eq:mu3} the right side of \eqref{eq:phi} is
$\mu_{\delta,\delta}-\delta^2x\nu_\delta
=\nu_\delta+\delta x\mu_{\delta-1,\delta-1}-\delta^2x\nu_\delta$. Subtracting the left side
$\nu_\delta-x\delta(\delta-1)(\nu_\delta+x\nu_{\delta-1})$ leaves
$\delta x\bigl(\mu_{\delta-1,\delta-1}-\nu_\delta+(\delta-1)x\nu_{\delta-1}\bigr)$, which is
zero by the third relation. For the step from $s$ to $s+1$ let $a=s+1+\delta$. By the
recursion for $\varphi$ and by \eqref{eq:phi} for $s$ and $\delta$, in which $a$ is replaced
by $a-1$,
\begin{align*}
  &(s+2)\,\varphi_{s+1}(a)-x\delta(\delta-1)\,\varphi_{s+2}(a)\\
  &\qquad=\bigl(s+2-x\delta(\delta-1)\bigr)\nu_a
    +(s+2)x\bigl((s+1)\varphi_s(a-1)-x\delta(\delta-1)\varphi_{s+1}(a-1)\bigr)\\
  &\qquad=\bigl(s+2-x\delta(\delta-1)-(s+2)x\delta\bigr)\nu_a+(s+2)\,a\,x\,\mu_{a-1,a-1}.
\end{align*}
By the first two relations of \eqref{eq:mu3}, the right side of \eqref{eq:phi} for $s+1$ is
$(a+1-\delta)\mu_{a,a}-\delta ax\nu_a=(s+2)(\nu_a+ax\mu_{a-1,a-1})-\delta ax\nu_a$. The
difference of the two expressions is
$x\delta\,\nu_a\bigl(a-(\delta-1)-(s+2)\bigr)=0$. This proves \eqref{eq:phi}.

Now put
\[
  f_i=\varphi_{d-1-i}(d-1)=\sum_{t=0}^{d-1-i}(d-1-i)(d-2-i)\cdots(d-i-t)\,x^t\,\nu_{d-1-t}
  \qquad(0\le i\le d-1).
\]
For $0\le i\le d-1$, the identity \eqref{eq:phi} with $s=d-1-i$ and $\delta=i$ reads
$(d-i)f_i-xi(i-1)f_{i-1}=d\,\mu_{d-1,d-1}-i\,\mu_{d,d-1}$, which is \eqref{eq:dual} by
\eqref{eq:betagamma}; here $\varphi_{d-i}(d-1)=f_{i-1}$ for $i\ge1$, and for $i=0$ this
term has the coefficient zero. For $i=d$ the left side of \eqref{eq:dual} is
$-x\,d(d-1)f_{d-1}$ with $f_{d-1}=\varphi_0(d-1)=\nu_{d-1}$, and by the third relation of
\eqref{eq:mu3} for $a=d$,
$\beta-d\gamma=d(\mu_{d-1,d-1}-\nu_d)=-d(d-1)\,x\,\nu_{d-1}$. Finally, since
$(s+1)s\cdots(s-t+2)-s(s-1)\cdots(s-t+1)=t\,s(s-1)\cdots(s-t+2)$, we have for
$1\le j\le d-1$
\begin{equation}\label{eq:zformula}
  f_{j-1}-f_j=\sum_{t=1}^{d-j}t\,(d-1-j)(d-2-j)\cdots(d-j-t+1)\;x^t\,\nu_{d-1-t}\cge0 ,
\end{equation}
where the product has $t-1$ factors.
\end{proof}

The equations \eqref{eq:dual} for $i=0,\dots,d-1$ determine $f_0,\dots,f_{d-1}$ one after
the other, so the polynomials of Lemma~\ref{lem:dual} are unique.

\begin{proposition}\label{prop:oneblock}
The polynomial $r\,b'F_G-b\,F_G'$ has nonnegative coefficients. More precisely, with the
polynomials $f_i$ of Lemma~\ref{lem:dual} and $z_j=f_{j-1}-f_j$,
\begin{multline}\label{eq:oneblock}
  2\bigl(r\,b'F_G-b\,F_G'\bigr)\\
  =\sum_{M}x^{|M|}\sum_{uv\in M}\Bigl(\bigl(c_M(u)-c_M(v)\bigr)\bigl(f_{c_M(v)}-f_{c_M(u)}\bigr)
    +t_M(u,v)\bigl(z_{c_M(u)}+z_{c_M(v)}\bigr)\Bigr),
\end{multline}
where the sum runs over all matchings $M$ of $G$ and products with a factor zero are omitted
as in Lemma~\ref{lem:exchange}.
\end{proposition}

\begin{proof}
We apply Lemma~\ref{lem:exchange} to the polynomials $f_i$ of Lemma~\ref{lem:dual}. For a
matching $M$ and a free vertex $w$ we have $0\le c_M(w)\le d$, so by \eqref{eq:dual} with
$i=c_M(w)$ the left side of \eqref{eq:exchange} is
$\sum_M\sum_wx^{|M|}(\beta-c_M(w)\gamma)$. By \eqref{eq:freesums} this equals
$\beta(2NF-2xF')-2\gamma F'=2(N\beta F-bF')$, since $x\beta+\gamma=b$ by
\eqref{eq:betagamma}; and $N\beta=r\,b'$. Thus \eqref{eq:exchange} is \eqref{eq:oneblock}.
Its right side has nonnegative coefficients by \eqref{eq:dualmono} and the last assertion of
Lemma~\ref{lem:exchange}.
\end{proof}

For real $x\ge0$ we define the \emph{deficit}
\begin{equation}\label{eq:deficit}
  D(x)=\log\frac{F_H(x)}{F_G(x)},\qquad\text{so that}\qquad
  D'(x)=\frac{r\,b'(x)F_G(x)-b(x)F_G'(x)}{b(x)F_G(x)}\ge0
\end{equation}
by \eqref{eq:block} and Proposition~\ref{prop:oneblock}: the denominator is positive, and
a polynomial with nonnegative coefficients is nonnegative at $x\ge0$. Since $D(0)=0$, the
deficit is nonnegative and nondecreasing; in particular $F_G(x)\le F_H(x)$ for $x\ge0$. This inequality between the
values of the polynomials does not by itself give the inequality between their
coefficients, which is the subject of the rest of the paper.

\section{Interior sizes}\label{sec:interior}

\subsection{The saddle point and the Fourier criterion}\label{ssec:criterion}

For $A\in\{G,H\}$ and real $x>0$ we consider the random matching of $A$ with probabilities
proportional to $x^{|M|}$, and we write
\[
  p_A(x,j)=\frac{m_j(A)\,x^j}{F_A(x)},\qquad
  \mu_A(x)=\frac{xF_A'(x)}{F_A(x)},\qquad
  \phi_A(x,t)=\frac{F_A(xe^{it})}{F_A(x)}\quad(t\in\R)
\]
for the probability that the matching has size $j$, the mean of the size, and the
characteristic function of the size, so that $\phi_A(x,t)=\sum_{j\ge0}p_A(x,j)\,e^{ijt}$;
here and below $i$ in an exponent is the imaginary unit. We write $V_A(x)$ for the variance
of the size. By Lemma~\ref{lem:roots} the size is a
sum of $N$ independent indicator variables, with parameters $p_j=x_jx/(1+x_jx)$, where
$x_1,\dots,x_N$ are the numbers of that lemma for $A$; thus
\[
  \mu_A(x)=\sum_{j=1}^{N}p_j,\qquad V_A(x)=\sum_{j=1}^{N}p_j(1-p_j),\qquad
  \phi_A(x,t)=\prod_{j=1}^{N}\bigl(1-p_j+p_je^{it}\bigr).
\]
With the deficit $D$ of \eqref{eq:deficit} we put
\begin{equation}\label{eq:defs}
  \delta(x)=1-e^{-D(x)}=1-\frac{F_G(x)}{F_H(x)},\qquad
  \Delta(x)=xD'(x)=\mu_H(x)-\mu_G(x),
\end{equation}
\begin{equation}\label{eq:I}
  I(x)=\bigl(1-\delta(x)\bigr)\int_{-\pi}^{\pi}\bigl|\phi_H(x,t)-\phi_G(x,t)\bigr|\,\frac{dt}{2\pi}.
\end{equation}
By Proposition~\ref{prop:oneblock} we have $\Delta(x)\ge0$ and $0\le\delta(x)<1$.

Let $r\ge1$. The polynomial $F_H=b^r$ has degree $N$, so the $N$ numbers $x_j$ of
Lemma~\ref{lem:roots} for $H$ are all positive. Hence the function
$\mu_H(x)=\sum_jx_jx/(1+x_jx)$ is continuous and strictly increasing on $(0,\infty)$, with
limit $0$ at $0$ and limit $N$ at infinity, and for every integer $0<k<N$ there is a unique
$x>0$ with
\begin{equation}\label{eq:saddle}
  \mu_H(x)=k .
\end{equation}
We call it the \emph{saddle} for $k$.

\begin{lemma}\label{lem:fourier}
Let $x>0$ and let $k\ge0$ be an integer. If $I(x)\le\delta(x)\,p_H(x,k)$, then
$m_k(G)\le m_k(H)$.
\end{lemma}

\begin{proof}
Since $\phi_A(x,t)=\sum_jp_A(x,j)e^{ijt}$, we have
$p_A(x,k)=\int_{-\pi}^{\pi}e^{-ikt}\phi_A(x,t)\,dt/(2\pi)$ for $A\in\{G,H\}$. Hence
\[
  p_G(x,k)-p_H(x,k)=\int_{-\pi}^{\pi}e^{-ikt}\bigl(\phi_G(x,t)-\phi_H(x,t)\bigr)\frac{dt}{2\pi}
  \le\int_{-\pi}^{\pi}\bigl|\phi_H(x,t)-\phi_G(x,t)\bigr|\frac{dt}{2\pi},
\]
and therefore $(1-\delta(x))\bigl(p_G(x,k)-p_H(x,k)\bigr)\le I(x)$. The hypothesis gives
$(1-\delta(x))\,p_G(x,k)\le p_H(x,k)$. Since $1-\delta(x)=F_G(x)/F_H(x)$, this is
$m_k(G)x^k/F_H(x)\le m_k(H)x^k/F_H(x)$.
\end{proof}

\begin{theorem}\label{thm:interior}
For every $\eps>0$ there is an integer $K\ge1$, depending only on $\eps$, such that for all
$d$, $r$, $G$ as above and every integer $k$ with $K\le k\le N-K$, the saddle $x$ for $k$
satisfies
\begin{equation}\label{eq:C1}
  I(x)\le\eps\,\delta(x)\,p_H(x,k).
\end{equation}
Consequently there is an absolute constant $K_1$ such that $m_k(G)\le m_k(H)$ whenever
$K_1\le k\le N-K_1$.
\end{theorem}

The second assertion follows from the first with $\eps=1$ and Lemma~\ref{lem:fourier}. The
proof of the first occupies this section. It is convenient to formulate it in terms of
sequences. An \emph{instance} consists of integers $d\ge1$, $r\ge1$, a $d$-regular graph
$G$ on $2dr$ vertices, an integer $0<k<N$, and a real number $x>0$; it is an instance
\emph{at the saddle} if $x$ is the saddle for $k$, that is, if \eqref{eq:saddle} holds. We
say that a sequence of instances \emph{satisfies the Fourier bound} if for every $\eps>0$
the inequality \eqref{eq:C1} holds for all but finitely many terms of the sequence. This
definition makes no assumption on the behaviour of $d$, $r$, $k$ or $N-k$ along the
sequence. A subsequence of a sequence satisfying the Fourier bound satisfies it as well.

For an instance we put
\[
  m=\min(k,N-k).
\]
We also need two notions of smallness along sequences. Suppose that every term of a
sequence carries a positive real number, called the \emph{parameter}, which tends to
infinity along the sequence. A real quantity $f$ attached to the terms is \emph{negligible}
with respect to the parameter if for every real $a>0$ the product of $|f|$ and the $a$-th
power of the parameter is at most $1$ for all but finitely many terms, and
\emph{polynomially bounded} if there is a real $a>0$ such that $|f|$ is at most the $a$-th
power of the parameter for all but finitely many terms. For sequences of instances with
$m\to\infty$ the parameter is $m$ unless another parameter is named; thus $f$ is negligible
if for every $a>0$ we have $|f|\le m^{-a}$ for all but finitely many terms, and polynomially
bounded if $|f|\le m^{a}$ for some $a>0$ and all but finitely many terms.

Theorem~\ref{thm:interior} is equivalent to the statement that every sequence of instances
at the saddle with $m\to\infty$ satisfies the Fourier bound: if the first assertion of the
theorem fails for some $\eps$, then for every $K$ there is an instance at the saddle with
$m\ge K$ violating \eqref{eq:C1} for this $\eps$, and these instances form a sequence with
$m\to\infty$ which does not satisfy the Fourier bound. The statement about sequences is
what we shall prove, in three regimes: when the deficit is not negligible
(Lemma~\ref{lem:largedeficit}), when $dx$ is small (Lemma~\ref{lem:smallactivity}), and when
$G$ can be obtained from $H$ by few changes of edges (Lemma~\ref{lem:signed}); the lemmas in
between show that these regimes cover all cases.

\subsection{Variance and central mass}

\begin{lemma}\label{lem:scale}
\textup{(i)} Let $x>0$, and for a single block $K_{d,d}$ let $q$ be the mean and $V$ the
variance of the size of the random matching at activity $x$, and $g=d-q$. Then
\begin{equation}\label{eq:blockscale}
  x\,(g^2+V)=q,\qquad \tfrac15\min(g,q)\le V\le\min(g,q).
\end{equation}
\textup{(ii)} At the saddle for $k$ we have $m/5\le V_H(x)\le m$.

\noindent\textup{(iii)} For $A\in\{G,H\}$, $x>0$ and real $t$,
\begin{equation}\label{eq:charfn}
  |\phi_A(x,t)|\le\exp\bigl(-2V_A(x)\sin^2(t/2)\bigr),
  \qquad\text{and}\qquad
  |\phi_A(x,t)|\le\exp\bigl(-2V_A(x)\,t^2/\pi^2\bigr)\quad\text{if }|t|\le\pi .
\end{equation}
\textup{(iv)} At the saddle for $k$, if $5\le k\le N-5$ then
$p_H(x,k)\ge 1/(40\sqrt m)$.
\end{lemma}

\begin{proof}
(i) Let $J$ be the number of vertices on one side of the block left uncovered, so that the
size is $d-J$, $g=\E J$ and $V=\Var J$. By \eqref{eq:block}, $\Pr(J=j)$ is proportional to
$w_j=\binom dj^2(d-j)!\,x^{-j}$ for $0\le j\le d$, and $x(j+1)^2w_{j+1}=(d-j)w_j$ for
$0\le j<d$. Hence
for every function $f$ on the integers,
\begin{equation}\label{eq:ratio}
  x\,\E\bigl[J^2f(J)\bigr]=\E\bigl[(d-J)f(J+1)\bigr].
\end{equation}
With $f=1$ this is $x(g^2+V)=q$. Let $\kappa=\E(J-g)^3$. With $f(J)=J-g$ the right side of
\eqref{eq:ratio} is $\E[(d-J)(J-g)]+\E[d-J]=q-V$, and the left side is
$x\,\E\bigl[\bigl((J-g)^2+2g(J-g)+g^2\bigr)(J-g)\bigr]=x(\kappa+2gV)$; thus
\begin{equation}\label{eq:third}
  q-V=x\,(2gV+\kappa).
\end{equation}
By Lemma~\ref{lem:roots} for the block, $d-J$ is a sum of $d$ independent indicators with
parameters $p_j$, where $\sum_jp_j=q$ and $\sum_j(1-p_j)=g$. Variances and third central
moments of independent variables add, and an indicator with parameter $p$ has variance
$p(1-p)$ and third central moment $p(1-p)(1-2p)$. Hence
$V=\sum_jp_j(1-p_j)\le\min(q,g)$ and
$|\kappa|=\bigl|\sum_jp_j(1-p_j)(1-2p_j)\bigr|\le V$. It remains to prove the lower bound
for $V$. If $g<\frac12$, then, $J$ being a nonnegative integer, $\E J^2\ge\E J$ and
$V\ge g-g^2\ge g/2\ge\min(g,q)/5$. If $g\ge\frac12$, then $x\le q/g^2$ by the first
identity, and \eqref{eq:third} gives $q-V\le x(2g+1)V\le(q/g^2)(2g+1)V\le(4q/g)V$, so
$V\ge qg/(g+4q)\ge\min(g,q)/5$.

(ii) Since $F_H=b^r$, the size in $H$ is a sum of $r$ independent copies of the size in a
block. Hence $k=\mu_H(x)=rq$, $N-k=rg$, $V_H(x)=rV$ and $m=r\min(q,g)$, and the claim
follows from \eqref{eq:blockscale}.

(iii) For $0\le p\le1$ and real $t$ we have
$|1-p+pe^{it}|^2=1-2p(1-p)(1-\cos t)=1-4p(1-p)\sin^2(t/2)\le\exp(-4p(1-p)\sin^2(t/2))$.
Multiplying over the $N$ indicators gives the first inequality, and
$|\sin(t/2)|\ge|t|/\pi$ for $|t|\le\pi$ gives the second.

(iv) Let $S$ be the size of the random matching of $H$ at the saddle, so that $\E S=k$ and
$\Var S=V_H(x)$; we write $V_H$ for this number. We have $m\ge5$, hence $V_H\ge m/5\ge1$ by
(ii). As in the proof of Lemma~\ref{lem:fourier},
$p_H(x,k)=\int_{-\pi}^{\pi}\E e^{i(S-k)t}\,dt/(2\pi)$; this number is real, so that
$2\pi\,p_H(x,k)=\int_{-\pi}^{\pi}\re\E e^{i(S-k)t}\,dt$. Put $t_0=2/\sqrt{V_H}\le2<\pi$.
Since $\cos u\ge1-u^2/2$ and $\E(S-k)^2=V_H$, we have for all $t$
\[
  \re\E e^{i(S-k)t}=\E\cos\bigl((S-k)t\bigr)\ge1-V_Ht^2/2,
\]
which we use for $|t|\le t_0$. For $t_0\le|t|\le\pi$ we use
$\re\E e^{i(S-k)t}\ge-|\phi_H(x,t)|\ge-\exp(-\beta t^2)$ with $\beta=2V_H/\pi^2$, from
\eqref{eq:charfn}. Since
$\int_{t_0}^\infty e^{-\beta t^2}dt\le\int_{t_0}^\infty(t/t_0)e^{-\beta t^2}dt
=e^{-\beta t_0^2}/(2\beta t_0)$, and $\beta t_0^2=8/\pi^2$, $\beta t_0=4\sqrt{V_H}/\pi^2$,
we obtain
\[
  2\pi\,p_H(x,k)\ge 2t_0-\frac{V_Ht_0^3}{3}-\frac{e^{-\beta t_0^2}}{\beta t_0}
  =\frac{1}{\sqrt{V_H}}\Bigl(4-\frac83-\frac{\pi^2}{4}e^{-8/\pi^2}\Bigr)
  \ge\frac{0.23}{\sqrt{V_H}} ,
\]
because $\pi^2/4<2.47$ and $e^{-8/\pi^2}<e^{-0.81}<0.445$. Finally $0.23/(2\pi)>1/40$ and
$V_H\le m$ by (ii).
\end{proof}

\subsection{Deficits above an inverse power}

\begin{lemma}\label{lem:largedeficit}
Consider a sequence of instances at the saddle with $m\to\infty$, and suppose that there is
a real number $a>0$ such that $D(x)\ge m^{-a}$ for all but finitely many terms. Then the
sequence satisfies the Fourier bound.
\end{lemma}

\begin{proof}
Write $D=D(x)$ and $\delta=\delta(x)$. We shall find numbers $\eps_m$, depending only on $m$
and $a$, with $\eps_m\to0$ as $m\to\infty$, and a number $m_0$ depending only on $a$, such
that $I(x)\le\eps_m\,\delta\,p_H(x,k)$ for every term with $m\ge m_0$ and $D\ge m^{-a}$;
this proves the lemma. In the course of the proof we assume several times that $m$ is
larger than a bound depending only on $a$; the maximum of these bounds is $m_0$. In
particular $m\ge5$, so that $p_H(x,k)\ge1/(40\sqrt m)$ by Lemma~\ref{lem:scale}(iv).

If $D\ge\log m$, then $1-\delta=e^{-D}\le1/m$. Since $|\phi_H-\phi_G|\le2$, this gives
$I(x)\le2/m$, while $\delta\,p_H(x,k)\ge\frac12\cdot1/(40\sqrt m)$; hence
$I(x)\le160\,m^{-1/2}\,\delta\,p_H(x,k)$. We may therefore assume
\begin{equation}\label{eq:Drange}
  m^{-a}\le D\le\log m\le m .
\end{equation}

\emph{Step 1: an orientation in which both means are of order $m$.} For
$A\in\{G,H\}$ let $p_j^A$ $(1\le j\le N)$ be the parameters of the indicators at activity
$x$. If $k\le N/2$, put $q_j^A=p_j^A$ and $\sigma=1$; then $\sum_jq_j^H=\mu_H(x)=k=m$ and
$\sum_jq_j^G=\mu_G(x)\le\mu_H(x)=m$, because $\Delta(x)\ge0$. If $k>N/2$, put
$q_j^A=1-p_j^A$ and $\sigma=-1$; then $\sum_jq_j^H=N-k=m$. In this case let
$h_A(s)=N-\mu_A(xe^s)$ for real $s$, so that $h_A(0)=\sum_jq_j^A$. For $s\le0$ we have
$h_G(s)\ge h_G(0)$, because $\mu_G$ is nondecreasing. If $x_1,\dots,x_N$ are the numbers of
Lemma~\ref{lem:roots} for $H$, then for $s\le0$
\[
  h_H(s)=\sum_j\frac{1}{1+x_jxe^s}\le e^{-s}\sum_j\frac{1}{1+x_jx}=e^{-s}m ,
\]
since $1+x_jx\le e^{-s}(1+x_jxe^s)$. By \eqref{eq:defs},
$\frac{d}{ds}D(xe^s)=\Delta(xe^s)=h_G(s)-h_H(s)$, and $D(xe^{-1})\ge0$; hence
\[
  D\ge\int_{-1}^{0}\bigl(h_G(s)-h_H(s)\bigr)\,ds\ge h_G(0)-(e-1)m .
\]
Thus in both cases, by \eqref{eq:Drange},
\begin{equation}\label{eq:means}
  \sum_jq_j^H=m,\qquad \sum_jq_j^G\le D+2m\le3m .
\end{equation}

\emph{Step 2: continuation of the deficit.} For complex $s$ with $|s|<\frac12$ we have
$|e^{\sigma s}-1|\le e^{1/2}-1<1$, and for $|s|\le\frac14$ we have
$|e^{\sigma s}-1|\le e^{1/4}-1<\frac13$. For $|s|<\frac12$ we define
\[
  \Lambda_A(s)=\sum_j\log\bigl(1+q_j^A(e^{\sigma s}-1)\bigr),
  \qquad L(s)=D+\Lambda_H(s)-\Lambda_G(s),
\]
with the principal branch of the logarithm; these functions are analytic in the disc
$|s|<\frac12$ and real for real $s$. For every $p$ and $s$,
$1-p+pe^{s}=1+p(e^s-1)=e^{s}\bigl(1+(1-p)(e^{-s}-1)\bigr)$. Since
$F_A(xe^s)/F_A(x)=\prod_j(1-p_j^A+p_j^Ae^s)$, we have
$F_A(xe^s)/F_A(x)=e^{\Lambda_A(s)}$ if $\sigma=1$ and
$F_A(xe^s)/F_A(x)=e^{Ns+\Lambda_A(s)}$ if $\sigma=-1$. In both cases, using
$F_H(x)/F_G(x)=e^D$,
\begin{equation}\label{eq:Lprop}
\begin{gathered}
  \frac{F_H(xe^s)}{F_G(xe^s)}=e^{L(s)}\quad(|s|<\tfrac12),\qquad
  L(s)=D(xe^s)\quad(s\in(-\tfrac12,\tfrac12)),\\
  \phi_G(x,t)=\phi_H(x,t)\,e^{D-L(it)}\quad(|t|<\tfrac12).
\end{gathered}
\end{equation}
By the inequality $|\log(1+w)|\le|w|/(1-|w|)$ for $|w|<1$, each term of $\Lambda_A(s)$ is at
most $q_j^A/2$ in absolute value when $|s|\le\frac14$. With \eqref{eq:means} and
\eqref{eq:Drange} this gives
\begin{equation}\label{eq:Lbound}
  |L(s)|\le D+\tfrac12\Bigl(\sum_jq_j^H+\sum_jq_j^G\Bigr)\le3m\qquad(|s|\le\tfrac14).
\end{equation}
Moreover, since the deficit is nonnegative and nondecreasing, the second relation of
\eqref{eq:Lprop} gives
\begin{equation}\label{eq:Lreal}
  0\le L(s)\le D\qquad(-\tfrac18\le s\le0).
\end{equation}

\emph{Step 3: a polynomial approximation.} Let $\nu=\lceil(a+6)\log_2m\rceil$ and let $Q$
be the Taylor polynomial of $L$ at $0$ of degree $\nu$. By Cauchy's estimate on the circle
$|s|=\frac14$ and \eqref{eq:Lbound}, the $j$-th Taylor coefficient of $L$ is at most
$3m\,4^j$ in absolute value, so that, by \eqref{eq:Drange},
\begin{equation}\label{eq:taylor}
  |L(s)-Q(s)|\le3m\sum_{j>\nu}4^j8^{-j}=3m\,2^{-\nu}\le3m^{-a-5}\le3Dm^{-5}
  \qquad(|s|\le\tfrac18).
\end{equation}
By \eqref{eq:Lreal}, $|Q|\le D+3Dm^{-5}\le2D$ on $[-\frac18,0]$. Let $\Theta_j$ be the
Chebyshev polynomials, defined by $\Theta_0=1$, $\Theta_1(w)=w$ and
$\Theta_{j+1}(w)=2w\Theta_j(w)-\Theta_{j-1}(w)$, so that
$\Theta_j(\cos u)=\cos(ju)$ and $\Theta_j$ has degree $j$. The substitution $w=1+16s$ maps
$[-\frac18,0]$ onto $[-1,1]$, and we write
$Q(s)=\sum_{j=0}^{\nu}\alpha_j\Theta_j(1+16s)$ with real coefficients $\alpha_j$. Then
$Q\bigl((\cos u-1)/16\bigr)=\sum_j\alpha_j\cos(ju)$, and by the orthogonality of the
functions $\cos(ju)$ on $[0,\pi]$,
\[
  \alpha_j=\frac{2}{\pi}\int_0^\pi Q\Bigl(\frac{\cos u-1}{16}\Bigr)\cos(ju)\,du\quad(j\ge1),
  \qquad
  \alpha_0=\frac{1}{\pi}\int_0^\pi Q\Bigl(\frac{\cos u-1}{16}\Bigr)\,du ,
\]
so that $|\alpha_j|\le4D$ for all $j$. Since $\Theta_j(1)=1$, we get for all complex $v$
\begin{equation}\label{eq:cheb1}
  \bigl|Q(v/16)-Q(0)\bigr|=\Bigl|\sum_{j=0}^{\nu}\alpha_j\bigl(\Theta_j(1+v)-\Theta_j(1)\bigr)\Bigr|
  \le4D\sum_{j=0}^{\nu}\bigl|\Theta_j(1+v)-1\bigr| .
\end{equation}
Let $|v|\le1$ and let $\zeta$ be a root of $\zeta^2-2(1+v)\zeta+1=0$. The two roots are
$\zeta$ and $\zeta^{-1}$, and they are $1+v\pm\sqrt{2v+v^2}$ for a choice of the square
root, so $|\zeta^{\pm1}-1|\le|v|+\sqrt{3|v|}\le3\sqrt{|v|}$. Since
$\zeta+\zeta^{-1}=2(1+v)$, the sequence $(\zeta^j+\zeta^{-j})/2$ satisfies the recurrence of
the Chebyshev polynomials at $w=1+v$ with the same initial values; hence
$\Theta_j(1+v)=(\zeta^j+\zeta^{-j})/2$. Using
$|\zeta^{\pm j}-1|\le(1+|\zeta^{\pm1}-1|)^j-1$ and $(1+y)^j-1\le jy\,e^{jy}$ for $y\ge0$,
\begin{equation}\label{eq:cheb2}
  \bigl|\Theta_j(1+v)-1\bigr|\le\bigl(1+3\sqrt{|v|}\bigr)^j-1\le3j\sqrt{|v|}\,e^{3j\sqrt{|v|}} .
\end{equation}
Now let $t$ be real with $|t|\le m^{-1/3}$ and put $v=16it$. For $m$ large we have
$|v|\le16m^{-1/3}\le1$, $|it|\le\frac18$ and $3j\sqrt{|v|}\le12\,\nu\,m^{-1/6}\le1$ for
$j\le\nu$. Then \eqref{eq:cheb1} and \eqref{eq:cheb2} give
$|Q(it)-Q(0)|\le4D\sum_{j\le\nu}12e\,j\,m^{-1/6}\le48e\,(\nu+1)^2m^{-1/6}D$. Together with
\eqref{eq:taylor} at $s=it$ and $Q(0)=L(0)=D$ we obtain
\begin{equation}\label{eq:arc}
  \sup_{|t|\le m^{-1/3}}|L(it)-D|\le\theta D,\qquad
  \theta:=3m^{-5}+48e\,(\nu+1)^2m^{-1/6} .
\end{equation}
The number $\theta$ depends only on $m$ and $a$, and $\theta\log m\to0$ as $m\to\infty$. For
$m$ large we have $\theta\log m\le\frac1{50}$, and then $\theta D\le\frac1{50}$ by
\eqref{eq:Drange}.

\emph{Step 4: the integral.} Let $|t|\le m^{-1/3}$. By \eqref{eq:Lprop} and \eqref{eq:arc},
and since $|1-e^z|\le2|z|$ for complex $z$ with $|z|\le1$, we have
$|\phi_H-\phi_G|=|\phi_H|\,|1-e^{D-L(it)}|\le2\theta D\,|\phi_H|$ at $(x,t)$. By
\eqref{eq:charfn} and Lemma~\ref{lem:scale}(ii),
\[
  \int_{-\pi}^{\pi}|\phi_H(x,t)|\,dt\le\int_{\R}e^{-2mt^2/(5\pi^2)}dt
  =\pi\sqrt{\frac{5\pi}{2m}}\le\frac{9}{\sqrt m}.
\]
Next we bound $V_G(x)$ from below. At $t=m^{-1/2}$ the relations \eqref{eq:Lprop},
\eqref{eq:arc} and \eqref{eq:charfn} give
$|\phi_G|\le|\phi_H|e^{\theta D}\le\exp\bigl(-2/(5\pi^2)+\theta D\bigr)\le e^{-1/50}$,
because $2/(5\pi^2)\ge\frac1{25}$. On the other hand, if $S$ denotes the size of the random
matching of $G$ at activity $x$, then
$|\phi_G(x,t)|\ge\re\E e^{i(S-\E S)t}=\E\cos\bigl((S-\E S)t\bigr)\ge1-V_G(x)t^2/2$. Hence
$V_G(x)\ge2(1-e^{-1/50})\,m\ge m/30$. By \eqref{eq:charfn} and Lemma~\ref{lem:scale}(ii),
for $m^{-1/3}\le|t|\le\pi$ both $|\phi_H(x,t)|$ and $|\phi_G(x,t)|$ are at most
$\exp(-m^{1/3}/(15\pi^2))$, which for $m$ large is at most $m^{-a-1}\le D/m$. Altogether
\[
  \int_{-\pi}^{\pi}|\phi_H-\phi_G|\,\frac{dt}{2\pi}
  \le\frac{2\theta D}{2\pi}\cdot\frac{9}{\sqrt m}+\frac{2D}{m}
  \le\Bigl(3\theta+\frac{2}{\sqrt m}\Bigr)\frac{D}{\sqrt m}.
\]
Finally $(1-\delta)D=De^{-D}\le1-e^{-D}=\delta$, so that
$I(x)\le(3\theta+2m^{-1/2})\,\delta/\sqrt m\le40(3\theta+2m^{-1/2})\,\delta\,p_H(x,k)$.
Thus $\eps_m=\max\bigl(160\,m^{-1/2},\,40(3\theta+2m^{-1/2})\bigr)$ has the required
properties.
\end{proof}

\subsection{Triangles and open paths}\label{ssec:tree}

Let $T$ be the number of triangles of $G$, and let $U$ be the number of quadruples
$(v_0,v_1,v_2,v_3)$ of distinct vertices of $G$ such that $v_0\sim v_1\sim v_2\sim v_3$ and
$v_0\not\sim v_3$. Both numbers vanish for $H$. In this subsection we expand
$\log F_H-\log F_G$ at small arguments in terms of $T$ and $U$. For $j\ge1$ put
\[
  \ell_j=j\,[z^j]\bigl(\log F_H(z)-\log F_G(z)\bigr),
\]
the logarithms being formal power series.

\begin{lemma}\label{lem:tree}
There are absolute constants $C_0>0$ and $B\ge1$ such that for all $d$, $r$ and $G$ the
following holds: $\ell_1=\ell_2=0$, $\ell_3=3T$, $|\ell_4-U/2|\le C_0\,dT$, and
\begin{equation}\label{eq:ellj}
  |\ell_j|\le C_0\,B^j\bigl(Td^{\,j-3}+Ud^{\,j-4}\bigr)\qquad(j\ge5).
\end{equation}
Moreover $\bigl|j\,[z^j]\log F_A(z)\bigr|\le B^jNd^{\,j}$ for $A\in\{G,H\}$ and $j\ge1$.
\end{lemma}

\begin{proof}
We prove the lemma with $B=8$ and $C_0=3075$. A \emph{plane tree} is a rooted tree in which
the children of every node are linearly ordered; let $\mathfrak T_j$ be the set of plane
trees with $j$ edges. Its cardinality is at most $4^j$, since a plane tree is determined by
the sequence of descents and ascents of the depth-first walk around it, which has length
$2j$. For a plane tree $\tau$ and a graph $A$, a \emph{tree map} is a map $f$ from the nodes
of $\tau$ to the vertices of $A$ which sends every node and its parent to adjacent vertices
and is injective on every path of $\tau$ from the root to a leaf. Let
$\operatorname{inj}_\tau(A)$ be the number of tree maps of $\tau$ to $A$.

\emph{Step 1: the logarithm counts tree maps.} Here $A$ is an arbitrary graph. For a vertex
$v$ of $A$ consider the power series $R_{A,v}(z)=F_{A-v}(-z)/F_A(-z)$. Sorting the matchings
of $A$ by the edge at $v$ gives $F_A(-z)=F_{A-v}(-z)-z\sum_{w\sim v}F_{A-v-w}(-z)$, that is,
\[
  R_{A,v}=\Bigl(1-z\sum_{w\sim v}R_{A-v,w}\Bigr)^{-1}
  =\sum_{s\ge0}z^s\sum_{(w_1,\dots,w_s)}\prod_{i=1}^{s}R_{A-v,w_i},
\]
where $(w_1,\dots,w_s)$ runs over the sequences of $s$ neighbours of $v$, not necessarily
distinct. We claim that for all $A$, $v$ and $j\ge0$ the coefficient $[z^j]R_{A,v}$ is the
number of pairs $(\tau,f)$ of a tree $\tau\in\mathfrak T_j$ and a tree map $f$ of $\tau$ to
$A$ sending the root to $v$. This is clear for $j=0$, and we use induction on $j$. A plane
tree with $j$ edges whose root has $s$ children is given by the sequence of the $s$ subtrees
at the children, which are plane trees with $j_1,\dots,j_s$ edges, where
$s+j_1+\dots+j_s=j$. A tree map sending the root to $v$ is given by the images
$w_1,\dots,w_s$ of the children, which are neighbours of $v$, and by its restrictions to
the $s$ subtrees; the restriction to the $i$-th subtree is an arbitrary tree map of this
subtree to $A-v$ sending its root to $w_i$, because the injectivity on the paths from the
root means that no node of the subtree is mapped to $v$ and that the restriction is
injective on the paths from the $i$-th child. By the induction hypothesis the number of
these pairs is the coefficient of $z^j$ in the series displayed above.

On the other hand,
$\sum_vF_{A-v}(z)=\sum_M(|V(A)|-2|M|)z^{|M|}=|V(A)|F_A(z)-2zF_A'(z)$, the first sum being
over the vertices and the second over the matchings of $A$. Since
$zF_A'(z)/F_A(z)=\sum_{j\ge1}j\,\bigl([z^j]\log F_A\bigr)z^j$, replacing $z$ by $-z$ gives
\[
  \sum_{v}R_{A,v}(z)=|V(A)|+2\sum_{j\ge1}(-1)^{j-1}j\,\bigl([z^j]\log F_A\bigr)\,z^j .
\]
Comparing coefficients, we get the first of the following identities for every graph $A$
and every $j\ge1$; the second follows from the first for $A=G$ and $A=H$:
\begin{equation}\label{eq:treecount}
  j\,[z^j]\log F_A=\frac{(-1)^{j-1}}{2}\sum_{\tau\in\mathfrak T_j}\operatorname{inj}_\tau(A),
  \qquad
  \ell_j=\frac{(-1)^{j}}{2}\sum_{\tau\in\mathfrak T_j}
    \bigl(\operatorname{inj}_\tau(G)-\operatorname{inj}_\tau(H)\bigr).
\end{equation}
A tree map is determined by the image of the root and, for each further node, the choice
of a neighbour of the image of its parent; hence
$\operatorname{inj}_\tau(A)\le2Nd^{\,j}$ for $A\in\{G,H\}$ and $\tau\in\mathfrak T_j$. With
$|\mathfrak T_j|\le4^j$ this gives $|j\,[z^j]\log F_A|\le4^jNd^{\,j}$, which is the last
assertion of the lemma.

If $d=1$ then $F_G=F_H$ and $T=U=0$, and the remaining assertions hold trivially. From now
on let $d\ge2$.

\emph{Step 2: comparison of $\operatorname{inj}_\tau(G)$ and $\operatorname{inj}_\tau(H)$.}
Fix $\tau\in\mathfrak T_j$ and let $u_0,u_1,\dots,u_j$ be its nodes in depth-first order,
so that $u_0$ is the root and for every $i$ the nodes $u_0,\dots,u_i$ span a subtree
$\tau_i$, which contains the parent of $u_{i+1}$. For $i\ge1$ let $h_i$ be the depth of the
parent of $u_i$, and for an integer $h\ge0$ put $c_h=\min(d,\lceil h/2\rceil)$.

We first count the tree maps to $H$. Let $f$ be a tree map of $\tau_{i-1}$ to $H$ and let
$y$ be the image of the parent of $u_i$. An extension of $f$ to $\tau_i$ sends $u_i$ to a
neighbour of $y$ different from the images of the ancestors of $u_i$. The images of the
path from the root to the parent of $u_i$ are distinct vertices of one block and alternate
between its two sides, so the ancestors of $u_i$ whose images are adjacent to $y$ are
exactly those at odd distance from the parent in $\tau$. There are $\lceil h_i/2\rceil$ of
them, with distinct images; in particular $\lceil h_i/2\rceil\le d$, and $f$ has exactly
$d-\lceil h_i/2\rceil=d-c_{h_i}$ extensions. By induction on $i$, the number of tree maps of
$\tau_i$ to $H$ is $2N\prod_{i'\le i}(d-c_{h_{i'}})$; this also holds when there is no tree
map of $\tau_{i-1}$, since then the product for $i-1$ vanishes already. Hence
\[
  \operatorname{inj}_\tau(H)=2N\prod_{i=1}^{j}(d-c_{h_i}).
\]
For $0\le i\le j$ let
\[
  X_i=\sum_{f}\ \prod_{i'>i}(d-c_{h_{i'}}),
\]
where $f$ runs over the tree maps of $\tau_i$ to $G$. Then $X_0=\operatorname{inj}_\tau(H)$,
because $G$ has $2N$ vertices, and $X_j=\operatorname{inj}_\tau(G)$. For $i\ge1$, a tree map
$f$ of $\tau_{i-1}$ to $G$ has exactly $d-a_i(f)$ extensions to $\tau_i$, where $a_i(f)$ is
the number of ancestors of $u_i$ whose image is adjacent to the image of the parent of
$u_i$; these images are distinct neighbours of that vertex, so $a_i(f)\le d$. Therefore
\begin{equation}\label{eq:hybrid}
  X_i-X_{i-1}=\sum_{f}\bigl(c_{h_i}-a_i(f)\bigr)\prod_{i'>i}(d-c_{h_{i'}}),
\end{equation}
the sum being over the tree maps $f$ of $\tau_{i-1}$ to $G$.

Let $u'$ be the parent of $u_i$. We call an ancestor $u\ne u'$ of $u_i$ a
\emph{discrepancy} of $f$ if either the distance $l$ from $u$ to $u'$ in $\tau$ is odd and
$f(u)\not\sim f(u')$, or $l$ is even and $f(u)\sim f(u')$. Among the ancestors of $u_i$
other than $u'$ there are $\lceil h_i/2\rceil$ at odd distance from $u'$, and $a_i(f)$ is
the number of those at odd distance which are not discrepancies plus the number of those at
even distance which are discrepancies. Hence $|\lceil h_i/2\rceil-a_i(f)|$ is at most the
number of discrepancies. The same holds for $|c_{h_i}-a_i(f)|$: this is clear if
$c_{h_i}=\lceil h_i/2\rceil$, and otherwise $c_{h_i}=d$ and
$0\le d-a_i(f)\le\lceil h_i/2\rceil-a_i(f)$.

Let $u$ be a discrepancy of $f$ and let $v_0=f(u),v_1,\dots,v_l=f(u')$ be the images of
the path from $u$ to $u'$; these are distinct vertices and consecutive ones are adjacent.
We have $l\ge2$, since for $l=1$ the vertices $f(u)$ and $f(u')$ are adjacent. Suppose
first that there is an odd index $i_0\le l$ with $v_0\not\sim v_{i_0}$, and take the least
such index. Then $i_0\ge3$ and $v_0\sim v_{i_0-2}$, so that
$(v_{i_0},v_{i_0-1},v_{i_0-2},v_0)$ is one of the quadruples counted by $U$. Suppose now
that $v_0\sim v_{i_0}$ for all odd $i_0\le l$. Then $l$ is even, because $u$ is a
discrepancy, and $v_0\sim v_l$ and $v_0\sim v_{l-1}$, so that $(v_0,v_{l-1},v_l)$ is one of
the $6T$ triples of vertices forming a triangle. In both cases three or four specified
nodes of $\tau_{i-1}$, determined by $u$ and in the first case by $i_0$, are mapped by $f$
to one of $6T$ triples or of $U$ quadruples. Once these images are fixed, the images of
the other nodes of $\tau_{i-1}$ can be chosen one after another in such an order that each
node is adjacent in $\tau$ to a node whose image is already chosen, in at most $d$ ways
each. Since $\tau_{i-1}$ has $i$ nodes, the number of pairs $(f,u)$ of a tree map $f$ of
$\tau_{i-1}$ to $G$ and a discrepancy $u$ of $f$ is at most
$j\,(6T\,d^{\,i-3}+j\,U\,d^{\,i-4})$, there being at most $j$ ancestors $u$ and at most $j$
indices $i_0$; here a term is to be omitted if $\tau_{i-1}$ has fewer than three,
respectively four, nodes. The product in \eqref{eq:hybrid} is at most $d^{\,j-i}$. We get
$|X_i-X_{i-1}|\le j\,(6Td^{\,j-3}+jUd^{\,j-4})$ for $1\le i\le j$, and
\begin{equation}\label{eq:hdiff}
  |\operatorname{inj}_\tau(G)-\operatorname{inj}_\tau(H)|\le6j^3\bigl(Td^{\,j-3}+Ud^{\,j-4}\bigr).
\end{equation}
We have $j^3\le4\cdot2^j$ for $j\ge5$, by induction, since $125\le128$ and
$(j+1)^3\le2j^3$ for $j\ge4$. With \eqref{eq:treecount} and $|\mathfrak T_j|\le4^j$ we
obtain $|\ell_j|\le3j^34^j(Td^{\,j-3}+Ud^{\,j-4})\le12\cdot8^j(Td^{\,j-3}+Ud^{\,j-4})$ for
$j\ge5$, which proves \eqref{eq:ellj}.

\emph{Step 3: small orders.} A discrepancy is at distance at least $2$ from the parent
$u'$ of $u_i$, so it requires a parent at depth $h_i\ge2$; if $h_i\le1$ then
$X_i=X_{i-1}$. For $j\le2$ all parents have depth at most $1$, so
$\operatorname{inj}_\tau(G)=\operatorname{inj}_\tau(H)$ for all $\tau\in\mathfrak T_j$ and
$\ell_1=\ell_2=0$. For $j=3$ the only tree and index with a parent at depth $2$ is the path
with root at one end and $i=3$; there $c_2=1$ and
$a_3(f)=1+\one_{f(u_0)\sim f(u_2)}$. The tree maps $f$ of the path $u_0,u_1,u_2$ with
$f(u_0)\sim f(u_2)$ correspond to the $6T$ triples forming a triangle, so by
\eqref{eq:hybrid} we have $\operatorname{inj}_\tau(G)-\operatorname{inj}_\tau(H)=-6T$ for
this tree, and $\ell_3=3T$ by \eqref{eq:treecount}.

Let $j=4$. A parent at depth $3$ occurs only for the path with root at one end and $i=4$;
there $c_3=2$, the product in \eqref{eq:hybrid} is empty, and
\[
  c_3-a_4(f)=2-\bigl(1+\one_{f(u_1)\sim f(u_3)}+\one_{f(u_0)\sim f(u_3)}\bigr)
  =\one_{f(u_0)\not\sim f(u_3)}-\one_{f(u_1)\sim f(u_3)} .
\]
The sum of the first indicator over the tree maps $f$ of the path $u_0,\dots,u_3$ is $U$.
The sum of the second is $6T(d-2)$: the vertices $f(u_1),f(u_2),f(u_3)$ form a triangle,
and $f(u_0)$ is a neighbour of $f(u_1)$ different from $f(u_2)$ and $f(u_3)$. All other
nonzero differences $X_i-X_{i-1}$ with $\tau\in\mathfrak T_4$ come from parents at depth
$2$. There $c_2=1$ and $a_i(f)=1+\one_{f(u)\sim f(u')}$, where $u$ is the ancestor at
distance $2$ from the parent $u'$, so that $|c_2-a_i(f)|$ is the indicator of a triangle on
the images of three specified nodes; by the counting of Step~2, $|X_i-X_{i-1}|\le6Td$.
There are at most $4\,|\mathfrak T_4|\le4^5$ such differences. Hence
\[
  \Bigl|\sum_{\tau\in\mathfrak T_4}\bigl(\operatorname{inj}_\tau(G)-\operatorname{inj}_\tau(H)\bigr)-U\Bigr|
  \le6T(d-2)+4^5\cdot6Td\le6150\,dT,
\]
and $|\ell_4-U/2|\le3075\,dT$ by \eqref{eq:treecount}.
\end{proof}

\begin{lemma}\label{lem:smallactivity}
\textup{(i)} If $T=U=0$, then $F_G=F_H$.

\noindent\textup{(ii)} There are absolute constants $\rho,c,C>0$ such that for all $d$,
$r$, $G$ and all $x>0$ with $dx\le\rho$,
\begin{equation}\label{eq:gap}
  D(x)\ge c\,(Tx^3+Ux^4),
\end{equation}
and for every real $t$ with $|t|\le\pi$ there is a complex number $w$ such that
\begin{equation}\label{eq:gapw}
  F_H(xe^{it})=F_G(xe^{it})\,e^{w},\qquad |w-D(x)|\le C\,|t|\,D(x).
\end{equation}
\textup{(iii)} Let $\rho,c,C>0$ be constants for which \textup{(ii)} holds. Consider a
sequence of instances at the saddle with $m\to\infty$, such that $dx\le\rho$ for all but
finitely many terms and $D(x)\to0$. Then the sequence satisfies the Fourier bound.
\end{lemma}

\begin{proof}
(i) We show that $G$ is a disjoint union of $r$ copies of $K_{d,d}$. Let $uv$ be an edge of
$G$, and let $\Gamma(u)$, $\Gamma(v)$ be the sets of neighbours of $u$ and $v$. They are
disjoint since $T=0$. If $a\in\Gamma(u)\setminus\{v\}$ and
$a'\in\Gamma(v)\setminus\{u\}$, then $a,u,v,a'$ are distinct, because $\Gamma(u)$ and
$\Gamma(v)$ are disjoint, and $a\sim u\sim v\sim a'$, so
$a\sim a'$ since $U=0$. Thus every $a\in\Gamma(u)$ is adjacent to all $d$ vertices of
$\Gamma(v)$, and every $a'\in\Gamma(v)$ to all $d$ vertices of $\Gamma(u)$. By regularity
these are all their neighbours, so $\Gamma(u)\cup\Gamma(v)$ spans a component of $G$ which
is a copy of $K_{d,d}$ with sides $\Gamma(u)$ and $\Gamma(v)$. Every vertex lies on an
edge, so $G$ is a disjoint union of copies of $K_{d,d}$; there are $r$ of them, since $G$
has $2dr$ vertices. Hence $F_G=b^r=F_H$.

(ii) Let $C_0$ and $B$ be the constants of Lemma~\ref{lem:tree}. For $A\in\{G,H\}$ let
$g_A(z)=\sum_{j\ge1}z^j\,[z^j]\log F_A$. By the last assertion of Lemma~\ref{lem:tree}, this
series converges for $|z|<1/(Bd)$ and defines an analytic function in this disc, with
$g_A(0)=0$. The identity $F_A'=F_A\cdot(\log F_A)'$ between formal power series shows that
$F_A'(z)=F_A(z)\,g_A'(z)$ in the disc. Hence the derivative of $F_A\,e^{-g_A}$ vanishes
there, and since this function equals $1$ at $0$,
\[
  F_A(z)=e^{g_A(z)}\qquad(|z|<1/(Bd)).
\]
Put $\widetilde D(z)=g_H(z)-g_G(z)=\sum_{j\ge3}(\ell_j/j)z^j$; recall that
$\ell_1=\ell_2=0$. Then $F_H(z)=F_G(z)e^{\widetilde D(z)}$ in the disc, and for real
$0\le x<1/(Bd)$ the number $\widetilde D(x)$ is real, so that $\widetilde D(x)=D(x)$.

Let $0<dx\le1/(2B)$, and put
\[
  E=C_0\,dT\,x^4+\sum_{j\ge5}|\ell_j|\,x^j .
\]
By \eqref{eq:ellj}, for $j\ge5$ we have
$|\ell_j|x^j\le C_0B^4(Bdx)^{j-4}\bigl(dx\cdot Tx^3+Ux^4\bigr)$, and
$\sum_{j\ge5}(Bdx)^{j-4}\le2Bdx$. Since $dx\le1$, this gives
\[
  E\le C_1\,dx\,(Tx^3+Ux^4),\qquad C_1=C_0\,(1+2B^5).
\]
By Lemma~\ref{lem:tree}, $\ell_3=3T$ and $\bigl|\ell_4-\frac U2\bigr|\le C_0dT$. Hence
\[
  D(x)=\sum_{j\ge3}\frac{\ell_j}{j}x^j\ge Tx^3+\frac U8x^4-E,
  \qquad
  \sum_{j\ge3}|\ell_j|x^j\le3Tx^3+\frac U2x^4+E .
\]
Let $\rho=\min\bigl(1/(2B),1/(16C_1)\bigr)$ and $dx\le\rho$. Then
$E\le\frac1{16}(Tx^3+Ux^4)$, so that $D(x)\ge\frac1{16}(Tx^3+Ux^4)$, which is \eqref{eq:gap}
with $c=\frac1{16}$, and $\sum_{j\ge3}|\ell_j|x^j\le4(Tx^3+Ux^4)\le64D(x)$. For
$|t|\le\pi$ we take $w=\widetilde D(xe^{it})$. Then $F_H(xe^{it})=F_G(xe^{it})e^w$, and
since $|e^{ijt}-1|\le j|t|$,
\[
  |w-D(x)|\le\sum_{j\ge3}\frac{|\ell_j|}{j}\,x^j\,|e^{ijt}-1|\le|t|\sum_{j\ge3}|\ell_j|x^j\le64\,|t|\,D(x).
\]
This is \eqref{eq:gapw} with $C=64$.

(iii) Consider a term with $m\ge5$, $dx\le\rho$ and $C\pi D(x)\le1$; all but finitely many
terms are of this kind. Let $|t|\le\pi$ and let $w$ be as in \eqref{eq:gapw}. Since
$F_H(x)=F_G(x)e^{D(x)}$, the relation \eqref{eq:gapw} gives
$\phi_H(x,t)=\phi_G(x,t)\,e^{w-D(x)}$, that is, $\phi_G=\phi_H\,e^{D(x)-w}$. As
$|D(x)-w|\le C\pi D(x)\le1$ and $|1-e^z|\le2|z|$ for $|z|\le1$, we get
$|\phi_H-\phi_G|\le2C|t|D(x)\,|\phi_H|$. By \eqref{eq:charfn} and
Lemma~\ref{lem:scale}(ii),
\[
  \int_{-\pi}^{\pi}|t|\,|\phi_H(x,t)|\,dt\le\int_\R|t|e^{-2mt^2/(5\pi^2)}dt=\frac{5\pi^2}{2m}.
\]
Hence $I(x)\le(1-\delta(x))\,5\pi CD(x)/(2m)\le5\pi C\,\delta(x)/(2m)$, because
$(1-\delta(x))D(x)=D(x)e^{-D(x)}\le1-e^{-D(x)}=\delta(x)$. Since
$p_H(x,k)\ge1/(40\sqrt m)$ by Lemma~\ref{lem:scale}(iv), we obtain
$I(x)\le100\pi C\,m^{-1/2}\,\delta(x)\,p_H(x,k)$, and $m\to\infty$.
\end{proof}

If \textup{(ii)} of Lemma~\ref{lem:smallactivity} holds for some $\rho$, $c$, $C$, then it
holds with every smaller positive number in place of $\rho$. In the sequel $\rho$, $c$, $C$
denote fixed absolute constants for which \textup{(ii)} holds and for which, in addition,
$\rho\le1$; we refer to them as the constants of Lemma~\ref{lem:smallactivity}(ii).

By Lemma~\ref{lem:tree} we have $\log F_H-\log F_G=Tz^3+\cdots$ as formal power series, so
that $[z^3](F_H-F_G)=T$; thus $m_3(G)=m_3(H)-T$.

\subsection{The mismatch of free neighbours}\label{ssec:mismatch}

In this subsection and the next two, $M$ denotes the random matching of $G$ at an activity
$y$ with $0<y\le d$, and $\Pr$ and $\E$ refer to it. As in Section~\ref{sec:prelim},
$c_M(v)$ is the number of free neighbours of $v$ and $t_M(u,v)$ the number of free common
neighbours of $u$ and $v$. We define
\begin{equation}\label{eq:W}
  W_{uv}=\frac{\bigl(c_M(u)-c_M(v)\bigr)^2+t_M(u,v)}{\bigl(1+c_M(u)\bigr)\bigl(1+c_M(v)\bigr)}
  \quad(uv\in M),\qquad W=\sum_{uv\in M}W_{uv}.
\end{equation}
In $H$ every edge of every matching has $W_{uv}=0$. The next lemma bounds $\E W$ by the
derivative of the deficit.

\begin{lemma}\label{lem:mismatch}
For all $d$, $r$, $G$ and all $0<y\le d$,
\begin{equation}\label{eq:mismatch}
  \E W\le200\,d\,\Bigl(\frac dy\Bigr)^{2}\Delta(y).
\end{equation}
\end{lemma}

\begin{proof}
If $d=1$ then $W=0$, so let $d\ge2$. Let $f_i$ be the polynomials of Lemma~\ref{lem:dual},
and put $\bar f_i=f_i(y)/b(y)$ and $\bar z_j=\bar f_{j-1}-\bar f_j\ge0$. Dividing
\eqref{eq:oneblock} at $x=y$ by $b(y)F_G(y)$ and using \eqref{eq:deficit},
\begin{equation}\label{eq:mm1}
  \frac{2\Delta(y)}{y}
  =\E\sum_{uv\in M}\Bigl(\bigl(c_M(u)-c_M(v)\bigr)\bigl(\bar f_{c_M(v)}-\bar f_{c_M(u)}\bigr)
    +t_M(u,v)\bigl(\bar z_{c_M(u)}+\bar z_{c_M(v)}\bigr)\Bigr).
\end{equation}
We claim that
\begin{equation}\label{eq:zlower}
  \bar z_j\ge\frac{y}{100\,d^3\,j(j+1)}\qquad(1\le j\le d-1).
\end{equation}
Given \eqref{eq:zlower}, let $uv\in M$; by symmetry we may assume that
$a=c_M(u)\ge a'=c_M(v)$, and $a\le d-1$ because the neighbour $v$ of $u$ is covered. Then
$(a-a')(\bar f_{a'}-\bar f_a)=(a-a')\sum_{j=a'+1}^{a}\bar z_j$ is at least
$\frac{y}{100d^3}(a-a')\bigl(\frac1{a'+1}-\frac1{a+1}\bigr)
=\frac{y}{100d^3}\frac{(a-a')^2}{(a+1)(a'+1)}$. If $t_M(u,v)>0$ then $a'\ge1$ and
$\bar z_{a'}\ge\frac{y}{100d^3}\frac{1}{(a+1)(a'+1)}$. Hence the right side of
\eqref{eq:mm1} is at least $\frac{y}{100d^3}\E W$, which is \eqref{eq:mismatch}.

It remains to prove \eqref{eq:zlower}. Let $q$ be the mean size of the random matching of a
block at activity $y$ and $g=d-q$, as in Lemma~\ref{lem:scale}. By
\eqref{eq:betagamma}, $\beta(y)/b(y)=q/(dy)$ and $\gamma(y)/b(y)=g/d$, so \eqref{eq:dual}
gives
\begin{equation}\label{eq:dualnorm}
  (d-i)\,\bar f_i-y\,i(i-1)\,\bar f_{i-1}=\frac{q}{dy}-i\,\frac gd\qquad(0\le i\le d).
\end{equation}
In the notation of the proof of Lemma~\ref{lem:scale}(i) we have $w_1/w_0=d/y\ge1$, so
$\Pr(J\ge1)\ge\frac12$ and $g\ge\frac12$. Subtracting \eqref{eq:dualnorm} for $i+1$ from
\eqref{eq:dualnorm} for $i$ we obtain, for $0\le i\le d-1$,
\begin{equation}\label{eq:op1}
  (1+2iy)\,\bar f_i+(d-1-i)(\bar f_i-\bar f_{i+1})+y\,i(i-1)(\bar f_i-\bar f_{i-1})=\frac gd ,
\end{equation}
where the terms with $\bar f_{-1}$ and $\bar f_d$ have the coefficient zero. Denote the
left side by $(\mathcal M\bar f)_i$. If a vector $h=(h_0,\dots,h_{d-1})$ satisfies
$(\mathcal Mh)_i\ge0$ for all $i$, then $h\ge0$: at an index $i$ where $h_i$ is minimal the
two difference terms are nonpositive, so $(1+2iy)h_i\ge(\mathcal Mh)_i\ge0$. For
$e_i=1/(i+1)$ the last term of $(\mathcal Me)_i$ is nonpositive and
$(\mathcal Me)_i\le1+2y+d/2\le4d$. Applying the principle to
$h=\bar f-\frac{g}{4d^2}e$ we get
\begin{equation}\label{eq:flower}
  \bar f_i\ge\frac{g}{4d^2(i+1)}\ge\frac{1}{8d^2(i+1)}\qquad(0\le i\le d-1).
\end{equation}
Subtracting \eqref{eq:op1} for $i$ from \eqref{eq:op1} for $i-1$ and expressing the result
through the differences $\bar z_j$, we obtain after a short computation, for
$1\le i\le d-1$,
\begin{equation}\label{eq:op2}
  \bigl(2+4y(i-1)\bigr)\bar z_i+y(i-1)(i-2)(\bar z_i-\bar z_{i-1})+(d-1-i)(\bar z_i-\bar z_{i+1})
  =2y\,\bar f_i ,
\end{equation}
where again the terms with $\bar z_0$ and $\bar z_d$ have the coefficient zero. The left
side defines an operator $\mathcal N$ with the same property: $(\mathcal Nh)_i\ge0$ for all
$i$ implies $h\ge0$. For $e'_i=1/(i(i+1))$ we compute
\[
  (\mathcal Ne')_i=\frac{2}{i(i+1)}+\frac{2y\,\one_{i\ge2}}{i+1}+\frac{2(d-1-i)}{i(i+1)(i+2)}
  \le\frac{2(d+1)}{i(i+1)(i+2)}+\frac{2y}{i+1}\le\frac{3d}{i+1},
\]
using $d\ge2$ and $y\le d$. By \eqref{eq:flower}, $2y\bar f_i\ge y/(4d^2(i+1))$, so
$\mathcal N\bigl(\bar z-\frac{y}{12d^3}e'\bigr)\ge0$ and therefore
$\bar z_i\ge y/(12d^3i(i+1))$, which is stronger than \eqref{eq:zlower}.
\end{proof}

\subsection{Local probabilities after deletions}

For a set $S$ of vertices of $G$ and a vertex $u\notin S$, let
\[
  p_S(u)=\frac{F_{G-S-u}(y)}{F_{G-S}(y)}
\]
be the probability that $u$ is free in the random matching of $G-S$ at activity $y$. For a
set $X$ of vertices disjoint from $S$ we write $e_S(X)=\sum_{u\in X}p_S(u)$ for the expected
number of free vertices in $X$. Sorting the matchings of $G-S$ by the edge at $v$ gives
\begin{equation}\label{eq:vertexrec}
  p_S(v)=\Bigl(1+y\sum_{u\sim v,\ u\notin S}p_{S\cup\{v\}}(u)\Bigr)^{-1}.
\end{equation}

In Lemmas~\ref{lem:deletion}--\ref{lem:stability} we consider sequences in which each term
consists of $d$, $r$, $G$ as above together with real numbers and a positive real parameter
$m$ with $m\to\infty$; the parameter $m$ need not be $\min(k,N-k)$. The words
\emph{negligible} and \emph{polynomially bounded} refer to this parameter. Sums and products
of boundedly many polynomially bounded quantities are polynomially bounded, and the product
of a negligible and a polynomially bounded quantity is negligible.

\begin{lemma}\label{lem:deletion}
Consider a sequence as above with numbers $0<y\le d$ such that $1/d$ is negligible, $d/y$
is polynomially bounded, and $\E W/d$ is negligible. Then for every integer $l\ge0$ there
is a polynomially bounded quantity $P\ge1$ such that for all but finitely many terms the
following holds.
\begin{enumerate}
\item[\textup{(i)}] For every set $S$ of at most $l$ vertices and every vertex $v\notin S$,
\[
  \frac{1}{Pd}\le p_S(v)\le\frac Pd .
\]
\item[\textup{(ii)}] For every matching $L$ of $G$ with at most $l$ edges and every vertex
$v$,
\[
  \frac{1}{Pd^{|L|}}\le\Pr(L\subseteq M)\le\frac{P}{d^{|L|}},
  \qquad
  \E\bigl[c_M(v)\,\one_{L\subseteq M}\bigr]\le P\,\Pr(L\subseteq M).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: neighbourhoods in $G$.} Fix a vertex $v$. The pairs $(M_0,w)$ of a matching in
which $v$ is free and a free neighbour $w$ of $v$ correspond to the matchings
$M_0\cup\{vw\}$ covering $v$, whose weight is $y$ times larger; hence
\begin{equation}\label{eq:f1}
  y\,\E\bigl[c_M(v)\,\one_{v\ \mathrm{free}}\bigr]=\Pr(v\ \text{covered})\le1 .
\end{equation}
Next let $v$ be covered, with partner $u$, and write $a=c_M(v)$, $a'=c_M(u)$,
$t=t_M(u,v)$. There are $aa'-t$ pairs $(w,w')$ of distinct vertices with $w$ a free
neighbour of $v$ and $w'$ a free neighbour of $u$, and each gives the matching
$M''=(M\setminus\{uv\})\cup\{vw,uw'\}$ of weight $y$ times larger. Given $M''$ and $v$, the
matching $M$ is determined by the choice of $u$ among the neighbours of $v$. Hence
\begin{equation}\label{eq:f2}
  \E\bigl[(aa'-t)\,\one_{v\ \mathrm{covered}}\bigr]\le\frac dy .
\end{equation}
On the event that $v$ is covered we have $a\le1+(aa'-t)+2W_{uv}$. This is clear if $a=0$.
If $a,a'\ge1$ then $t\le a'$ gives $aa'-t\ge(a-1)a'\ge a-1$. If $a\ge1$ and $a'=0$ then
$t=0$ and $W_{uv}=a^2/(1+a)\ge a/2$. Splitting $\E c_M(v)$ according to whether $v$ is free
or covered and using \eqref{eq:f1} and \eqref{eq:f2}, we get
\[
  \E c_M(v)\le\frac1y+1+\frac dy+2\,\E\bigl[W_{uv}\one_{v\ \mathrm{covered}}\bigr],
\]
where $u$ denotes the partner of $v$. We sum this over the $d$ neighbours $v$ of a vertex
$v_0$. An edge of $M$ has at most two ends in the neighbourhood of $v_0$, so the sum of the
last terms is at most $4\,\E W$; and $1/y\le d/y$. Hence
\begin{equation}\label{eq:nbhd}
  \sum_{v\sim v_0}\E c_M(v)\le d\Bigl(1+\frac{2d}{y}\Bigr)+4\,\E W .
\end{equation}
Put $Q=4+4d/y$, a polynomially bounded quantity, and call a vertex $v$ \emph{tame} if
$\E c_M(v)\le Q$. For all but finitely many terms $4\E W\le d$, and then the right side of
\eqref{eq:nbhd} is at most $dQ/2$, so that every vertex has fewer than $d/2$ neighbours
which are not tame, and at least $d/2$ tame neighbours.

\emph{Step 2: deleting a vertex.} We claim that for every set $S$, every vertex $v\notin S$
and every set $X$ of vertices disjoint from $S\cup\{v\}$,
\begin{equation}\label{eq:delete}
  \bigl|e_S(X)-e_{S\cup\{v\}}(X)\bigr|\le1-p_S(v).
\end{equation}
We use induction on the number of vertices of $G-S$. In the random matching of $G-S$, the
vertex $v$ is free with probability $p_S(v)$, and then the matching is distributed as the
random matching of $G-S-v$; it is covered by the edge $vw$ with some probability $\pi_w$,
and then the rest of the matching is distributed as the random matching of $G-S-v-w$.
Hence, with $S'=S\cup\{v\}$,
\[
  e_S(X)=p_S(v)\,e_{S'}(X)+\sum_w\pi_w\,e_{S'\cup\{w\}}(X\setminus\{w\}),
  \qquad\sum_w\pi_w=1-p_S(v).
\]
By the induction hypothesis for $S'$ and $w$,
$|e_{S'}(X\setminus\{w\})-e_{S'\cup\{w\}}(X\setminus\{w\})|\le1-p_{S'}(w)$, and
$e_{S'}(X)-e_{S'}(X\setminus\{w\})\in[0,p_{S'}(w)]$. Thus each
$e_{S'\cup\{w\}}(X\setminus\{w\})$ differs from $e_{S'}(X)$ by at most $1$, and
\eqref{eq:delete} follows. Applying \eqref{eq:delete} repeatedly, for every set $S$ and
every set $X$ disjoint from $S$,
\begin{equation}\label{eq:delete2}
  \bigl|e_S(X)-e_{\emptyset}(X)\bigr|\le|S| .
\end{equation}

\emph{Step 3: proof of \textup{(i)}.} Consider a term of the sequence with $4\E W\le d$ and
$d\ge6(l+2)$. Let $u$ be a tame vertex and $S$ a set of at most $l+2$ vertices not
containing $u$. By \eqref{eq:vertexrec} and \eqref{eq:delete2}, and since
$e_\emptyset(\Gamma)\le\E c_M(u)$ for every set $\Gamma$ of neighbours of $u$,
\[
  p_S(u)\ge\bigl(1+y(Q+l+3)\bigr)^{-1}\ge\frac{1}{P_1d},\qquad P_1=Q+l+4 .
\]
Now let $v$ be any vertex and $S$ a set of at most $l+1$ vertices not containing $v$. At
least $d/2-(l+1)\ge d/3$ tame neighbours of $v$ lie outside $S$, and
\eqref{eq:vertexrec} gives $p_S(v)\le3P_1/y=P_2/d$ with $P_2=3P_1d/y$. Finally, for
$|S|\le l$, \eqref{eq:vertexrec} and the upper bound just proved give
$p_S(v)\ge(1+yP_2)^{-1}\ge1/((1+P_2)d)$. This proves (i) with $P=1+P_2$.

\emph{Step 4: proof of \textup{(ii)}.} Let $L$ be a matching with $l'\le l$ edges and let
$a_1,\dots,a_{2l'}$ be its ends. Then
\[
  \Pr(L\subseteq M)=y^{l'}\,\frac{F_{G-\{a_1,\dots,a_{2l'}\}}(y)}{F_G(y)}
  =y^{l'}\prod_{i=1}^{2l'}p_{\{a_1,\dots,a_{i-1}\}}(a_i),
\]
and by (i), applied with $2l$ in place of $l$, each factor lies between $1/(Pd)$ and
$P/d$. Since $y\le d$ and $d/y$ is polynomially bounded, the bounds for $\Pr(L\subseteq M)$
follow, with a larger polynomially bounded $P$. Conditionally on $L\subseteq M$, the rest of
$M$ is the random matching of $G$ minus the ends of $L$, so the conditional expectation of
$c_M(v)$ is a sum of at most $d$ probabilities $p_S(u)$ with $|S|=2l'$, each at most $P/d$.
\end{proof}

\subsection{Bad edges}

Let $\mathbf A$ be the adjacency matrix of $G$, so that $(\mathbf A^j)_{uv}$ is the number
of walks of length $j$ from $u$ to $v$. We call an edge $uv$ of $G$ \emph{bad} if
\begin{equation}\label{eq:bad}
  (\mathbf A^5)_{uv}<\tfrac{39}{40}\,d^4 ,
\end{equation}
and \emph{good} otherwise. In $H$ every edge has $(\mathbf A^5)_{uv}=d^4$.

\begin{lemma}\label{lem:badedges}
Under the hypotheses of Lemma~\ref{lem:deletion}, let $b_0$ be the number of bad edges of
$G$. Then $b_0/d$ is negligible.
\end{lemma}

\begin{proof}
In this proof $Q\ge1$ denotes a polynomially bounded quantity which may change from one
occurrence to the next, and we consider terms of the sequence far enough for the
conclusions of Lemma~\ref{lem:deletion} with $l=3$, with a polynomially bounded $P$, and
for $d\ge800$.

Fix an orientation $(u,v)$ of every bad edge. A \emph{configuration} consists of a bad edge
$(u,v)$ and vertices $w,z,s,t$ such that $u,v,w,z,s,t$ are distinct and
\[
  uw,\ vz,\ ws,\ st\in E(G),\qquad tz\notin E(G).
\]
For a given bad edge, the number of quadruples $(w,z,s,t)$ with $w\sim u$, $z\sim v$,
$s\sim w$, $t\sim s$ is $d^4$, and those with $t\sim z$ correspond to the walks
$u,w,s,t,z,v$; hence $d^4-(\mathbf A^5)_{uv}>d^4/40$ of them have $t\not\sim z$. Among the
fifteen pairs of the vertices $u,v,w,z,s,t$, the five pairs $uv$, $uw$, $vz$, $ws$, $st$ are
edges, and each of the other ten pairs, the pair $\{t,z\}$ included, coincides for at most
$d^3$ quadruples: one of the vertices $w,z,s,t$ is then equal to another of the six
vertices, and each of the other three is a neighbour of $u$, of $v$ or of a vertex chosen
before it. So at most $10d^3\le d^4/80$ quadruples have two equal vertices among
$u,v,w,z,s,t$. Thus there are at least $b_0d^4/80$ configurations.

Let $\Lambda=8P$. We say that a configuration is \emph{realized} by a matching $M$ if
$uw,vz,st\in M$ and $c_M(u),c_M(v),c_M(s),c_M(t)\le\Lambda$. The three edges of a
configuration are disjoint. By Lemma~\ref{lem:deletion}(ii) they all belong to $M$ with
probability at least $1/(Pd^3)$, and the conditional expectation of
$c_M(u)+c_M(v)+c_M(s)+c_M(t)$ is then at most $4P$, so that by Markov's inequality the four
bounds hold with conditional probability at least $\frac12$. Hence the expected number of
realized configurations is at least $b_0d/(160P)$. If a configuration is realized and
$W_{st}>0$, then $W_{st}\ge(1+\Lambda)^{-2}$, because the numerator in \eqref{eq:W} is a
positive integer. For a given matching $M$ and a given bad edge, the vertices
$w,z$ of a realized configuration are the partners of $u,v$, and there are at most
$2(1+\Lambda)^2W$ ordered pairs $(s,t)$ with $st\in M$ and $W_{st}\ge(1+\Lambda)^{-2}$. So
the expected number of realized configurations with $W_{st}>0$ is at most
$2(1+\Lambda)^2\,b_0\,\E W$. Since $\E W/d$ is negligible and $P$ is polynomially bounded,
we have $2(1+\Lambda)^2\,\E W\le d/(320P)$ for all but finitely many terms, and then the
expected number of realized configurations with $W_{st}=0$ is at least $b_0d/(320P)$.

Consider a matching $M$ realizing a configuration with $W_{st}=0$, and put
$M'=(M\setminus\{uw,vz\})\cup\{uv\}$. This is a matching whose weight is that of $M$
divided by $y$; its free vertices are those of $M$ together with $w$ and $z$, and
$st\in M'$. Since $W_{st}=0$ in $M$, the vertices $s,t$ have equally many free neighbours
in $M$, say $h\le\Lambda$, and no common one. In $M'$ the vertex $s$ gains the free
neighbour $w$, and possibly $z$, so that $h+1\le c_{M'}(s)\le h+2$. The vertex
$t$ does not gain $z$, because $t\not\sim z$. If it gains $w$, then $c_{M'}(t)=h+1$
and $w$ is a common free neighbour of $s$ and $t$; otherwise
$c_{M'}(t)=h<c_{M'}(s)$. In both cases the numerator in \eqref{eq:W} for the edge $st$
of $M'$ is at least $1$ and the denominator is at most $(\Lambda+3)(\Lambda+2)$, so that in
$M'$
\[
  W_{st}\ge(\Lambda+3)^{-2}.
\]
The vertices $u$ and $v$ gain no free neighbours other than $w$ and $z$, so that
$c_{M'}(u),c_{M'}(v)\le\Lambda+2$. Conversely, the pair of $M$ and the configuration is
recovered from $M'$ by choosing a bad edge $uv\in M'$, then free neighbours $w$ of $u$ and
$z$ of $v$ in $M'$, of which there are at most $\Lambda+2$ each, and then an ordered pair
$(s,t)$ with $st\in M'$, $s\sim w$ and $W_{st}\ge(\Lambda+3)^{-2}$ in $M'$, of which there
are at most $\min\bigl(d,2(\Lambda+3)^2W(M')\bigr)$. Let $J_0$ be the number of bad edges in
the random matching. Since the weight of $M$ is $y\le d$ times that of $M'$, and
$\min(d,\alpha W)\le\alpha\,d\min(1,W/d)$ for $\alpha\ge1$, the expected number of realized
configurations with $W_{st}=0$ is at most
$2(\Lambda+2)^2(\Lambda+3)^2\,d^2\,\E[J_0\min(1,W/d)]$. Comparing with the lower bound, we
obtain
\begin{equation}\label{eq:badcount}
  \frac{b_0d}{Q}\le Q\,d^2\,\E\bigl[J_0\min(1,W/d)\bigr].
\end{equation}
Put $\beta=b_0/d$. The number $J_0^2$ is the number of ordered pairs of bad edges of $M$,
equal or disjoint, so by Lemma~\ref{lem:deletion}(ii) for one edge and for two disjoint
edges, $\E J_0^2\le b_0P/d+b_0^2P/d^2=P(\beta+\beta^2)$. By the Cauchy--Schwarz inequality
and $\min(1,W/d)^2\le W/d$, \eqref{eq:badcount} gives
\[
  \beta^2\le Q\,(\beta+\beta^2)\,\frac{\E W}{d}.
\]
The quantity $\nu=Q\,\E W/d$ on the right is negligible, and $\beta\le\nu(1+\beta)$, also
when $\beta=0$. For all but finitely many terms $\nu\le\frac12$, and then $\beta\le2\nu$.
Thus $\beta$ is negligible.
\end{proof}

\subsection{Rounding to a union of blocks}

We say that $G$ is \emph{within $a$ edits of $H$} if there is a graph $H'$ on the vertex
set of $G$ which is isomorphic to $H$ and satisfies $|E(G)\setminus E(H')|\le a$. Since $G$
and $H'$ both have $Nd$ edges, we then have
$|E(H')\setminus E(G)|=|E(G)\setminus E(H')|\le a$.

\begin{lemma}\label{lem:rounding}
Let $b_0$ be the number of bad edges of $G$, in the sense of \eqref{eq:bad}. If
\[
  20\,b_0\le d,\qquad 100\,T\le d^3,\qquad 100\,U\le d^4 ,
\]
then $G$ is within $b_0$ edits of $H$.
\end{lemma}

\begin{proof}
We construct a graph $H'$ on the vertex set of $G$ which is isomorphic to $H$ and contains
every good edge of $G$. Let $e_u$ denote the unit vector of a vertex $u$, let $\langle\cdot,\cdot\rangle$ be the
standard inner product, and let $\mathrm{cn}(u,v)=\langle\mathbf Ae_u,\mathbf Ae_v\rangle$
be the number of common neighbours of $u$ and $v$. By the Cauchy--Schwarz inequality and
regularity, $\|\mathbf Af\|^2\le d^2\|f\|^2$ for every vector $f$.

\emph{Step 1.} If $uw$ and $vw$ are good edges, then $\mathrm{cn}(u,v)\ge\frac9{10}d$.
Indeed, let $f=\mathbf Ae_u+\mathbf Ae_v$, $s=\mathbf Af$ and $h=\mathbf A^3e_w$. Then
$\|f\|^2=2d+2\,\mathrm{cn}(u,v)$, $\|s\|^2\le d^2\|f\|^2$, $\|h\|^2\le d^5$ and
$\langle s,h\rangle=(\mathbf A^5)_{uw}+(\mathbf A^5)_{vw}\ge\frac{39}{20}d^4$. Hence
\[
  0\le\|ds-2h\|^2\le d^4\bigl(2d+2\,\mathrm{cn}(u,v)\bigr)-\tfrac{39}{5}d^5+4d^5,
\]
which gives the claim.

\emph{Step 2.} Every vertex lies on at most $b_0$ bad edges, hence has at least
$d-b_0\ge1$ good neighbours. Write $u\approx v$ if $u$ and $v$ have a common good
neighbour. This relation is reflexive and symmetric, and $u\approx v$ implies
$\mathrm{cn}(u,v)\ge\frac9{10}d$ by Step~1. It is transitive: if $u\approx v\approx w$,
then $u$ and $w$ have at least $\frac9{10}d+\frac9{10}d-d=\frac45d$ common neighbours
among the neighbours of $v$, and at most $2b_0<\frac45d$ of them are joined to $u$ or to
$w$ by a bad edge. So $\approx$ is an equivalence relation. The good neighbours of a vertex
$u$ are pairwise equivalent, and if $u\approx v$ with a common good neighbour $w$, then
every good neighbour of $u$ and every good neighbour of $v$ is equivalent to $w$. Hence
there is a map $\sigma$ on the set of classes such that the good neighbours of the vertices
of a class $Y$ all lie in $\sigma(Y)$. Since a good edge is good from both ends, $\sigma$
is an involution.

Every class has at least $d$ vertices. Indeed, let $Y$ be a class with fewer than $d$
vertices. Each vertex of $\sigma(Y)$ has all its good neighbours in $Y$, hence lies on a
bad edge. But $\sigma(Y)$ contains the at least $d-b_0$ good neighbours of a vertex of $Y$,
and $b_0$ bad edges cover at most $2b_0<d-b_0$ vertices.

\emph{Step 3.} No class is fixed by $\sigma$. Suppose that $\sigma(Y)=Y$. For each of the
at least $d$ vertices $x\in Y$ and each of its at least $d-b_0$ good neighbours $y$, we
have $y\in Y$, hence $x\approx y$ and $x,y$ have at least $\frac9{10}d$ common neighbours
$z$. Each such triple $(x,y,z)$ is one of the $6T$ ordered triangles, so
$6T\ge\frac9{10}d^2(d-b_0)>\frac{6}{100}d^3$, a contradiction.

\emph{Step 4.} Every class has exactly $d$ vertices. Let $Y$ be a class and $X=\sigma(Y)$;
then $X\ne Y$ by Step~3. A vertex $u\in Y$ is nonadjacent to at least $|X|-d$ vertices $v\in X$.
For such a pair $(u,v)$, let $x$ be a good neighbour of $u$ and $y$ a common neighbour of
$x$ and $v$. Since $x$ and $v$ both lie in $X$, we have $x\approx v$, and there are at
least $(d-b_0)\frac9{10}d$ choices of $(x,y)$. We have $u\sim x\sim y\sim v$ and
$u\not\sim v$, and the four vertices are distinct: adjacent vertices are distinct, $u\ne v$
because $u$ and $v$ lie in different classes, $x\ne v$ because $x\sim u\not\sim v$, and
$y\ne u$ because $y\sim v\not\sim u$. So $(u,x,y,v)$ is one of the quadruples counted by
$U$, and
\[
  U\ge\tfrac9{10}d\,(d-b_0)\sum_Y|Y|\,\bigl(|\sigma(Y)|-d\bigr)
   \ge\tfrac{8}{10}\,d^3\sum_Y\bigl(|Y|-d\bigr).
\]
Here we used $d-b_0\ge\frac{19}{20}d$, the bounds $|Y|\ge d$ and $|\sigma(Y)|\ge d$ of
Step~2, and the fact that $\sigma$ permutes the classes. The sum of the sizes of the classes
is $2dr$, so the last sum is a multiple of $d$; if it were positive we would get
$U\ge\frac8{10}d^4$, a contradiction. Hence the last sum vanishes, and since its terms are
nonnegative, all classes have $d$ vertices.

\emph{Step 5.} Let $H'$ be the graph on $V(G)$ in which $u$ and $v$ are adjacent if and
only if the class of $v$ is the image under $\sigma$ of the class of $u$. By Steps~3 and~4
the classes have $d$ vertices each and are paired by $\sigma$, a class being never paired
with itself; so $H'$ is a disjoint union of $r$ copies of $K_{d,d}$, hence isomorphic to
$H$. If $uv$ is a good edge of $G$, then $v$ is a good neighbour of $u$, so the class of $v$
is the image under $\sigma$ of the class of $u$, and $uv\in E(H')$. Hence every edge of
$E(G)\setminus E(H')$ is bad, and $|E(G)\setminus E(H')|\le b_0$.
\end{proof}

\begin{lemma}\label{lem:stability}
Consider a sequence of graphs $G$ as above with real numbers $x>0$ and a parameter
$m\to\infty$ such that $1/d$ is negligible, $d/x$ is polynomially bounded and $D(x)$ is
negligible. Then there are integers $a\ge0$ such that $a/d$ is negligible and, for all but
finitely many terms, $G$ is within $a$ edits of $H$.
\end{lemma}

\begin{proof}
Put $Y=\min(d,x)$. Since $\Delta(y)=yD'(y)$ and $D$ is nonnegative and nondecreasing,
$\int_{Y/2}^{Y}\Delta(y)\,dy/y=D(Y)-D(Y/2)\le D(Y)\le D(x)$. Since
$\int_{Y/2}^{Y}dy/y=\log2$, there is $y\in[Y/2,Y]$ with
$\Delta(y)\le D(x)/\log2\le2D(x)$. We have $0<y\le d$ and $d/y\le2\max(1,d/x)$, which is
polynomially bounded. By Lemma~\ref{lem:mismatch}, for the random matching at activity $y$,
$\E W/d\le400(d/y)^2D(x)$, which is negligible. Hence Lemmas~\ref{lem:deletion}
and~\ref{lem:badedges} apply, and $b_0/d$ is negligible.

Let $\rho,c$ be the constants of Lemma~\ref{lem:smallactivity}(ii); recall that
$\rho\le1$. Since
$1/(xd)=(d/x)\,d^{-2}$ is negligible, we have $x\ge\rho/d$ for all but finitely many terms,
and then, $D$ being nondecreasing, \eqref{eq:gap} at the argument $\rho/d$ gives
\[
  \frac{T}{d^3}+\frac{U}{d^4}\le\frac{D(x)}{c\,\rho^4}.
\]
So $T/d^3+U/d^4$ is negligible. For all but finitely many terms the hypotheses of
Lemma~\ref{lem:rounding} hold, and we may take $a=b_0$.
\end{proof}

\subsection{Graphs within few edits of \texorpdfstring{$H$}{H}}

\begin{lemma}\label{lem:signed}
Consider a sequence of instances at the saddle with $N-k\to\infty$, and integers $a\ge0$,
such that $1/d$ and $a/d$ are negligible with respect to the parameter $N-k$ and, for all
but finitely many terms, $G$ is within $a$ edits of $H$. Then the sequence satisfies the
Fourier bound.
\end{lemma}

\begin{proof}
We write $m=N-k$ and consider terms far enough in the sequence. Let $g$, $q$, $V$ be as in
Lemma~\ref{lem:scale}, so that $rq=\mu_H(x)=k$ and $g=m/r\le m$. Since $m\to\infty$ and
$1/d$ is negligible, we may assume $m\ge12$ and $d\ge2m$. Then $d\ge24$ and
$q=d-g\ge d/2\ge g$, so that $k\ge N/2$ and $\min(k,N-k)=m$, and by \eqref{eq:blockscale}
and Lemma~\ref{lem:scale}(ii)
\begin{equation}\label{eq:se0}
  \frac g5\le V\le g,\qquad x=\frac{q}{g^2+V}\ge\frac{d}{2g(g+1)},\qquad
  \frac m5\le V_H(x)\le m .
\end{equation}
Here $g>0$ because $k<N$. The quantities in \eqref{eq:C1} depend on $H$ only through
$F_H$. Replacing $H$ by an isomorphic graph, we may therefore assume that $H$ itself is a
graph on $V(G)$ with $a_0:=|E(G)\setminus E(H)|=|E(H)\setminus E(G)|\le a$. If $a_0=0$
then $G=H$ and both sides of \eqref{eq:C1} vanish, so let $a_0\ge1$. Since $a/d$ is
negligible, we may also assume that $8a_0\le d$.

\emph{Step 1: expansion over the changed edges.} Let $E_+=E(G)\setminus E(H)$ and
$E_-=E(H)\setminus E(G)$; each of these sets has $a_0$ elements. For a set
$S\subseteq E_+\cup E_-$ let $\operatorname{sgn}(S)=(-1)^{|S\cap E_-|}$. Let $\tau$ be the
function on the pairs of vertices which is $1$ on $E_+$, $-1$ on $E_-$ and $0$ elsewhere, so
that the indicator of $E(G)$ is the indicator of $E(H)$ plus $\tau$. We have
$F_G(z)=\sum_Mz^{|M|}\prod_{e\in M}\one_{E(G)}(e)$, where $M$ runs over the sets of
pairwise disjoint pairs of vertices, and
\[
  \prod_{e\in M}\one_{E(G)}(e)
  =\sum_{S\subseteq M}\ \prod_{e\in S}\tau(e)\prod_{e\in M\setminus S}\one_{E(H)}(e).
\]
The term of $S$ vanishes unless $S\subseteq E_+\cup E_-$ and $M\setminus S$ is a matching
of $H$, and in that case it equals $\operatorname{sgn}(S)$. For a given $S$, the sets
$M\setminus S$ which occur are the matchings of $H-V(S)$, where $V(S)$ is the set of ends
of the edges of $S$. Summing first over $M\setminus S$, we get
\begin{equation}\label{eq:se1}
  F_G(z)=\sum_{S}\operatorname{sgn}(S)\,z^{|S|}\,F_{H-V(S)}(z),
\end{equation}
where $S$ runs over the matchings contained in $E_+\cup E_-$. The term $S=\emptyset$ is
$F_H(z)$.

\emph{Step 2: the terms with $|S|\ge2$.} Let $S$ be a matching of $s$ changed edges, so
that $|V(S)|=2s\le4a_0\le d/2$. For $|z|=x$ we have
$|z^sF_{H-V(S)}(z)|\le x^sF_{H-V(S)}(x)$, because the coefficients of $F_{H-V(S)}$ are
nonnegative, and $F_{H-V(S)}(x)/F_H(x)$ is the probability
that all vertices of $V(S)$ are free in the random matching of $H$ at activity $x$. Consider
one block, a set of $u$ vertices on one side and a set of $v$ vertices on the other, and
let $J$ be the number of free vertices on a side. Conditionally on $J$ the two sets of free
vertices are independent and uniformly distributed among the sets of $J$ vertices of their
sides, so the probability that the $u+v$ given vertices
are free is $\E[(J)_u(J)_v]/((d)_u(d)_v)$, where $(y)_u=y(y-1)\cdots(y-u+1)$. Iterating the
relation $x(j+1)^2w_{j+1}=(d-j)w_j$ used for \eqref{eq:ratio} gives
$x^u\bigl((j+u)_u\bigr)^2w_{j+u}=(d-j)_u\,w_j$ for $j\ge0$, and summing over $j$ we get
$x^u\,\E\bigl[(J)_u^2\bigr]=\E\bigl[(d-J)_u\bigr]\le(d)_u$. By the Cauchy--Schwarz
inequality the probability is at most
$x^{-(u+v)/2}\bigl((d)_u(d)_v\bigr)^{-1/2}$, and this is at most
$x^{-(u+v)/2}(2/d)^{(u+v)/2}$ for $u,v\le d/2$, since then $(d)_u\ge(d/2)^u$ and
$(d)_v\ge(d/2)^v$. The blocks are independent, and the numbers $u+v$ of the blocks add up to
$2s$. Multiplying over the blocks,
\[
  \sup_{|z|=x}\frac{|z^{s}F_{H-V(S)}(z)|}{F_H(x)}\le\Bigl(\frac2d\Bigr)^{s}.
\]
There are at most $(2a_0)^s$ matchings $S$ with $s$ edges, and $4a_0/d\le\frac12$. Hence
the sum $R(z)$ of the terms of \eqref{eq:se1} with $|S|\ge2$ satisfies
\begin{equation}\label{eq:se2}
  \sup_{|z|=x}\frac{|R(z)|}{F_H(x)}\le\sum_{s\ge2}\Bigl(\frac{4a_0}{d}\Bigr)^s\le32\Bigl(\frac{a_0}{d}\Bigr)^2 .
\end{equation}

\emph{Step 3: the terms with $|S|=1$.} Choose a bijection between $E_-$ and $E_+$. For a
pair $(e_-,e_+)$ of corresponding edges put
$L(z)=z\bigl(F_{H-V(e_-)}(z)-F_{H-V(e_+)}(z)\bigr)$, and let $L_0$ be the sum of these
$a_0$ polynomials. The terms of \eqref{eq:se1} with $|S|=1$ have the sum $-L_0(z)$, so that
\begin{equation}\label{eq:se3}
  F_H(z)-F_G(z)=L_0(z)-R(z).
\end{equation}
By the formula of Step~2, the ends of $e_-$, which are on the two sides of one block, are
both free with probability $\E J^2/d^2$. The ends of $e_+$ are not adjacent in $H$, so they
lie either in two different blocks or on one side of a block; in the latter case $d\ge2$.
They are both free with probability $g^2/d^2$ or $\E[J(J-1)]/(d(d-1))$ respectively. Since
$\E J^2-g^2=V$ and
$(d-1)\,\E J^2-d\,\E[J(J-1)]=\E[J(d-J)]$, we obtain
\begin{equation}\label{eq:se4}
  \frac{L(x)}{F_H(x)}=
  \begin{cases}
    \dfrac{x\,V}{d^2} &\text{if the ends of $e_+$ lie in different blocks},\\[2mm]
    \dfrac{x\,\E[J(d-J)]}{d^2(d-1)} &\text{if they lie on one side of a block}.
  \end{cases}
\end{equation}
Up to this point we have used only that $x>0$ and $8a_0\le d$. Now we use \eqref{eq:se0}.
In the first case
\[
  \frac{x\,V}{d^2}\ge\frac{d}{2g(g+1)}\cdot\frac{g}{5d^2}=\frac{1}{10\,d\,(g+1)}.
\]
In the second case $\E[J(d-J)]=dg-g^2-V=gq-V\ge g(q-1)\ge gd/3$, because $V\le g$,
$q\ge d/2$ and $d\ge6$, and therefore
\[
  \frac{x\,\E[J(d-J)]}{d^2(d-1)}\ge\frac{d}{2g(g+1)}\cdot\frac{g}{3d(d-1)}
  =\frac{1}{6\,(g+1)(d-1)}.
\]
Since $g\le m$, both expressions are at least $1/(10\,d\,(m+1))$. Hence
\begin{equation}\label{eq:se5}
  \eta:=\frac{L_0(x)}{F_H(x)}\ge\frac{a_0}{10\,d\,(m+1)} .
\end{equation}

\emph{Step 4: the shape of $L_0$ on the circle.} Write $b(z)=\prod_{i=1}^{d}(1+\lambda_iz)$
with $\lambda_i>0$, by Lemma~\ref{lem:roots} and the remark following its proof, so that
$F_H=b^r$ is a product of $N$ linear factors. For every $x>0$, the number $J$ of free vertices on a side of a block at activity
$x$ has the distribution of a sum $\xi_1+\dots+\xi_d$ of independent indicators with
parameters $1/(1+\lambda_ix)$. Hence $V=\sum_i\lambda_ix/(1+\lambda_ix)^2$, and since
$J(d-J)=\sum_{i\ne j}\xi_i(1-\xi_j)$, we have
$\E[J(d-J)]=\sum_{i\ne j}\lambda_jx/((1+\lambda_ix)(1+\lambda_jx))$. The identity
\eqref{eq:se4} holds for every $x>0$, with $V$ and $J$ taken at activity $x$, since its
proof used only that $x>0$. Therefore, for every $x>0$,
\[
  L(x)=\frac{1}{d^2}\sum_{i=1}^{d}\lambda_i\,\frac{x^2F_H(x)}{(1+\lambda_ix)^2}
  \qquad\text{or}\qquad
  L(x)=\frac{1}{d^2(d-1)}\sum_{i\ne j}\lambda_j\,\frac{x^2F_H(x)}{(1+\lambda_ix)(1+\lambda_jx)}
\]
in the first and in the second case of \eqref{eq:se4} respectively. In the first case
$r\ge2$, so that $(1+\lambda_iz)^2$ divides $F_H(z)=b(z)^r$; in the second case
$(1+\lambda_iz)(1+\lambda_jz)$ divides $b(z)$ for $i\ne j$. So in both formulas the two
sides are polynomials in $x$ which agree for all $x>0$, and hence they are identical. Thus
each $L$ is a linear combination with positive coefficients of polynomials of the form
\begin{equation}\label{eq:se6}
  \Pi(z)=z^2\,\frac{F_H(z)}{(1+\lambda z)(1+\lambda'z)},
\end{equation}
where $(1+\lambda z)$ and $(1+\lambda'z)$ are two different ones among the $N$ linear
factors of $F_H$ (taken from two blocks in the first case, from one block in the second).
We return to the saddle $x$. Let $p_j=\lambda x/(1+\lambda x)$ be the parameters of the $N$
indicators for $H$ at activity $x$, one for each linear factor $1+\lambda z$ of $F_H$, and
let $p,p'$ be those of the two omitted factors. Then
\[
  \frac{\Pi(xe^{it})}{\Pi(x)}=e^{2it}\prod_j{}^{'}(1-p_j+p_je^{it}),
\]
the product being over the remaining $N-2$ factors, while $\phi_H(x,t)$ is the same product
times $ff'$, where $f=1-p+pe^{it}$ and $f'=1-p'+p'e^{it}$. We have
$|e^{it}-f|=(1-p)\,|e^{it}-1|\le|t|$, likewise for $f'$, and
$e^{2it}-ff'=e^{it}(e^{it}-f')+f'(e^{it}-f)$ with $|f'|\le1$; so $|e^{2it}-ff'|\le2|t|$.
The sum of $p_j(1-p_j)$ over the remaining factors is at least $V_H(x)-\frac12$, so as in
the proof of \eqref{eq:charfn} the common product is at most
$\exp(-2(V_H(x)-\frac12)t^2/\pi^2)$ in absolute value for $|t|\le\pi$. Hence
\[
  \Bigl|\frac{\Pi(xe^{it})}{\Pi(x)}-\phi_H(x,t)\Bigr|
  \le2|t|\exp\bigl(-2(V_H(x)-\tfrac12)\,t^2/\pi^2\bigr)\qquad(|t|\le\pi).
\]
By the above, $L_0=\sum_\Pi c_\Pi\,\Pi$ with coefficients $c_\Pi>0$, so that
$L_0(xe^{it})/F_H(x)$ is the sum of the functions $\Pi(xe^{it})/\Pi(x)$ with the positive
coefficients $c_\Pi\,\Pi(x)/F_H(x)$, whose sum is $L_0(x)/F_H(x)=\eta$. Since
$\int_{-\pi}^{\pi}2|t|e^{-\beta t^2}\,dt\le2/\beta$ for $\beta>0$, and since
$V_H(x)-\frac12\ge\frac m5-\frac m{24}$ by \eqref{eq:se0} and $m\ge12$, we obtain
\begin{equation}\label{eq:se7}
  \int_{-\pi}^{\pi}\Bigl|\frac{L_0(xe^{it})}{F_H(x)}-\eta\,\phi_H(x,t)\Bigr|\frac{dt}{2\pi}
  \le\frac{\eta\,\pi}{2(V_H(x)-\frac12)}\le\frac{10\,\eta}{m}.
\end{equation}

\emph{Step 5: conclusion.} Put $\vartheta=320\,(a_0/d)\,m(m+1)$. Since $a_0\le a$ and $a/d$
is negligible, $\vartheta$ tends to zero, and we may assume that $\vartheta\le\frac12$. By
\eqref{eq:se2} and \eqref{eq:se5},
$\sup_{|z|=x}|R(z)|/F_H(x)\le32(a_0/d)^2\le\vartheta\,\eta/m$. By \eqref{eq:se3} at
$z=x$, $\delta(x)=\eta-R(x)/F_H(x)$, so $|\delta(x)-\eta|\le\vartheta\eta/m\le\eta/2$
and $\eta\le2\delta(x)$. Since $(1-\delta(x))\phi_G(x,t)=F_G(xe^{it})/F_H(x)$ and
$\phi_H(x,t)=F_H(xe^{it})/F_H(x)$, we have by \eqref{eq:se3} at $z=xe^{it}$
\[
  \bigl(1-\delta(x)\bigr)\bigl(\phi_H(x,t)-\phi_G(x,t)\bigr)
  =\frac{L_0(xe^{it})-R(xe^{it})}{F_H(x)}-\delta(x)\,\phi_H(x,t).
\]
The right side is the sum of $L_0(xe^{it})/F_H(x)-\eta\,\phi_H(x,t)$, of
$-R(xe^{it})/F_H(x)$ and of $(\eta-\delta(x))\,\phi_H(x,t)$. Hence, by \eqref{eq:se7} and
$|\phi_H|\le1$,
\[
  I(x)\le\frac{10\,\eta}{m}+\frac{2\vartheta\,\eta}{m}\le\frac{22\,\delta(x)}{m}.
\]
On the other hand $5\le k\le N-5$, so that $p_H(x,k)\ge1/(40\sqrt m)$ by
Lemma~\ref{lem:scale}(iv). Therefore $I(x)\le880\,m^{-1/2}\,\delta(x)\,p_H(x,k)$, and for
every $\eps>0$ the inequality \eqref{eq:C1} holds as soon as moreover $m\ge(880/\eps)^2$.
This proves the Fourier bound.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:interior}}

Suppose that the first assertion of the theorem fails for some $\eps_0>0$. Then there is a
sequence of instances at the saddle with $m=\min(k,N-k)\to\infty$ none of which satisfies
\eqref{eq:C1} with $\eps=\eps_0$; the same is true of every subsequence, so no subsequence
satisfies the Fourier bound. We derive a contradiction in several steps. Let $\rho,c,C$ be
the constants of Lemma~\ref{lem:smallactivity}(ii); recall that $\rho\le1$.

First, $T+U\ge1$ and $D(x)>0$ for every term. Indeed, if $T=U=0$ then $F_G=F_H$ by
Lemma~\ref{lem:smallactivity}(i), so that $\phi_G=\phi_H$, $I(x)=0$ and \eqref{eq:C1}
holds. And if $T+U\ge1$ then $D(x)\ge D(y)>0$ for $y=\min(x,\rho/d)$, by the monotonicity
of $D$ and \eqref{eq:gap}.

Second, $D(x)$ is negligible. Otherwise there are a real number $a>0$ and infinitely many
terms with $D(x)>m^{-a}$; these terms form a subsequence which satisfies the Fourier bound
by Lemma~\ref{lem:largedeficit}.

Third, $dx>\rho$ for all but finitely many terms. Otherwise there is a subsequence with
$dx\le\rho$ for all its terms; along it $m\to\infty$ and $D(x)\to0$, by the second step, so
it satisfies the Fourier bound by Lemma~\ref{lem:smallactivity}(iii).

Fourth, $1/d$ is negligible. Indeed, for the terms with $x\ge\rho/d$ the monotonicity of
$D$ and \eqref{eq:gap} at the argument $\rho/d$ give $D(x)\ge D(\rho/d)\ge c\,(T\rho^3d^{-3}+U\rho^4d^{-4})\ge c\rho^4d^{-4}$,
because $T+U\ge1$, $d\ge1$ and $\rho\le1$. Hence $1/d\le\bigl(D(x)/(c\rho^4)\bigr)^{1/4}$
for all but finitely many terms, by the third step, and this is negligible because $D(x)$
is.

Fifth, $k\ge N/2$ for all but finitely many terms. Let $q$, $g$, $V$ be as in
Lemma~\ref{lem:scale}, so that $k=rq$ and $N-k=rg$. Consider a term with $dx>\rho$. By
\eqref{eq:blockscale}, $q\ge xg^2$; if $q<d/2$ then $g>d/2$ and
$q>xd^2/4>\rho d/4$. Thus $q\ge\min(\frac12,\frac\rho4)\,d$ in all cases, and
$k=rq\ge\min(\frac12,\frac\rho4)\,d$ since $r\ge1$. If $k<N/2$ for infinitely many terms,
then for these terms $m=k\ge\min(\frac12,\frac\rho4)\,d$, while $d\ge m^2$ for all but
finitely many terms by the fourth step; so $m\le\max(2,4/\rho)$ for infinitely many terms,
which contradicts $m\to\infty$. Hence $m=N-k$, $g=m/r\le m$ and $q\ge d/2$ for all but
finitely many terms.

Sixth, $d/x$ is polynomially bounded: by \eqref{eq:blockscale} and the fifth step,
$d/x=d(g^2+V)/q\le2(g^2+g)\le2m(m+1)$ for all but finitely many terms.

By the second, fourth and sixth steps, Lemma~\ref{lem:stability} applies with the parameter
$m$ and gives integers $a_1\ge0$ with $a_1/d$ negligible such that $G$ is within $a_1$
edits of $H$ for all but finitely many terms. Since $m=N-k$ for all but finitely many terms,
Lemma~\ref{lem:signed} shows that the sequence satisfies the Fourier bound. This
contradiction proves the first assertion of Theorem~\ref{thm:interior}, and the second
follows from Lemma~\ref{lem:fourier}. \qed

\section{Fixed sizes, few vacancies and localization}\label{sec:few}

Theorem~\ref{thm:interior} leaves the sizes $k$ close to $0$ or to $N$. In this section we
treat bounded $k$ directly, and we extend the Fourier bound to a bounded number $N-k$ of
vacancies when the number $r$ of blocks is large. Together with
Theorem~\ref{thm:interior} this confines possible violations to bounded $r$ and bounded
$N-k$.

\subsection{Fixed sizes}

\begin{proposition}\label{prop:fixedsize}
For every integer $k\ge0$ there is $N_0(k)$ such that $m_k(G)\le m_k(H)$ for all $d$, $r$
and $G$ with $N=dr\ge N_0(k)$.
\end{proposition}

\begin{proof}
For $k\le2$ this is Lemma~\ref{lem:low}, so let $k\ge3$. We consider $d$, $r$ and $G$ with
$N\ge k$, and we put $M=Nd$, the number of edges of $G$ and of $H$; thus $M\ge N\ge k$. In
this proof $C$ denotes positive constants which depend only on $k$ and may change from one
occurrence to the next. For $A\in\{G,H\}$ and $i\ge1$ let $c_i(A)=i\,[z^i]\log F_A$, so that
$zF_A'=\bigl(\sum_{i\ge1}c_i(A)z^i\bigr)F_A$ as formal power series. Comparing the
coefficients of $z^j$,
\begin{equation}\label{eq:newton}
  j\,m_j(A)=\sum_{i=1}^{j}c_i(A)\,m_{j-i}(A)\qquad(j\ge1).
\end{equation}
Let $\Delta_j=m_j(H)-m_j(G)$, and let $\ell_i=c_i(H)-c_i(G)$ as in
Section~\ref{ssec:tree}. Subtracting the relations \eqref{eq:newton} for $H$ and $G$,
\begin{equation}\label{eq:newton2}
  j\,\Delta_j=\sum_{i=1}^{j}\bigl(\ell_i\,m_{j-i}(H)+c_i(G)\,\Delta_{j-i}\bigr)\qquad(j\ge1).
\end{equation}
We measure the defects of $G$ by
\[
  \varsigma=\frac{T}{M^3}+\frac{U}{M^4},
\]
and we use the following three facts, for indices $1\le i\le k$ and $0\le l\le k$. Let
$C_0$ and $B$ be the constants of Lemma~\ref{lem:tree}.

\emph{(a)} We have $c_1(G)=m_1(G)=M$, and by the last assertion of Lemma~\ref{lem:tree},
$|c_i(G)|\le B^iNd^{\,i}=B^iM^i/N^{i-1}\le B^iM^i/N$ for $i\ge2$.

\emph{(b)} We have
\[
  \Bigl|\frac{m_l(H)}{M^l}-\frac1{l!}\Bigr|\le\frac{l^2+1}{N}.
\]
Indeed $m_l(H)\le\binom Ml\le M^l/l!$, with equality for $l\le1$. Let $l\ge2$. A set of
$l$ edges of $H$ which is not a matching contains two edges with a common vertex; there are
$2N\binom d2\le Nd^2$ such pairs of edges, hence at most
$Nd^2\binom M{l-2}\le Nd^2M^{l-2}=M^l/N$ such sets. Moreover
$\binom Ml=\frac{M^l}{l!}\prod_{i=0}^{l-1}(1-\frac iM)\ge\frac{M^l}{l!}\bigl(1-\frac{l^2}{2M}\bigr)$,
because $M\ge l$; and $M\ge N$.

\emph{(c)} By Lemma~\ref{lem:tree} and $d/M=1/N$, we have $\ell_1=\ell_2=0$,
$\ell_3/M^3=3T/M^3$,
\[
  \Bigl|\frac{\ell_4}{M^4}-\frac{U}{2M^4}\Bigr|\le\frac{C_0\,dT}{M^4}\le\frac{C_0\,\varsigma}{N},
  \qquad
  \frac{|\ell_i|}{M^i}\le C_0\,B^i\Bigl(\frac{T}{M^3N^{i-3}}+\frac{U}{M^4N^{i-4}}\Bigr)
  \le\frac{C_0\,B^i\,\varsigma}{N}\quad(i\ge5).
\]
In particular $|\ell_i|/M^i\le C\varsigma$ for all $i\le k$.

We claim that for $3\le j\le k$
\begin{equation}\label{eq:fixedclaim}
  \Bigl|\frac{\Delta_j}{M^j}-\frac{T}{(j-3)!\,M^3}-\frac{U}{8\,(j-4)!\,M^4}\Bigr|
  \le\frac{C\varsigma}{N},
\end{equation}
where the term with $U$ is omitted for $j=3$. We have $\Delta_0=\Delta_1=\Delta_2=0$ by
Lemma~\ref{lem:low}, and then \eqref{eq:newton2} for $j=3$ reads $3\Delta_3=\ell_3$, that
is, $\Delta_3=T$. Let $4\le j\le k$ and assume \eqref{eq:fixedclaim} for the indices from
$3$ to $j-1$; in particular $|\Delta_{j'}|/M^{j'}\le C\varsigma$ for all $j'<j$. We divide
\eqref{eq:newton2} by $M^j$ and write each term as a product of a factor
$\ell_i/M^i$ or $c_i(G)/M^i$ and a factor $m_{j-i}(H)/M^{j-i}$ or
$\Delta_{j-i}/M^{j-i}$. By (a), the term with $c_1(G)$ is $\Delta_{j-1}/M^{j-1}$, and each
term with $c_i(G)$, $i\ge2$, is at most $C\varsigma/N$ in absolute value. By (b) and (c), the
terms with $\ell_1$ and $\ell_2$ vanish, each term with $\ell_i$, $i\ge5$, is at most
$C\varsigma/N$ in absolute value, and the terms with
$\ell_3$ and $\ell_4$ differ by at most $C\varsigma/N$ from $3T/((j-3)!\,M^3)$ and
$U/(2\,(j-4)!\,M^4)$ respectively. Inserting \eqref{eq:fixedclaim} for $j-1$, we see that
$j\Delta_j/M^j$ differs by at most $C\varsigma/N$ from
\[
  \frac{3T}{(j-3)!\,M^3}+\frac{U}{2\,(j-4)!\,M^4}+\frac{T}{(j-4)!\,M^3}+\frac{U}{8\,(j-5)!\,M^4}
  =j\Bigl(\frac{T}{(j-3)!\,M^3}+\frac{U}{8\,(j-4)!\,M^4}\Bigr),
\]
where the last term on the left is absent for $j=4$. This proves \eqref{eq:fixedclaim}.

Since $(j-4)!\le(j-3)!$, the sum of the two terms subtracted in \eqref{eq:fixedclaim} is
at least $\varsigma/(8\,(j-3)!)$ for $j\ge4$. Consequently, for $k\ge4$ there is a constant
$C_k$ depending only on $k$ such that
\[
  \frac{\Delta_k}{M^k}\ge\varsigma\Bigl(\frac{1}{8\,(k-3)!}-\frac{C_k}{N}\Bigr).
\]
Hence $\Delta_3=T\ge0$ for $N\ge3$, and for $k\ge4$ we have $\Delta_k\ge0$ as soon as
$N\ge\max\bigl(k,\,8\,(k-3)!\,C_k\bigr)$.
\end{proof}

\subsection{A bounded number of vacancies}\label{ssec:fewvac}

We use the notions of an instance at the saddle and of a sequence of instances satisfying
the Fourier bound from Section~\ref{ssec:criterion}; the latter makes no assumption on the
behaviour of $k$ and $N-k$ along the sequence. In this subsection the number $N-k$ of
vacancies is constant and $r\to\infty$.

We fix the notation for this subsection. Consider an instance at the saddle. For
$A\in\{G,H\}$ write $F_A(z)=\prod_{j=1}^{N}(1+x_j^Az)$ with $x_j^A\ge0$, by
Lemma~\ref{lem:roots}, and put $\pi_j^A=1/(1+x_j^Ax)\in(0,1]$. In the random matching of
$A$ at activity $x$, the number of vacancies $N-|M|$ is a sum of $N$ independent indicators
with parameters $\pi_j^A$. Let
\[
  a_A=\sum_{j=1}^{N}\pi_j^A,\qquad Q_A=\sum_{j=1}^{N}(\pi_j^A)^2,\qquad
  \Upsilon_A(u)=\prod_{j=1}^{N}\bigl(1+(u-1)\pi_j^A\bigr)\quad(u\in\mathbb C).
\]
Since $1+x_j^Axe^{it}=(1+x_j^Ax)\,e^{it}\bigl(1+(e^{-it}-1)\pi_j^A\bigr)$ and
$1+x_j^Ax/u=(1+x_j^Ax)\,u^{-1}\bigl(1+(u-1)\pi_j^A\bigr)$, we have
\begin{equation}\label{eq:upsilon}
  \phi_A(x,t)=e^{iNt}\,\Upsilon_A(e^{-it})\quad(t\in\R),\qquad
  \frac{F_A(x/u)}{F_A(x)}=u^{-N}\,\Upsilon_A(u)\quad(u>0).
\end{equation}
For $H$ we use the factorization of $F_H=b^r$ which repeats $r$ times the factorization
$b(z)=\prod_{i=1}^{d}(1+\lambda_iz)$, $\lambda_i\ge0$, given by Lemma~\ref{lem:roots} for
one block $K_{d,d}$. Then the parameters
$\pi_j^H$ are the $d$ numbers $1/(1+\lambda_ix)$, each taken $r$ times. Their sum is
$a_H=N-\mu_H(x)=N-k$, so that the sum of the $d$ numbers belonging to one block is
$(N-k)/r$. Hence, if $N-k=s$,
\begin{equation}\label{eq:blockvac}
  a_H=s,\qquad \pi_j^H\le\frac sr\quad(1\le j\le N),\qquad Q_H\le\frac sr\,a_H=\frac{s^2}{r}.
\end{equation}

\begin{lemma}\label{lem:fixedvac}
Let $s\ge1$ be an integer, and put
\begin{equation}\label{eq:poisson}
  \varpi_s=e^{-s}\frac{s^s}{s!}.
\end{equation}
\textup{(i)} For every instance at the saddle with $N-k=s$,
\[
  \bigl|p_H(x,k)-\varpi_s\bigr|\le\frac{8s^2}{r}.
\]
\textup{(ii)} Let $D_1\ge0$ be a real number and $\Lambda=4e^{D_1+s^2}(D_1+s)$. For every instance at
the saddle with $N-k=s$ and $D(x)\le D_1$, and for every real $t$,
\[
  \bigl|\phi_H(x,t)-\phi_G(x,t)\bigr|
  \le\frac{12s^2}{r}+\frac{8\Lambda}{r^{1/2}}+\frac{4(D_1+\Lambda)}{r^{1/4}}.
\]
\textup{(iii)} Consider a sequence of instances at the saddle with $N-k=s$ for all terms,
with $r\to\infty$ and $d\to\infty$, and integers $a\ge0$ with $a/d\to0$ such that, for all
but finitely many terms, $G$ is within $a$ edits of $H$. Then the sequence satisfies the
Fourier bound.

\noindent\textup{(iv)} For every $\eps>0$ there is an integer $R=R(s,\eps)$ such that
\eqref{eq:C1} holds for every instance at the saddle with $N-k=s$ and $r\ge R$.
\end{lemma}

\begin{proof}
We first show that for every complex number $u$ with $|u|\le1$ and all real numbers
$\pi_1,\dots,\pi_h\in[0,1]$,
\begin{equation}\label{eq:poissonapprox}
  \Bigl|\prod_{j=1}^{h}\bigl(1+(u-1)\pi_j\bigr)-\exp\Bigl((u-1)\sum_{j=1}^{h}\pi_j\Bigr)\Bigr|
  \le8\sum_{j=1}^{h}\pi_j^2 .
\end{equation}
The numbers $\alpha_j=1+(u-1)\pi_j=(1-\pi_j)+\pi_ju$ and $\beta_j=e^{(u-1)\pi_j}$ have
absolute value at most $1$, the latter because $\re u\le1$. For such numbers,
$\bigl|\prod_j\alpha_j-\prod_j\beta_j\bigr|\le\sum_j|\alpha_j-\beta_j|$, by induction on $h$
and the identity
$\alpha\alpha'-\beta\beta'=\alpha(\alpha'-\beta')+(\alpha-\beta)\beta'$. It remains to see
that $|\alpha_j-\beta_j|\le8\pi_j^2$. Put $w=(u-1)\pi_j$, so that $|w|\le2\pi_j$. If
$\pi_j\le\frac12$, then $|w|\le1$ and
$|e^{w}-1-w|\le\sum_{l\ge2}|w|^l/l!\le|w|^2\le4\pi_j^2$. If $\pi_j>\frac12$, then
$|\alpha_j-\beta_j|\le2<8\pi_j^2$.

(i) Since $p_H(x,k)=\int_{-\pi}^{\pi}e^{-ikt}\phi_H(x,t)\,dt/(2\pi)$ and $N-k=s$,
\eqref{eq:upsilon} gives
\[
  p_H(x,k)=\int_{-\pi}^{\pi}e^{ist}\,\Upsilon_H(e^{-it})\,\frac{dt}{2\pi},
  \qquad
  \varpi_s=\int_{-\pi}^{\pi}e^{ist}\exp\bigl(s(e^{-it}-1)\bigr)\,\frac{dt}{2\pi};
\]
the second formula holds because $e^{s(u-1)}=\sum_{l\ge0}e^{-s}s^lu^l/l!$, uniformly on the
unit circle. By \eqref{eq:poissonapprox} and \eqref{eq:blockvac}, the two integrands differ
by at most $8Q_H\le8s^2/r$ in absolute value.

(ii) Write $D=D(x)$; then $0\le D\le D_1$. For real $v\ge0$ put
\[
  \Xi(v)=\log\Upsilon_G(1+v)-\log\Upsilon_H(1+v)
  =\sum_{j}\log\bigl(1+v\pi_j^G\bigr)-\sum_{j}\log\bigl(1+v\pi_j^H\bigr).
\]
By the second relation in \eqref{eq:upsilon} for $G$ and for $H$,
$\Xi(v)=D(x)-D\bigl(x/(1+v)\bigr)$. Since the deficit is nonnegative and nondecreasing on
$[0,\infty)$,
\begin{equation}\label{eq:Xi}
  0\le\Xi(v)\le D\quad(v\ge0),\qquad \Xi(v)\le\Xi(v')\quad(0\le v\le v').
\end{equation}
We derive four consequences.

\emph{The mean for $G$ is bounded.} For $0\le y\le1$ we have $y/2\le\log(1+y)\le y$. Hence,
by \eqref{eq:Xi} at $v=1$,
\[
  \tfrac12a_G\le\sum_j\log\bigl(1+\pi_j^G\bigr)=\Xi(1)+\sum_j\log\bigl(1+\pi_j^H\bigr)\le D+s .
\]

\emph{Every parameter for $G$ is small.} Let
$\psi(y)=2\log(1+y)-\log(1+2y)=\log\bigl(1+y^2/(1+2y)\bigr)$ for $y\ge0$. Then
$0\le\psi(y)\le y^2$, and $\psi(y)\ge\log(y/2)$ for $y>0$, because
$2(1+y)^2\ge y(1+2y)$. For $v>0$, by \eqref{eq:Xi},
\[
  \sum_j\psi\bigl(v\pi_j^G\bigr)-\sum_j\psi\bigl(v\pi_j^H\bigr)=2\,\Xi(v)-\Xi(2v)\le\Xi(v)\le D .
\]
All terms of the first sum are nonnegative, and the second sum is at most $v^2Q_H$. Taking
$v=r^{1/2}$ and using $Q_H\le s^2/r$ we obtain, for every $j$,
\[
  \log\frac{r^{1/2}\pi_j^G}{2}\le\psi\bigl(r^{1/2}\pi_j^G\bigr)\le D+s^2,
  \qquad\text{that is,}\qquad \pi_j^G\le\frac{2e^{D+s^2}}{r^{1/2}} .
\]
Together with the bound for $a_G$ this gives
\begin{equation}\label{eq:QG}
  Q_G\le a_G\max_j\pi_j^G\le\frac{4e^{D+s^2}(D+s)}{r^{1/2}}\le\frac{\Lambda}{r^{1/2}} .
\end{equation}

\emph{The mean for $G$ is at least $s$.} For $y\ge0$ we have
$y-y^2/2\le\log(1+y)\le y$. Hence, for $v>0$, by \eqref{eq:Xi},
$0\le\Xi(v)\le v\,a_G-v\,s+\frac12v^2Q_H$. Dividing by $v$ and letting $v\to0$ we get
$a_G\ge s$.

\emph{The mean for $G$ is close to $s$.} By the same inequalities for the logarithm, used
the other way,
$v\,a_G-\frac12v^2Q_G-v\,s\le\Xi(v)\le D$ for $v>0$. With $v=r^{1/4}$ and \eqref{eq:QG},
\begin{equation}\label{eq:aG}
  0\le a_G-s\le\frac{D}{r^{1/4}}+\frac{r^{1/4}Q_G}{2}\le\frac{D_1+\Lambda}{r^{1/4}} .
\end{equation}

Now let $t$ be real and $u=e^{-it}$. By \eqref{eq:upsilon},
$|\phi_H(x,t)-\phi_G(x,t)|=|\Upsilon_H(u)-\Upsilon_G(u)|$. By \eqref{eq:poissonapprox},
$\Upsilon_H(u)$ differs from $e^{(u-1)s}$ by at most $8Q_H$, and $\Upsilon_G(u)$ differs
from $e^{(u-1)a_G}$ by at most $8Q_G$. For complex numbers $\alpha,\beta$ with nonpositive
real parts we have
$|e^{\alpha}-e^{\beta}|=\bigl|(\alpha-\beta)\int_0^1e^{\beta+\theta(\alpha-\beta)}\,d\theta\bigr|
\le|\alpha-\beta|$; hence $|e^{(u-1)s}-e^{(u-1)a_G}|\le2\,(a_G-s)$. Altogether, by
\eqref{eq:blockvac}, \eqref{eq:QG} and \eqref{eq:aG},
\[
  \bigl|\phi_H(x,t)-\phi_G(x,t)\bigr|\le8Q_H+8Q_G+2\,(a_G-s)
  \le\frac{8s^2}{r}+\frac{8\Lambda}{r^{1/2}}+\frac{2(D_1+\Lambda)}{r^{1/4}},
\]
which is at most the bound stated in (ii).

(iii) Let $g$, $q$, $V$ be as in Lemma~\ref{lem:scale}(i) for one block at the activity
$x$. Since $F_H=b^r$, we have $k=\mu_H(x)=rq$ and $s=N-k=rg$. We consider terms so far in
the sequence that
\[
  r\ge4s,\qquad r\ge\frac{16s^2}{\varpi_s},\qquad d\ge2,\qquad 1280\,a\le d,
\]
and that $G$ is within $a$ edits of $H$. Then $g=s/r\le\frac14$ and
$q=d-g\ge d-\frac14\ge g$, so that $\min(g,q)=g$, and \eqref{eq:blockscale} gives
\begin{equation}\label{eq:fv0}
  \frac g5\le V\le g,\qquad x=\frac{q}{g^2+V}\ge\frac{q}{g(g+1)}\ge\frac{d}{2g(g+1)}\ge d ,
\end{equation}
where we used $q\ge d/2$ and $2g(g+1)\le\frac58$. Moreover $p_H(x,k)\ge\varpi_s/2$ by (i).

As in the proof of Lemma~\ref{lem:signed}, replacing $H$ by an isomorphic graph we assume
that $H$ itself is a graph on $V(G)$ with
$a_0:=|E(G)\setminus E(H)|=|E(H)\setminus E(G)|\le a$. If $a_0=0$ then $G=H$ and both sides
of \eqref{eq:C1} vanish, so let $a_0\ge1$. We have $8a_0\le d$. Steps~1 and~2 of the proof
of Lemma~\ref{lem:signed} and its Step~3 up to \eqref{eq:se4} use only that $x>0$ and
$8a_0\le d$. They give polynomials $L_0$ and $R$ with
\begin{equation}\label{eq:fvsplit}
  F_H(z)-F_G(z)=L_0(z)-R(z),\qquad
  \sup_{|z|=x}\frac{|R(z)|}{F_H(x)}\le32\Bigl(\frac{a_0}{d}\Bigr)^2 ,
\end{equation}
where $L_0$ is a sum of $a_0$ polynomials $L$, for each of which $L(x)/F_H(x)$ is given
by \eqref{eq:se4}. We bound the two expressions in \eqref{eq:se4} from below by means of
\eqref{eq:fv0}. First,
\[
  \frac{x\,V}{d^2}\ge\frac{d}{2g(g+1)}\cdot\frac{g}{5d^2}=\frac{1}{10\,(g+1)\,d}\ge\frac1{20\,d}.
\]
Second, in the notation of \eqref{eq:se4},
$\E[J(d-J)]=dg-g^2-V=gq-V\ge g(q-1)\ge g\bigl(d-\frac54\bigr)\ge gd/3$, because $d\ge2$,
and therefore
\[
  \frac{x\,\E[J(d-J)]}{d^2(d-1)}\ge\frac{d}{2g(g+1)}\cdot\frac{g}{3d(d-1)}
  =\frac{1}{6\,(g+1)(d-1)}\ge\frac1{20\,d}.
\]
Hence
\begin{equation}\label{eq:fveta}
  \eta:=\frac{L_0(x)}{F_H(x)}\ge\frac{a_0}{20\,d}.
\end{equation}

Next we compare $L_0$ with $F_H$ on the circle $|z|=x$. By Step~4 of the proof of
Lemma~\ref{lem:signed} up to \eqref{eq:se6}, which uses only the identity \eqref{eq:se4}
at every positive activity, each $L$ is a linear combination with positive coefficients of
polynomials $\Pi$ of the form \eqref{eq:se6}. Thus $L_0=\sum_\Pi c_\Pi\,\Pi$ with
$c_\Pi>0$, and the numbers
$c_\Pi\,\Pi(x)/F_H(x)$ are positive and have the sum $\eta$. Fix one polynomial $\Pi$. It is
obtained from $F_H$ by replacing two of the $N$ linear factors $1+\lambda z$ by $z$.
Dividing by the values at $x$, we see that $\Pi(xe^{it})/\Pi(x)$ is obtained from
$\phi_H(x,t)=\prod_j(1-p_j+p_je^{it})$, where $p_j=1-\pi_j^H$, by replacing two factors
$f=1-p+pe^{it}$ and $f'=1-p'+p'e^{it}$ by $e^{it}$. Since
$|e^{it}-f|=(1-p)\,|e^{it}-1|\le2s/r$ by \eqref{eq:blockvac}, and likewise for $f'$, since
$e^{2it}-ff'=e^{it}(e^{it}-f')+f'(e^{it}-f)$, and since all factors have absolute value at
most $1$, we get $|\Pi(xe^{it})/\Pi(x)-\phi_H(x,t)|\le4s/r$. Summing over $\Pi$ with the
weights $c_\Pi\,\Pi(x)/F_H(x)$,
\begin{equation}\label{eq:fvshape}
  \sup_{t\in\R}\Bigl|\frac{L_0(xe^{it})}{F_H(x)}-\eta\,\phi_H(x,t)\Bigr|\le\frac{4s}{r}\,\eta .
\end{equation}

Put $\vartheta=640\,a_0/d\le\frac12$. By \eqref{eq:fvsplit} and \eqref{eq:fveta},
$\sup_{|z|=x}|R(z)|/F_H(x)\le32(a_0/d)^2\le\vartheta\,\eta$. By the first relation in
\eqref{eq:fvsplit} at $z=x$ we have $\delta(x)=\eta-R(x)/F_H(x)$, so that
$|\delta(x)-\eta|\le\vartheta\eta$ and $\eta\le2\delta(x)$. Since
$(1-\delta(x))\,\phi_G(x,t)=F_G(xe^{it})/F_H(x)$, the same relation at $z=xe^{it}$ gives
\[
  \bigl(1-\delta(x)\bigr)\bigl(\phi_H(x,t)-\phi_G(x,t)\bigr)
  =\Bigl(\frac{L_0(xe^{it})}{F_H(x)}-\eta\,\phi_H(x,t)\Bigr)-\frac{R(xe^{it})}{F_H(x)}
   +\bigl(\eta-\delta(x)\bigr)\phi_H(x,t).
\]
By \eqref{eq:fvshape} and $|\phi_H|\le1$, the right side is at most
$(4s/r+2\vartheta)\,\eta$ in absolute value. Integrating over $t$ and using
$\eta\le2\delta(x)$ and $p_H(x,k)\ge\varpi_s/2$,
\[
  I(x)\le2\Bigl(\frac{4s}{r}+\frac{1280\,a}{d}\Bigr)\delta(x)
  \le\frac4{\varpi_s}\Bigl(\frac{4s}{r}+\frac{1280\,a}{d}\Bigr)\,\delta(x)\,p_H(x,k).
\]
The factor in front of $\delta(x)\,p_H(x,k)$ tends to zero along the sequence, which is
the Fourier bound.

(iv) Suppose that the assertion fails for some $\eps_0>0$. Then for every integer $R\ge1$
there is an instance at the saddle with $N-k=s$ and $r\ge R$ which does not satisfy
\eqref{eq:C1} with $\eps=\eps_0$. These instances form a sequence with $r\to\infty$, and
neither this sequence nor any subsequence of it satisfies the Fourier bound. In every term
$F_G\ne F_H$, since otherwise $\phi_G=\phi_H$ and $\delta(x)=0$, so that both sides of
\eqref{eq:C1} vanish; hence $T+U\ge1$ by Lemma~\ref{lem:smallactivity}(i).
By (i), $p_H(x,k)\to\varpi_s>0$. Write $D=D(x)$. Passing to a subsequence, we may assume
that $D$ tends to a limit $D_*\in[0,\infty]$. We show that in each of the following three
cases all but finitely many terms satisfy \eqref{eq:C1} with $\eps=\eps_0$, which is a
contradiction.

\emph{The case $D_*=\infty$.} Since $|\phi_G|\le1$ and $|\phi_H|\le1$, we have
$I(x)\le2(1-\delta(x))=2e^{-D}\to0$, while $\delta(x)\,p_H(x,k)\to\varpi_s$.

\emph{The case $0<D_*<\infty$.} For all but finitely many terms $D\le D_*+1$. By (ii) with
$D_1=D_*+1$ and since $r\to\infty$, we have $\sup_t|\phi_H(x,t)-\phi_G(x,t)|\to0$. Hence
$I(x)\le\sup_t|\phi_H(x,t)-\phi_G(x,t)|\to0$, while
$\delta(x)\,p_H(x,k)\to(1-e^{-D_*})\,\varpi_s>0$.

\emph{The case $D_*=0$.} We discard the finitely many terms with $r<4s$ or $D\ge1$. As in
the proof of (iii), $r\ge4s$ implies \eqref{eq:fv0}; in particular $x\ge d\ge1$. Let
$\rho\le1$ and $c$ be the constants of Lemma~\ref{lem:smallactivity}(ii). Since
$x\ge1\ge\rho/d$ and the deficit is nondecreasing, \eqref{eq:gap} at the argument $\rho/d$,
together with $T+U\ge1$ and $\rho\le1\le d$, gives
\[
  D\ge D(\rho/d)\ge c\,\bigl(T\rho^3d^{-3}+U\rho^4d^{-4}\bigr)\ge c\,\rho^4d^{-4}>0 .
\]
We introduce the parameter $m_*=\log(1/D)$, which is positive and tends to infinity;
negligible and polynomially bounded quantities are understood with respect to $m_*$.
Since every power of $m_*$ times $e^{-m_*/4}$ tends to $0$ as $m_*\to\infty$, the quantities
\[
  D=e^{-m_*}\qquad\text{and}\qquad \frac1d\le\Bigl(\frac{D}{c\,\rho^4}\Bigr)^{1/4}
  =\bigl(c\,\rho^4\bigr)^{-1/4}e^{-m_*/4}
\]
are negligible, and $d/x\le1$ is polynomially bounded. By Lemma~\ref{lem:stability} there
are integers $a\ge0$ such that $a/d$ is negligible and, for all but finitely many terms,
$G$ is within $a$ edits of $H$. In particular $a/d\to0$ and $d\to\infty$. Thus the
hypotheses of (iii) hold, and the sequence satisfies the Fourier bound.
\end{proof}

\begin{theorem}\label{thm:manyblocks}
For every $\eps>0$ there is an integer $K$, depending only on $\eps$, such that for all
$d$, $r$, $G$ and every integer $0<k<N$ with
\[
  k\ge K\qquad\text{and}\qquad r+(N-k)\ge K,
\]
the saddle $x$ for $k$ satisfies $I(x)\le\eps\,\delta(x)\,p_H(x,k)$. Consequently there is
an absolute constant $K_2$ such that $m_k(G)\le m_k(H)$ whenever $0<k<N$, $k\ge K_2$ and
$r+(N-k)\ge K_2$.
\end{theorem}

\begin{proof}
Let $K'=K'(\eps)$ be the integer $K$ given by Theorem~\ref{thm:interior} for this $\eps$, and
for each integer $s$ with $1\le s<K'$ let $R(s)=R(s,\eps)$ be the integer given by
Lemma~\ref{lem:fixedvac}(iv). Put
\[
  K=K'+\max_{1\le s<K'}R(s),
\]
where the maximum of the empty set is $0$. Let $0<k<N$ with $k\ge K$ and $r+(N-k)\ge K$,
and let $x$ be the saddle for $k$. If $N-k\ge K'$, then $K'\le k\le N-K'$ and
\eqref{eq:C1} holds by Theorem~\ref{thm:interior}. Otherwise $s=N-k$ satisfies
$1\le s<K'$ and $r\ge K-s>R(s)$, and \eqref{eq:C1} holds by the choice of $R(s)$. The
second assertion follows from the first with $\eps=1$ and Lemma~\ref{lem:fourier}.
\end{proof}

\subsection{Localization}

\begin{corollary}\label{cor:localization}
There is an absolute constant $C_*$ such that for all $d$, $r$, $G$ and $k$ with
$m_k(G)>m_k(H)$ we have
\[
  1\le r\le C_*,\qquad k<N\qquad\text{and}\qquad N-k\le C_* .
\]
\end{corollary}

\begin{proof}
Suppose that $m_k(G)>m_k(H)$. Then $r\ge1$, since for $r=0$ both graphs are empty, and
$k\le N$, since no matching has more than $N$ edges. Moreover $k\ne N$ by
Proposition~\ref{prop:perfect}, and $k\ge3$ by Lemma~\ref{lem:low}. Thus $0<k<N$. Let
$K_2$ be the constant of Theorem~\ref{thm:manyblocks}. If $k\ge K_2$, then
$r+(N-k)<K_2$ by that theorem, so that $r<K_2$ and $N-k<K_2$. If $k<K_2$, then
Proposition~\ref{prop:fixedsize} gives $N<N_0(k)\le N_1:=\max_{j<K_2}N_0(j)$, and both $r$
and $N-k$ are at most $N$, because $d\ge1$. So $C_*=\max(K_2,N_1)$ has the required
property.
\end{proof}

\section{Fixed numbers of blocks and vacancies}\label{sec:fixed}

In this section $r\ge1$ and $L\ge1$ are fixed integers, and we write
\[
  k=dr-L,\qquad Z=(d!)^r\,d^{L}.
\]
The constants $c,C,C',\dots$ and the thresholds $d_0$ may depend on $r$ and $L$ and on the
parameters named in each statement, but not on $d$ or on the graphs. The section is
independent of Sections~\ref{sec:interior} and~\ref{sec:few}; from
Section~\ref{sec:prelim} it uses only the notion of a supported permutation and the first
inequality in \eqref{eq:pmsq}. The polynomial $b$ and the notation of
Sections~\ref{sec:interior} and~\ref{sec:few} do not occur here; several letters used there,
among them $A$, $D$, $J$, $M$, $T$, $U$, $m$ and $\tau$, are given new meanings below, each
where it is introduced.

\begin{theorem}\label{thm:fixed}
For all integers $r\ge1$ and $L\ge1$ there is $d_0=d_0(r,L)$ such that for every $d\ge d_0$
and every $d$-regular graph $G$ on $2dr$ vertices,
\[
  m_{dr-L}(G)\le m_{dr-L}(rK_{d,d}).
\]
\end{theorem}

We shall see that $m_k(H)$ is of order $Z$ (Lemma~\ref{lem:residual}). The proof has two
parts. In Subsections~\ref{ssec:reveal}--\ref{ssec:partition} we show that a graph $G$ with
$m_k(G)\ge cZ$ is close to a union of complete bipartite graphs or cliques on $2r$ classes
of nearly equal size. In Subsections~\ref{ssec:residual}--\ref{ssec:firstscale} we compare
$m_k(G)$ and $m_k(H)$ for such graphs.

\subsection{Revealing a random permutation}\label{ssec:reveal}

Let $A$ be a graph on a finite set $W$ with all degrees $d_i\ge1$. We write
$A_{ij}=\one_{i\sim j}$ and use the letter $A$ also for the adjacency matrix. Recall from
the proof of Proposition~\ref{prop:perfect} that a permutation $\sigma$ of $W$ is supported
on $A$ if $\sigma(i)\sim i$ for all $i$. Let $\Omega$ be a nonempty set of supported
permutations and put
\[
  \Brev(\Omega)=\sum_{i\in W}\frac{\log(d_i!)}{d_i}-\log|\Omega| .
\]
We shall see in Lemma~\ref{lem:reveal}(i) that $\Brev(\Omega)\ge0$; compare the second
inequality in \eqref{eq:pmsq}. Let $0<p\le1$. Let $\sigma$ be uniformly distributed in
$\Omega$ and let $R$ be a random subset of $W$, independent of $\sigma$, containing each
element independently with probability $p$. The \emph{information} consists of $R$ and of
the restriction of $\sigma$ to $W\setminus R$; it determines the set
$\sigma(R)=W\setminus\sigma(W\setminus R)$. Given the information, $\sigma$ is uniformly
distributed in the set of those $\sigma'\in\Omega$ that agree with $\sigma$ on
$W\setminus R$, and each of them maps $R$ onto $\sigma(R)$. For $i\in R$ and
$j\in\sigma(R)$ let
\[
  Q_{ij}=\Pr\bigl(\sigma(i)=j\,\big|\,\text{information}\bigr),\qquad
  U_{ij}=\frac{A_{ij}}{s_i},\qquad s_i=\sum_{j\in\sigma(R)}A_{ij} .
\]
Here $s_i\ge1$ for $i\in R$, because $\sigma(i)$ is a neighbour of $i$ in $\sigma(R)$. The
number $Q_{ij}$ is the proportion of the permutations $\sigma'$ above with $\sigma'(i)=j$.
It vanishes unless $A_{ij}=1$, and
\begin{equation}\label{eq:Qsums}
  \sum_{j\in\sigma(R)}Q_{ij}=1\quad(i\in R),\qquad
  \sum_{i\in R}Q_{ij}=1\quad(j\in\sigma(R)).
\end{equation}
Thus, for $i\in R$, both $Q_{i\cdot}$ and $U_{i\cdot}$ are probability distributions on
$\sigma(R)$, the second being uniform on the $s_i$ neighbours of $i$ in $\sigma(R)$ and the
first being supported on them. We put
\begin{equation}\label{eq:KJ}
  \mathcal K=\sum_{i\in R}\sum_{j\in\sigma(R)}Q_{ij}\log\frac{Q_{ij}}{U_{ij}},
  \qquad J(p)=\E\,\mathcal K,
\end{equation}
with the convention $0\log0=0$. The inner sum is the divergence of $Q_{i\cdot}$ from
$U_{i\cdot}$, so $\mathcal K\ge0$. We also write
\[
  M_{ij}=\Pr(\sigma(i)=j),\qquad P_{ij}=\frac{A_{ij}}{d_i}\qquad(i,j\in W).
\]

\begin{lemma}\label{lem:reveal}
With the notation above the following holds.
\begin{enumerate}
\item[\textup{(i)}] $\displaystyle\Brev(\Omega)=\int_0^1J(p)\,\frac{dp}{p}$. In particular,
if $0<\alpha<\alpha'\le1$ and $J(p)\ge c$ for all $p\in[\alpha,\alpha']$, then
$\Brev(\Omega)\ge c\log(\alpha'/\alpha)$.
\item[\textup{(ii)}] With $T_j=\sum_{i\in R}U_{ij}$ for $j\in\sigma(R)$,
\[
  \mathcal K\ge\frac12\sum_{i\in R}\sum_{j\in\sigma(R)}\frac{(Q_{ij}-U_{ij})^2}{Q_{ij}+U_{ij}}
  \ge\frac12\sum_{j\in\sigma(R)}\frac{(1-T_j)^2}{1+T_j},
\]
where terms with vanishing denominator are zero.
\item[\textup{(iii)}] If all degrees are at least $4$, then
$\displaystyle\sum_{i,j\in W}\frac{(M_{ij}-P_{ij})^2}{M_{ij}+P_{ij}}\le32\,\Brev(\Omega)$.
\item[\textup{(iv)}] Let $f\colon W\to[-1,1]$ be a fixed function and $0<p<1$. Put, for
$i\in R$,
\[
  g_i=\sum_{j\in\sigma(R)}U_{ij}f_j,\qquad
  D_f=\sum_{i\in R}\bigl(g_i-f_{\sigma(i)}\bigr),\qquad
  V_f=\sum_{i\in R}\sum_{j\in\sigma(R)}U_{ij}(f_j-g_i)^2 .
\]
Then $\E|D_f|\le4\bigl(\sqrt{J(p)\,\E V_f}+J(p)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The function $J$ is a polynomial in $p$, and $J(0)=0$ because $\mathcal K=0$ when $R$
is empty; hence $J(p)/p$ is a polynomial and the integral is a proper one. Let
$(\tau_i)_{i\in W}$ be independent random variables, uniform in $[0,1]$ and independent of
$\sigma$; almost surely they are distinct. For $i\in W$ let $R_i$ consist of $i$ and of the
$h\ne i$ with $\tau_h<\tau_i$. We reveal the values $\sigma(i)$ in the order of decreasing
$\tau_i$, so that the values revealed before $\sigma(i)$ are the values of $\sigma$ on
$W\setminus R_i$. For fixed values of the $\tau_i$, the chain rule expresses the entropy
$\log|\Omega|$ of $\sigma$ as the sum over $i$ of the conditional entropy of $\sigma(i)$
given the restriction of $\sigma$ to $W\setminus R_i$. Given this restriction, the
distribution of $\sigma(i)$ is the row $Q_{i\cdot}$ formed with the set $R_i$ in place of
$R$. Writing $\operatorname{Ent}$ for the entropy of a distribution and averaging over the
$\tau_i$, we get $\log|\Omega|=\sum_i\E\operatorname{Ent}(Q_{i\cdot})$, where
$Q_{i\cdot}$ is formed with $R_i$. Conditionally on $\tau_i=p$, the set $R_i$ contains
$i$ and each $h\ne i$ independently with probability $p$, independently of $\sigma$; that
is, it is distributed as $R$ conditioned on $i\in R$. Therefore
\[
  \log|\Omega|=\sum_{i\in W}\int_0^1\E\bigl[\operatorname{Ent}(Q_{i\cdot})\,\big|\,i\in R\bigr]\,dp .
\]
Next fix $\sigma$ and $i$. The $d_i$ neighbours of $i$ are the images under $\sigma$ of
$d_i$ elements of $W$, one of which is $i$, and the number $s_i$ formed with $R_i$ counts
those of these elements $h$ for which $\tau_h\le\tau_i$. As in the proof of
Proposition~\ref{prop:perfect}, the rank of $\tau_i$ among these $d_i$ independent times is
uniform on $\{1,\dots,d_i\}$, so that
$\log(d_i!)/d_i=\int_0^1\E[\log s_i\mid i\in R]\,dp$. For $i\in R$ the distribution
$Q_{i\cdot}$ is supported on the $s_i$ neighbours $j$ of $i$ in $\sigma(R)$, for which
$U_{ij}=1/s_i$; hence
$\sum_jQ_{ij}\log(Q_{ij}/U_{ij})=\log s_i-\operatorname{Ent}(Q_{i\cdot})$. Since the
conditional expectation of a variable $Y$ given $i\in R$ is $\E[Y\one_{i\in R}]/p$,
subtracting the two formulas gives
\[
  \Brev(\Omega)=\int_0^1\E\Bigl[\sum_{i\in R}\bigl(\log s_i-\operatorname{Ent}(Q_{i\cdot})\bigr)\Bigr]\frac{dp}{p}
  =\int_0^1J(p)\,\frac{dp}{p}.
\]
The second statement follows since $J\ge0$ on $(0,1]$ and
$\int_\alpha^{\alpha'}dp/p=\log(\alpha'/\alpha)$.

(ii) For real $x\ge0$ and $y>0$ put $\varphi(x)=x\log(x/y)-x+y$. We claim that
$\varphi(x)\ge(x-y)^2/(2(x+y))$. Indeed $\varphi(y)=\varphi'(y)=0$ and
$\varphi''(t)=1/t$, so that $\varphi(x)=\int_y^x(x-t)\,dt/t$ for $x>0$; for $t$ between $x$
and $y$ we have $1/t\ge1/(x+y)$, which gives the claim for $x>0$, and for $x=0$ it reads
$y\ge y/2$. We apply it to $x=Q_{ij}$ and $y=U_{ij}$ for the pairs $i\in R$, $j\in\sigma(R)$
with $A_{ij}=1$, for which $U_{ij}=1/s_i>0$; for the other pairs $Q_{ij}=U_{ij}=0$. Since
$\sum_jQ_{ij}=\sum_jU_{ij}=1$ for $i\in R$, the sum of
$Q_{ij}\log(Q_{ij}/U_{ij})-Q_{ij}+U_{ij}$ over these pairs is $\mathcal K$, and the first
inequality follows. For the second, fix $j\in\sigma(R)$. By
\eqref{eq:Qsums}, $1-T_j=\sum_{i\in R}(Q_{ij}-U_{ij})$, and by the Cauchy--Schwarz
inequality
\[
  (1-T_j)^2\le\sum_{i\in R}\frac{(Q_{ij}-U_{ij})^2}{Q_{ij}+U_{ij}}\cdot\sum_{i\in R}(Q_{ij}+U_{ij})
  =(1+T_j)\sum_{i\in R}\frac{(Q_{ij}-U_{ij})^2}{Q_{ij}+U_{ij}} .
\]

(iii) Fix $i\in W$ and $\frac12\le p<1$ and condition on $i\in R$; extend $Q_{i\cdot}$ and
$U_{i\cdot}$ by zero outside $\sigma(R)$. Since $R$ is independent of $\sigma$, the
conditional mean of $Q_{ij}$ is $M_{ij}$. Given $\sigma$, the neighbour $\sigma(i)$ of $i$
belongs to $\sigma(R)$ and each of the other $d_i-1$ neighbours belongs to it independently
with probability $p$, so that $s_i-1$ is a binomial variable with parameters $d_i-1$ and
$p$. Since $\binom al/(l+1)=\binom{a+1}{l+1}/(a+1)$, the mean of $1/(1+Y)$ for a binomial
variable $Y$ with parameters $a$ and $p$ is $(1-(1-p)^{a+1})/((a+1)p)$. Hence the mean of
$U_{i\sigma(i)}=1/s_i$ given $\sigma$ is
\[
  \alpha_i=\frac{1-(1-p)^{d_i}}{p\,d_i}.
\]
The numbers $U_{ij}$, $j\sim i$, have sum $1$, and by symmetry the mean of $U_{ij}$ given
$\sigma$ is the same for all neighbours $j\ne\sigma(i)$ of $i$; it is therefore
$(1-\alpha_i)/(d_i-1)$. Averaging over $\sigma$,
\[
  \E[U_{ij}\mid i\in R]=\alpha_iM_{ij}+\frac{1-\alpha_i}{d_i-1}\,(A_{ij}-M_{ij})
  =\theta_iM_{ij}+(1-\theta_i)P_{ij},
  \qquad\theta_i=\alpha_i-\frac{1-\alpha_i}{d_i-1}.
\]
Since $p\le1-(1-p)^{d_i}\le1$ and $p\ge\frac12$, we have $1/d_i\le\alpha_i\le2/d_i$;
hence $\theta_i=(\alpha_id_i-1)/(d_i-1)\ge0$ and $\theta_i\le\alpha_i\le\frac12$, because
$d_i\ge4$. By the Cauchy--Schwarz inequality,
$\E[(\zeta-\zeta')^2/(\zeta+\zeta')]\ge(\E\zeta-\E\zeta')^2/(\E\zeta+\E\zeta')$ for
nonnegative random variables $\zeta,\zeta'$. Therefore
\[
  \E\Bigl[\frac{(Q_{ij}-U_{ij})^2}{Q_{ij}+U_{ij}}\,\Big|\,i\in R\Bigr]
  \ge\frac{(1-\theta_i)^2(M_{ij}-P_{ij})^2}{(1+\theta_i)M_{ij}+(1-\theta_i)P_{ij}}
  \ge\frac{(1-\theta_i)^2}{1+\theta_i}\cdot\frac{(M_{ij}-P_{ij})^2}{M_{ij}+P_{ij}}
  \ge\frac{(M_{ij}-P_{ij})^2}{8\,(M_{ij}+P_{ij})}.
\]
Multiplying by $\Pr(i\in R)=p$, summing over $i$ and $j$ and using (ii), we get
$J(p)\ge\frac p{16}\sum_{i,j}(M_{ij}-P_{ij})^2/(M_{ij}+P_{ij})$ for $\frac12\le p<1$. Since
$J\ge0$, the claim follows from (i) by integrating over $[\frac12,1]$.

(iv) For $i\in R$ the rows $U_{i\cdot}$ and $Q_{i\cdot}$ have sum $1$, and
$\sum_jU_{ij}(f_j-g_i)=0$ by the definition of $g_i$. With the second relation in
\eqref{eq:Qsums} this gives
\[
  \sum_{i\in R}\sum_{j\in\sigma(R)}(U_{ij}-Q_{ij})(f_j-g_i)
  =-\sum_{j\in\sigma(R)}f_j+\sum_{i\in R}g_i=D_f .
\]
Put $V'=\sum_{i,j}(U_{ij}+Q_{ij})(f_j-g_i)^2$, the sum being over $i\in R$ and
$j\in\sigma(R)$ as before. By the Cauchy--Schwarz inequality and (ii),
$|D_f|\le\sqrt{2\mathcal KV'}$. Since $|f_j-g_i|\le2$, in the same way
\[
  V'-2V_f=\sum_{i,j}(Q_{ij}-U_{ij})(f_j-g_i)^2\le\sqrt{2\mathcal K\cdot4V'}\le\frac{V'}2+4\mathcal K .
\]
This gives $V'\le4V_f+8\mathcal K$, and then
$|D_f|\le\sqrt{8\mathcal KV_f+16\mathcal K^2}\le\sqrt{8\mathcal KV_f}+4\mathcal K$. Taking
expectations and using the Cauchy--Schwarz inequality once more,
$\E|D_f|\le\sqrt{8J(p)\,\E V_f}+4J(p)$, which proves (iv).
\end{proof}

\subsection{The coarse spectral test}\label{ssec:coarse}

In this subsection and the next, $A$ is a graph on a set $W$ such that, for given constants
$C$ and $\kappa$,
\begin{equation}\label{eq:Ahyp}
  |W|\le\kappa d,\qquad d-C\le d_i\le d\quad(i\in W),
\end{equation}
and such that $A$ has a supported permutation; $\Omega$ is the set of all supported
permutations of $A$. The eigenvalues $\lambda_l$ of the matrix $A/d$ are real and satisfy
$|\lambda_l|\le1$, because the rows of $A$ have sum at most $d$.

\begin{lemma}\label{lem:coarse}
\textup{(i)} There is an absolute constant $c>0$ such that for all $C$ and $\kappa$ and
every $p_0\in(0,\frac12]$ there are $C'$ and $d_0$ such that for all $d\ge d_0$, all $A$
satisfying \eqref{eq:Ahyp} and all $p\in[p_0,\frac12]$,
\begin{equation}\label{eq:coarse}
  J(p)\ge c\,(1-p)\sum_l\lambda_l^2(1-\lambda_l^2)^2-\frac{C'}{d}.
\end{equation}
\textup{(ii)} For all $C$, $\kappa$, $B$ and $\eps>0$ there is $d_0$ such that for all
$d\ge d_0$ and all $A$ satisfying \eqref{eq:Ahyp} with $\Brev(\Omega)\le B$,
\[
  \sum_l\lambda_l^2(1-\lambda_l^2)^2\le\eps .
\]
\end{lemma}

\begin{proof}
(i) We prove \eqref{eq:coarse} with $c=\frac1{64}$ and $d_0=1$. Fix $C$, $\kappa$, $p_0$,
an integer $d\ge1$, a graph $A$ satisfying \eqref{eq:Ahyp} and $p\in[p_0,\frac12]$, and put
\[
  m=pd,\qquad v=p(1-p).
\]
In this proof $O(\cdot)$ denotes bounds with constants depending only on $C$, $\kappa$ and
$p_0$. Since $J(p)$ is the mean over $\sigma\in\Omega$ of the expectation of $\mathcal K$
over $R$, it suffices to prove the bound for each $\sigma\in\Omega$ separately. We fix
$\sigma\in\Omega$; until the end of the proof of (i), $\E$ refers to the random set $R$
alone.

\emph{Moment bounds.} Let $\eta_h=\one_{h\in R}$ and $\xi_h=\eta_h-p$ for $h\in W$. The
variables $\xi_h$ are independent, with $\E\xi_h=0$, $|\xi_h|\le1$ and
$\E\xi_h^2=v\le\frac14$. We shall use two bounds. First, if $(a_h)_{h\in W}$ are real
numbers with $|a_h|\le1$ and $\nu\ge1$ is a real number with $\sum_ha_h^2\le\nu$, then for
every integer $q\ge1$
\begin{equation}\label{eq:moments}
  \E\Bigl(\sum_ha_h\xi_h\Bigr)^{2q}\le3\,(2q)!\,\nu^q .
\end{equation}
Indeed, $e^x\le1+x+x^2$ for $|x|\le1$, because
$\sum_{j\ge2}x^j/j!\le x^2\sum_{j\ge2}1/j!=(e-2)x^2$. Hence, for $|t|\le1$,
$\E e^{ta_h\xi_h}\le1+t^2a_h^2\,\E\xi_h^2\le e^{t^2a_h^2}$, and by independence the sum
$S=\sum_ha_h\xi_h$ satisfies $\E e^{tS}\le e^{t^2\nu}$. Since
$y^{2q}\le(2q)!\,(e^y+e^{-y})/2$ for real $y$, we get
$t^{2q}\,\E S^{2q}\le(2q)!\,e^{t^2\nu}$, and $t=\nu^{-1/2}$ gives \eqref{eq:moments}. Secondly,
if $(c_{iw})_{i,w\in W}$ are real numbers with $c_{ii}=0$ for all $i$, then
\begin{equation}\label{eq:quad}
  \E\Bigl(\sum_{i,w}c_{iw}\xi_i\xi_w\Bigr)^2
  =v^2\sum_{i,w}\bigl(c_{iw}^2+c_{iw}c_{wi}\bigr)\le\frac18\sum_{i,w}c_{iw}^2 .
\end{equation}
Indeed, for $i\ne w$ and $i'\ne w'$ the mean of $\xi_i\xi_w\xi_{i'}\xi_{w'}$ is $v^2$ if
$\{i',w'\}=\{i,w\}$; otherwise one of the four indices is different from the other three,
and the mean is zero.

\emph{Notation.} Put $\Gamma_{ih}=A_{i\sigma(h)}$ for $i,h\in W$. Then $\Gamma_{ii}=1$,
because $\sigma$ is supported; the row sums of the matrix $\Gamma$ are
$\sum_h\Gamma_{ih}=d_i$ and its column sums are $\sum_i\Gamma_{ih}=d_{\sigma(h)}$. Put
$\delta_i=d-d_i\in[0,C]$ and, for $i,h\in W$,
\[
  s_i=\sum_h\Gamma_{ih}\eta_h,\qquad
  u_i=s_i-m=\sum_h\Gamma_{ih}\xi_h-p\,\delta_i,\qquad
  z_h=\sum_i\Gamma_{ih}\xi_i .
\]
For $i\in R$ this $s_i$ is the number defined in Subsection~\ref{ssec:reveal}, and
$s_i\ge1$. By \eqref{eq:moments} with $\nu=d$ and the inequality
$(x+y)^{2q}\le2^{2q-1}(x^{2q}+y^{2q})$,
\begin{equation}\label{eq:umom}
  \E u_i^{2q}=O(d^q),\qquad\E z_h^{2q}=O(d^q)\qquad(1\le q\le6).
\end{equation}
For $h\in W$ put $t_h=\sum_{i\in R}\Gamma_{ih}/s_i$. If $h\in R$ and $j=\sigma(h)$, then
$t_h=T_j$, because $U_{ij}=\Gamma_{ih}/s_i$ for $i\in R$.

\emph{Step 1: reduction to moments.} For real $x\ge-1$ we have
$x^2/(2+x)\ge x^2/4-x^4/16$: for $x\le2$ because $2+x\le4$, and for $x>2$ because the right
side is negative. With $x=T_j-1$, Lemma~\ref{lem:reveal}(ii) gives
\begin{equation}\label{eq:co1}
  \mathcal K\ge\frac12\sum_{h\in W}\eta_h\Bigl(\frac{(t_h-1)^2}{4}-\frac{(t_h-1)^4}{16}\Bigr).
\end{equation}

\emph{Step 2: linearization.} For $i\in R$ put $\rho_i=u_i^2/(m^2s_i)$. Since $s_i=m+u_i$,
\begin{equation}\label{eq:rho}
  \frac1{s_i}=\frac1m-\frac{u_i}{m^2}+\rho_i,\qquad
  0\le\rho_i\le\frac{2u_i^2}{m^3}+\frac{4u_i^4}{m^4},\qquad
  \Bigl|\frac1{s_i}-\frac1m\Bigr|\le\frac{2|u_i|}{m^2}+\frac{4|u_i|^3}{m^3}.
\end{equation}
For the two inequalities, note that $|1/s_i-1/m|=|u_i|/(ms_i)$ and that either
$s_i\ge m/2$, or else $|u_i|>m/2$, and then $1/s_i\le1\le4u_i^2/m^2$. We insert the first
formula of \eqref{eq:rho} into $t_h=\sum_{i\in R}\Gamma_{ih}/s_i$ and write
$\eta_i=p+\xi_i$. Since $\sum_i\eta_i\Gamma_{ih}=z_h+p\,d_{\sigma(h)}$, the term $1/m$
contributes $z_h/m+1-\delta_{\sigma(h)}/d$. For the term $u_i/m^2$ we have
\[
  \sum_i\eta_i\Gamma_{ih}u_i
  =p\sum_w(\Gamma^{\mathsf T}\Gamma)_{hw}\,\xi_w+\Phi_h-p\sum_i\eta_i\Gamma_{ih}\delta_i,
  \qquad\Phi_h=\sum_{i,w}\Gamma_{ih}\Gamma_{iw}\,\xi_i\xi_w .
\]
Since $p/m^2=1/(md)$ and $z_h=\sum_w\Gamma_{wh}\xi_w$, we obtain for every $h\in W$
\begin{equation}\label{eq:co2}
  t_h-1=\frac1m\sum_wc_{hw}\xi_w+E_h,\qquad
  c_{hw}=\Gamma_{wh}-\frac{(\Gamma^{\mathsf T}\Gamma)_{hw}}{d},
\end{equation}
where
\[
  E_h=-\frac{\delta_{\sigma(h)}}{d}+\frac{1}{md}\sum_i\eta_i\Gamma_{ih}\delta_i
  -\frac{\Phi_h}{m^2}+\sum_{i\in R}\Gamma_{ih}\rho_i .
\]
The coefficients satisfy $|c_{hw}|\le1$, because
$0\le(\Gamma^{\mathsf T}\Gamma)_{hw}=\sum_i\Gamma_{ih}\Gamma_{iw}\le\sum_i\Gamma_{ih}\le d$.

\emph{Step 3: the error terms.} We claim that, for every $h\in W$,
\begin{equation}\label{eq:co3}
  \E E_h^2=O(d^{-2}),\qquad\E(t_h-1)^4=O(d^{-2}).
\end{equation}
The first two terms of $E_h$ are at most $C/d$ and $C/m$ in absolute value, because
$\sum_i\Gamma_{ih}\le d$. In $\Phi_h$, the terms with $w=i$ have the sum
$\sum_i\Gamma_{ih}\xi_i^2\in[0,d]$, because $\Gamma_{ii}=1$. The terms with $w\ne i$ form a
quadratic form with at most $d^2$ nonzero coefficients, all equal to $1$; by
\eqref{eq:quad} its second moment is at most $d^2/8$. Hence $\E\Phi_h^2\le3d^2$ and
$\E\Phi_h^2/m^4=O(d^{-2})$. For the last term of $E_h$ we use the Cauchy--Schwarz
inequality, the fact that at most $d$ of the numbers $\Gamma_{ih}$, $i\in W$, are different
from zero, and \eqref{eq:rho}:
\[
  \Bigl(\sum_{i\in R}\Gamma_{ih}\rho_i\Bigr)^2\le d\sum_{i\in R}\Gamma_{ih}\rho_i^2
  \le d\sum_{i\in W}\Gamma_{ih}\Bigl(\frac{8u_i^4}{m^6}+\frac{32u_i^8}{m^8}\Bigr),
\]
and the expectation of the right side is $O(d^{-2})$ by \eqref{eq:umom}. This proves the
first part of \eqref{eq:co3}. For the second part we use the identity
\[
  t_h-1=\sum_{i\in R}\Gamma_{ih}\Bigl(\frac1{s_i}-\frac1m\Bigr)+\frac{z_h}{m}-\frac{\delta_{\sigma(h)}}{d},
\]
which holds because $\sum_i\eta_i\Gamma_{ih}/m=z_h/m+1-\delta_{\sigma(h)}/d$. By Jensen's
inequality for the function $x^4$ and by \eqref{eq:rho},
\[
  \Bigl(\sum_{i\in R}\Gamma_{ih}\Bigl(\frac1{s_i}-\frac1m\Bigr)\Bigr)^4
  \le d^3\sum_{i\in R}\Gamma_{ih}\Bigl(\frac1{s_i}-\frac1m\Bigr)^4
  \le d^3\sum_{i\in W}\Gamma_{ih}\Bigl(\frac{2^7u_i^4}{m^8}+\frac{2^{11}u_i^{12}}{m^{12}}\Bigr),
\]
whose expectation is $O(d^{-2})$ by \eqref{eq:umom}. Moreover $\E z_h^4/m^4=O(d^{-2})$ by
\eqref{eq:umom}, and $\delta_{\sigma(h)}/d\le C/d$. Since
$(x+y+z)^4\le27(x^4+y^4+z^4)$, the second part of \eqref{eq:co3} follows.

\emph{Step 4: the main term.} Put $\Lambda_h=\frac1m\sum_{w\ne h}c_{hw}\xi_w$. By
\eqref{eq:co2}, the inequality $(x+y)^2\ge x^2/2-y^2$ and $|c_{hh}\xi_h|\le1$,
\[
  (t_h-1)^2\ge\frac{\Lambda_h^2}{2}-\Bigl(\frac{c_{hh}\xi_h}{m}+E_h\Bigr)^2
  \ge\frac{\Lambda_h^2}{2}-\frac{2}{m^2}-2E_h^2 .
\]
The variable $\Lambda_h$ is independent of $\eta_h$, and the $\xi_w$ are independent,
centred and of variance $v$, so that
\[
  \E\bigl[\eta_h\Lambda_h^2\bigr]=\frac{pv}{m^2}\sum_{w\ne h}c_{hw}^2
  \ge\frac{1-p}{d^2}\Bigl(\sum_wc_{hw}^2-1\Bigr).
\]
We take expectations in \eqref{eq:co1}, insert these two relations and \eqref{eq:co3}, and
sum over the at most $\kappa d$ elements $h$ of $W$. This gives
\begin{equation}\label{eq:co4}
  \E\,\mathcal K\ge\frac{1-p}{16\,d^2}\sum_{h,w}c_{hw}^2-O\Bigl(\frac1d\Bigr).
\end{equation}

\emph{Step 5: the spectrum.} Since the matrix $\Gamma^{\mathsf T}\Gamma$ is symmetric,
$c_{hw}$ is the entry in row $w$ and column $h$ of $\Gamma-\Gamma^{\mathsf T}\Gamma/d$, so
that $\sum_{h,w}c_{hw}^2=\|\Gamma-\Gamma^{\mathsf T}\Gamma/d\|_F^2$, where $\|\cdot\|_F$
is the Frobenius norm. We have $\Gamma=A\Pi$ for the permutation matrix $\Pi$ with entries
$\Pi_{jh}=\one_{j=\sigma(h)}$. Hence
$\Gamma-\Gamma^{\mathsf T}\Gamma/d=(A-\Pi^{\mathsf T}A^2/d)\,\Pi$ and
$\|\Gamma-\Gamma^{\mathsf T}\Gamma/d\|_F=\|A-\Pi^{\mathsf T}A^2/d\|_F$. Let $(e_l)$ be an
orthonormal basis of eigenvectors of $A$, with $Ae_l=d\lambda_le_l$. The square of the
Frobenius norm of a matrix is the sum of the squares of the norms of the images of the
vectors $e_l$. Since $\|Ae_l\|=d|\lambda_l|$ and
$\|\Pi^{\mathsf T}A^2e_l/d\|=d\lambda_l^2\le d|\lambda_l|$, the triangle inequality gives
\[
  \bigl\|(A-\Pi^{\mathsf T}A^2/d)\,e_l\bigr\|\ge d\,|\lambda_l|\,(1-|\lambda_l|)
  \ge\frac d2\,|\lambda_l|\,(1-\lambda_l^2).
\]
Therefore $\sum_{h,w}c_{hw}^2\ge\frac{d^2}{4}\sum_l\lambda_l^2(1-\lambda_l^2)^2$, and
\eqref{eq:co4} gives
$\E\,\mathcal K\ge\frac{1-p}{64}\sum_l\lambda_l^2(1-\lambda_l^2)^2-O(1/d)$. This is
\eqref{eq:coarse} with $c=\frac1{64}$.

(ii) Let $c$ be the constant of (i). Choose $p_0\in(0,\frac12)$
with $\frac{c\eps}{4}\log\frac{1}{2p_0}>B$, let $C'$ and $d_0$ be given by (i) for this
$p_0$, and enlarge $d_0$ so that $C'/d_0\le c\eps/4$. Let $d\ge d_0$ and suppose that the
sum exceeds $\eps$. For $p\in[p_0,\frac12]$ we have $1-p\ge\frac12$, and \eqref{eq:coarse}
gives $J(p)\ge c\eps/2-c\eps/4=c\eps/4$. Then Lemma~\ref{lem:reveal}(i) gives
$\Brev(\Omega)\ge\frac{c\eps}{4}\log\frac1{2p_0}>B$. Hence the sum is at most $\eps$
when $\Brev(\Omega)\le B$.
\end{proof}

\subsection{The fine spectral test}\label{ssec:fine}

\begin{lemma}\label{lem:fine}
For all $C$, $\kappa$ and $B$ there are $M$ and $d_0$ such that the following holds for all
$d\ge d_0$ and all $A$ satisfying \eqref{eq:Ahyp} with $\Brev(\Omega)\le B$: every
eigenvalue $\mu$ of $A/d$ with $|\mu|\ge\frac{9}{10}$ satisfies $d(1-\mu^2)\le M$. More
precisely, there is an absolute constant $c>0$ such that for all $C$, $\kappa$, $B$ and
every $p_0\in(0,\frac12]$ there are $M$ and $d_0$ with the following property: if
$d\ge d_0$, if $A$ satisfies \eqref{eq:Ahyp} with $\Brev(\Omega)\le B$, and if $A/d$ has an
eigenvalue $\mu$ with $|\mu|\ge\frac{9}{10}$ and $d(1-\mu^2)>M$, then $J(p)\ge c$ for all
$p\in[p_0,\frac12]$.
\end{lemma}

\begin{proof}
The first statement follows from the second. Indeed, given $C$, $\kappa$ and $B$, choose
$p_0\in(0,\frac12)$ with $c\log\frac{1}{2p_0}>B$, and let $M$ and $d_0$ be given by the
second statement. If $d\ge d_0$ and some eigenvalue $\mu$ with $|\mu|\ge\frac9{10}$ had
$d(1-\mu^2)>M$, then $J\ge c$ on $[p_0,\frac12]$, and Lemma~\ref{lem:reveal}(i) would give
$\Brev(\Omega)\ge c\log\frac{1}{2p_0}>B$.

We prove the second statement with $c=2^{-15}$. Fix $C$, $\kappa$, $B$ and $p_0$; we may
assume $B\ge0$, since $\Brev(\Omega)\ge0$. Let $d\ge4C+4$, let $A$ satisfy \eqref{eq:Ahyp}
with $\Brev(\Omega)\le B$, let $p\in[p_0,\frac12]$, and put $m=pd$ and $v=p(1-p)$. Then
$d_i\ge d-C\ge\max(4,\frac34d)$ for all $i$. In this proof $O(\cdot)$ denotes bounds with
constants depending only on $C$, $\kappa$ and $p_0$. Let $\mu$ be an eigenvalue of $A/d$
with $|\mu|\ge\frac9{10}$, and let $f$ be a real eigenvector, $Af=\mu df$, normalized by
$\sum_jf_j^2=d/4$. By the Cauchy--Schwarz inequality,
$|\mu|\,d\,|f_i|=|\sum_{j\sim i}f_j|\le(d_i\sum_jf_j^2)^{1/2}\le d/2$, so that
$|f_i|\le1$, because $|\mu|\ge\frac12$. Define
\[
  a_i=\sum_jP_{ij}f_j=\frac{\mu d}{d_i}f_i,\qquad
  b_j=\mu^2f_j,\qquad
  X=\sum_{i,j}P_{ij}(f_j-a_i)^2 .
\]
Then $|a_i|\le1$, because $a_i$ is the mean of $f$ over the neighbours of $i$, and
$|b_j|\le1$, because $|\mu|\le1$. We claim that
\begin{equation}\label{eq:fi1}
  X\ge\frac{d(1-\mu^2)}{4}-2C,\qquad
  \sum_{i,j}P_{ij}(a_i-b_j)^2\ge\mu^4X\ge\frac X2,
\end{equation}
and that
\begin{equation}\label{eq:fi3}
  \Bigl|\sum_ia_i-\sum_jf_j\Bigr|\le2C\kappa,\qquad
  \Bigl|\sum_{i\sim j}a_i-d\,b_j\Bigr|\le2C\quad(j\in W).
\end{equation}
For the proof, note that $1/d\le1/d_i\le1/(d-C)$ and $d\ge4C$ give, for all $i$ and $j$,
\[
  0\le\frac{d}{d_i}-1\le\frac{2C}{d},\qquad
  \Bigl(\frac d{d_i}\Bigr)^2\le1+\frac{5C}{d},\qquad
  1-\frac Cd\le\sum_{i\sim j}\frac1{d_i}\le1+\frac{2C}{d}.
\]
Since $a_i$ is the mean of $f$ with respect to the distribution $P_{i\cdot}$, we have
$\sum_jP_{ij}(f_j-a_i)^2=\sum_jP_{ij}f_j^2-a_i^2$. Summing over $i$,
\[
  X=\sum_jf_j^2\sum_{i\sim j}\frac1{d_i}-\mu^2\sum_if_i^2\Bigl(\frac{d}{d_i}\Bigr)^2
  \ge\Bigl(1-\frac Cd\Bigr)\frac d4-\mu^2\Bigl(1+\frac{5C}{d}\Bigr)\frac d4
  \ge\frac{d(1-\mu^2)}{4}-2C .
\]
Next, $a_i-b_j=(1-\mu^2)a_i-\mu^2(f_j-a_i)$ and $\sum_jP_{ij}(f_j-a_i)=0$, so that
\[
  \sum_jP_{ij}(a_i-b_j)^2=(1-\mu^2)^2a_i^2+\mu^4\sum_jP_{ij}(f_j-a_i)^2
  \ge\mu^4\sum_jP_{ij}(f_j-a_i)^2 ;
\]
summing over $i$ and using $\mu^4\ge(\frac9{10})^4\ge\frac12$ we get the second part of
\eqref{eq:fi1}. For \eqref{eq:fi3}, we have
$\sum_ia_i=\sum_jf_j\sum_{i\sim j}1/d_i$ and $\sum_j|f_j|\le|W|\le\kappa d$, which gives
the first bound. Finally $\sum_{i\sim j}\mu f_i=\mu\cdot\mu df_j=d\,b_j$, hence
$\sum_{i\sim j}a_i-d\,b_j=\sum_{i\sim j}\mu f_i(d/d_i-1)$, a sum of at most $d$ terms of
absolute value at most $2C/d$.

\emph{Step 1: most permutations have a large slope.} For $\sigma\in\Omega$ put
$S(\sigma)=\sum_i(a_i-b_{\sigma(i)})^2$. We claim that if $X\ge1536(B+1)$, then at least
half of the permutations $\sigma\in\Omega$ satisfy $S(\sigma)\ge X/4$. Put
$\omega_{ij}=(a_i-b_j)^2\in[0,4]$ and $X'=\sum_{i,j}P_{ij}\omega_{ij}$, so that
$X'\ge X/2$ by \eqref{eq:fi1}. Let $\Omega'$ be the set of the $\sigma\in\Omega$ with
$S(\sigma)<X'/2$, and suppose that $|\Omega'|>|\Omega|/2$. Then
$\Brev(\Omega')\le\Brev(\Omega)+\log2\le B+1$. Let $M'_{ij}$ be the probability that
$\sigma(i)=j$ for a uniformly distributed $\sigma\in\Omega'$. Since all degrees are at
least $4$, Lemma~\ref{lem:reveal}(iii), applied to $\Omega'$, gives
$\sum_{i,j}(M'_{ij}-P_{ij})^2/(M'_{ij}+P_{ij})\le32(B+1)$. The sum
$\sum_{i,j}M'_{ij}\omega_{ij}$ is the mean of $S(\sigma)$ over $\Omega'$, which is less
than $X'/2$. By the Cauchy--Schwarz inequality and $\omega_{ij}^2\le4\omega_{ij}$,
\[
  \frac{X'^2}{4}<\Bigl(\sum_{i,j}(P_{ij}-M'_{ij})\,\omega_{ij}\Bigr)^2
  \le32(B+1)\sum_{i,j}(M'_{ij}+P_{ij})\,\omega_{ij}^2
  \le32(B+1)\cdot4\cdot\frac{3X'}{2},
\]
and $X'\ge X/2>0$, so that $X'<768(B+1)$. This contradicts $X'\ge X/2\ge768(B+1)$. Hence
$|\Omega'|\le|\Omega|/2$, and every $\sigma\in\Omega\setminus\Omega'$ satisfies
$S(\sigma)\ge X'/2\ge X/4$.

\emph{Step 2: the label statistics.} We fix $\sigma\in\Omega$, write $\E[\,\cdot\mid\sigma]$
for the expectation over $R$, and use the notation $\Gamma_{ih}$, $\eta_h$, $\xi_h$, $s_i$,
$u_i$, $\delta_i$ and the bounds \eqref{eq:moments}, \eqref{eq:quad} and \eqref{eq:umom}
of the proof of Lemma~\ref{lem:coarse}(i). We apply Lemma~\ref{lem:reveal}(iv) to the
function $f$ and claim that
\begin{equation}\label{eq:fi2}
  \E[V_f\mid\sigma]\le2p\,X+O(1),\qquad
  D_f=\sum_h\xi_h\bigl(a_h-b_{\sigma(h)}\bigr)+\Delta,\quad\E\bigl[|\Delta|\,\big|\,\sigma\bigr]=O(1).
\end{equation}
Both proofs use the event $\{s_i<m/2\}$, for $i\in W$. On this event $|u_i|>m/2$, so by
Markov's inequality and \eqref{eq:umom}
\begin{equation}\label{eq:fibad}
  \Pr\bigl(s_i<m/2\,\big|\,\sigma\bigr)\le\frac{16\,\E[u_i^4\mid\sigma]}{m^4}=O(d^{-2}).
\end{equation}

For the first part of \eqref{eq:fi2}, let $i\in R$. Since $g_i$ is the mean of $f$ with
respect to the distribution $U_{i\cdot}$, replacing $g_i$ by $a_i$ does not decrease the
inner sum in $V_f$, so that
\[
  \sum_{j\in\sigma(R)}U_{ij}(f_j-g_i)^2\le\frac1{s_i}\sum_h\eta_h\Gamma_{ih}\bigl(f_{\sigma(h)}-a_i\bigr)^2 .
\]
The right side is a mean of numbers in $[0,4]$; it is at most $4$, and if $s_i\ge m/2$ it
is at most $\frac2m\sum_h\eta_h\Gamma_{ih}(f_{\sigma(h)}-a_i)^2$. Hence
\[
  V_f\le\frac{2}{m}\sum_{i,h}\eta_i\eta_h\Gamma_{ih}\bigl(f_{\sigma(h)}-a_i\bigr)^2+4\sum_i\one_{s_i<m/2} .
\]
The mean of $\eta_i\eta_h$ is $p^2$ for $h\ne i$ and $p$ for $h=i$. Since
$\Gamma_{ih}=A_{i\sigma(h)}$ and $A_{ij}/d\le P_{ij}$, the first term has mean at most
\[
  \frac{2p^2}{m}\sum_{i,j}A_{ij}(f_j-a_i)^2+\frac{2p}{m}\cdot4|W|\le2p\,X+8\kappa ,
\]
and by \eqref{eq:fibad} the second term has mean $O(1/d)$.

For the second part of \eqref{eq:fi2}, put
$y_i=\sum_h\Gamma_{ih}(f_{\sigma(h)}-a_i)\xi_h$ for $i\in W$. Since
$\sum_h\Gamma_{ih}(f_{\sigma(h)}-a_i)=\sum_{j\sim i}(f_j-a_i)=0$, we have for $i\in R$
\[
  g_i-a_i=\frac1{s_i}\sum_h\eta_h\Gamma_{ih}\bigl(f_{\sigma(h)}-a_i\bigr)=\frac{y_i}{s_i},
  \qquad\text{hence}\qquad
  D_f=\sum_i\eta_i\bigl(a_i-f_{\sigma(i)}\bigr)+\sum_{i\in R}\frac{y_i}{s_i}.
\]
In the first sum we write $\eta_i=p+\xi_i$. In the second we use that, for $i\in R$,
$1/s_i=1/d+\xi_i/m+(1/s_i-1/m)$, while $1/d+\xi_i/m=0$ for $i\notin R$. This gives
\[
  D_f=\sum_i\xi_i\bigl(a_i-f_{\sigma(i)}\bigr)+\frac1d\sum_iy_i+\Delta_1+\Delta_2+\Delta_3,
\]
where
\[
  \Delta_1=p\sum_i\bigl(a_i-f_{\sigma(i)}\bigr),\qquad
  \Delta_2=\frac1m\sum_i\xi_iy_i,\qquad
  \Delta_3=\sum_{i\in R}y_i\Bigl(\frac1{s_i}-\frac1m\Bigr).
\]
Moreover, $\sum_i\Gamma_{ih}(f_{\sigma(h)}-a_i)=d_jf_j-\sum_{i\sim j}a_i$ with
$j=\sigma(h)$. Hence, with
$\vartheta_j=\frac1d\bigl((d_j-d)f_j-\sum_{i\sim j}a_i+d\,b_j\bigr)$ for $j\in W$,
\[
  \frac1d\sum_iy_i=\sum_h\xi_h\bigl(f_{\sigma(h)}-b_{\sigma(h)}\bigr)+\Delta_4,\qquad
  \Delta_4=\sum_h\xi_h\vartheta_{\sigma(h)} .
\]
Adding the two linear terms we obtain the formula for $D_f$ in \eqref{eq:fi2} with
$\Delta=\Delta_1+\Delta_2+\Delta_3+\Delta_4$, and it remains to bound the four terms.

By \eqref{eq:fi3}, $|\Delta_1|\le2C\kappa$ and $|\vartheta_j|\le3C/d$; hence
$\E[\Delta_4^2\mid\sigma]=v\sum_j\vartheta_j^2\le9C^2\kappa/d$ and
$\E[|\Delta_4|\mid\sigma]=O(1)$. In
$\Delta_2=\frac1m\sum_{i,h}\Gamma_{ih}(f_{\sigma(h)}-a_i)\xi_i\xi_h$ the terms with
$h=i$ have a sum of absolute value at most $2|W|/m\le2\kappa/p_0$. The terms with
$h\ne i$ form a quadratic form with at most $|W|d$ nonzero coefficients, of absolute value
at most $2/m$; by \eqref{eq:quad} its second moment is at most
$|W|d/(2m^2)\le\kappa/(2p_0^2)$. Hence $\E[|\Delta_2|\mid\sigma]=O(1)$. For $\Delta_3$, let
$i\in R$. If $s_i\ge m/2$, then $|1/s_i-1/m|=|u_i|/(ms_i)\le2|u_i|/m^2$. If $s_i<m/2$, we
use that $|y_i/s_i|=|g_i-a_i|\le2$. In both cases
\[
  \Bigl|y_i\Bigl(\frac1{s_i}-\frac1m\Bigr)\Bigr|
  \le\frac{2|y_iu_i|}{m^2}+\one_{s_i<m/2}\Bigl(2+\frac{|y_i|}{m}\Bigr).
\]
We have $\E[y_i^2\mid\sigma]=v\sum_h\Gamma_{ih}(f_{\sigma(h)}-a_i)^2\le d$ and
$\E[u_i^2\mid\sigma]=O(d)$ by \eqref{eq:umom}. By the Cauchy--Schwarz inequality and
\eqref{eq:fibad}, the mean of the right side is
$O(d)/m^2+O(d^{-2})+O(d^{-1})\,d^{1/2}/m=O(1/d)$. Summing over the at most $\kappa d$
elements $i$ of $W$ gives $\E[|\Delta_3|\mid\sigma]=O(1)$. This proves \eqref{eq:fi2}.

\emph{Step 3: conclusion.} By \eqref{eq:fi2} there are constants $C'$ and $C''$, depending
only on $C$, $\kappa$ and $p_0$, such that $\E[V_f\mid\sigma]\le2pX+C'$ and
$\E[|\Delta|\mid\sigma]\le C''$ for every $\sigma\in\Omega$. Suppose that
\begin{equation}\label{eq:fi4}
  X\ge\max\bigl(1536(B+1),\,32/p_0\bigr).
\end{equation}
Fix $\sigma\in\Omega$ with $S(\sigma)\ge X/4$, and put $\Lambda=\sum_h\xi_h\beta_h$ with
$\beta_h=a_h-b_{\sigma(h)}$, so that $|\beta_h|\le2$. Given $\sigma$, the variable
$\Lambda$ has the second moment $\nu=vS(\sigma)$. Expanding the fourth power and using
$\E\xi_h^4\le v$ and $\beta_h^4\le4\beta_h^2$, we get
\[
  \E[\Lambda^4\mid\sigma]=\sum_h\beta_h^4\,\E\xi_h^4+3v^2\sum_{h\ne h'}\beta_h^2\beta_{h'}^2
  \le4\nu+3\nu^2 .
\]
By H\"older's inequality,
$\E\Lambda^2\le(\E|\Lambda|)^{2/3}(\E\Lambda^4)^{1/3}$, so that
$\E[|\Lambda|\mid\sigma]\ge\nu^{3/2}(3\nu^2+4\nu)^{-1/2}\ge\sqrt\nu/2$ if $\nu\ge4$. Here
$\nu\ge\frac p2\cdot\frac X4\ge4$ by \eqref{eq:fi4}, and therefore
$\E[|\Lambda|\mid\sigma]\ge\frac12\sqrt{pX/8}\ge\frac16\sqrt{pX}$. By \eqref{eq:fi2},
$\E[|D_f|\mid\sigma]\ge\frac16\sqrt{pX}-C''$ for this $\sigma$. By Step~1 at least half of
the permutations in $\Omega$ have this property, and $\E[|D_f|\mid\sigma]\ge0$ for the
others. Averaging over $\sigma$ we get
\[
  \E|D_f|\ge\frac{\sqrt{pX}}{12}-\frac{C''}{2}.
\]
On the other hand, suppose that $J(p)<c=2^{-15}$. Then Lemma~\ref{lem:reveal}(iv) and
\eqref{eq:fi2} give
\[
  \E|D_f|\le4\sqrt{c\,(2pX+C')}+4c\le\frac{\sqrt{pX}}{32}+\sqrt{C'}+1,
\]
because $4\sqrt{2c}=\frac1{32}$. Since $\frac1{12}-\frac1{32}>\frac1{20}$, the two bounds
give $\sqrt{p_0X}\le\sqrt{pX}\le20\,(C''+\sqrt{C'}+1)$. Consequently $J(p)\ge c$ whenever
\[
  X>X_0:=\max\bigl(1536(B+1),\,32/p_0,\,400\,(C''+\sqrt{C'}+1)^2/p_0\bigr).
\]
By \eqref{eq:fi1} this is the case if $d(1-\mu^2)>M:=4X_0+8C$. Thus the second statement
holds with this $M$, with $d_0=4C+4$ and with $c=2^{-15}$.
\end{proof}

\subsection{From many matchings to a partition}\label{ssec:partition}

Let $G$ be a graph on a set $V$ of $2dr$ vertices. A \emph{cell structure} for $G$ with
constant $C$ consists of a partition of $V$ into $2r$ classes $X_1,\dots,X_{2r}$ and of an
involution $\tau$ of $\{1,\dots,2r\}$ such that
\[
  d-C\le|X_i|\le d+C\quad(1\le i\le2r)\qquad\text{and}\qquad|E(G)\setminus E(K_0)|\le Cd ,
\]
where $K_0$ is the \emph{model graph} of the partition: two distinct vertices $u\in X_i$
and $v\in X_j$ are adjacent in $K_0$ if and only if $j=\tau(i)$. Thus $K_0$ is the disjoint
union of the complete bipartite graphs between $X_i$ and $X_{\tau(i)}$ for
$\tau(i)\ne i$ and of the complete graphs on the classes $X_i$ with $\tau(i)=i$. The
class $X_{\tau(i)}$ is the \emph{partner class} of the vertices of $X_i$. The cell structure
is \emph{paired} if $\tau$ has no fixed point; in that case we number the classes as
$X_j^+,X_j^-$ $(1\le j\le r)$ with $X_j^-$ the partner class of $X_j^+$. Let $\mathbf A$
be the adjacency matrix of $G$.

\begin{lemma}\label{lem:partition}
\textup{(i)} For all $r,L\ge1$ and $c>0$ there are $C$ and $d_0$ such that for all
$d\ge d_0$, every $d$-regular graph $G$ on $2dr$ vertices with $m_{dr-L}(G)\ge cZ$ satisfies
\begin{equation}\label{eq:fourth}
  \tr(\mathbf A^4)\ge2rd^4-Cd^3 .
\end{equation}
\textup{(ii)} For all $r\ge1$ and $C$ there are $C'$ and $d_0$ such that for all
$d\ge d_0$, every $d$-regular graph $G$ on $2dr$ vertices satisfying \eqref{eq:fourth} has a
cell structure with constant $C'$.

Consequently, for all $r,L\ge1$ and $c>0$ there are $C'$ and $d_0$ such that for $d\ge d_0$
every $d$-regular graph $G$ on $2dr$ vertices with $m_{dr-L}(G)\ge cZ$ has a cell structure
with constant $C'$.
\end{lemma}

\begin{proof}
(i) Let $d\ge2L+1$. A matching of size $dr-L$ leaves a set of $2L$ vertices uncovered and is
a perfect matching of the graph induced on the other vertices. Since there are at most
$(2dr)^{2L}$ sets of $2L$ vertices, there is such a set $U_0$ for which the graph $A$
induced by $G$ on $W=V\setminus U_0$ has at least $cZ(2dr)^{-2L}=c'(d!)^rd^{-L}$ perfect
matchings, where $c'=c\,(2r)^{-2L}$. The set $W$ has $2dr-2L$ elements and the degrees $d_i$
of $A$ lie in $[d-2L,d]$; so $d_i\ge1$, and \eqref{eq:Ahyp} holds with the constants $2L$
and $2r$ in place of $C$ and $\kappa$. Let
$\Omega$ be the set of all supported permutations of $A$. By the first inequality in
\eqref{eq:pmsq}, $|\Omega|\ge c'^2(d!)^{2r}d^{-2L}>0$. Since $\log(m!)/m$ is the mean of the
logarithms of the first $m$ integers, it is nondecreasing in $m$, so that
$\log(d_i!)/d_i\le\log(d!)/d$ for all $i$; moreover $\log(d!)/d\ge\log d-1$, because
$d!\ge(d/e)^d$. Hence
\begin{align*}
  \Brev(\Omega)&\le(2dr-2L)\frac{\log(d!)}{d}-2r\log(d!)+2L\log d-2\log c'\\
  &=2L\Bigl(\log d-\frac{\log(d!)}{d}\Bigr)-2\log c'\le2L+2\log(1/c')=:B .
\end{align*}
Let $d_1$ and $M\ge0$ be such that the conclusions of Lemma~\ref{lem:coarse}(ii), with
$\eps=\frac1{100}$, and of Lemma~\ref{lem:fine} hold for $d\ge d_1$, for the constants $2L$,
$2r$ and this $B$. Put $C_1=2L(2r+1)$ and let $d\ge\max\{d_1,\,2L+1,\,2C_1,\,M\}$. Let
$\lambda_l$ be the eigenvalues of $A/d$; recall that $|\lambda_l|\le1$. Since the trace of
the square of an adjacency matrix is the sum of the degrees,
\[
  \sum_l\lambda_l^2=\frac1{d^2}\sum_{i\in W}d_i\ge\frac{(2dr-2L)(d-2L)}{d^2}\ge2r-\frac{C_1}{d}.
\]
By Lemma~\ref{lem:coarse}(ii), $\sum_l\lambda_l^2(1-\lambda_l^2)^2\le\frac1{100}$. Since
$(1-\lambda^2)^2\ge\frac1{28}$ for $|\lambda|<\frac9{10}$, the eigenvalues with
$|\lambda_l|<\frac9{10}$ contribute at most $\frac{28}{100}$ to $\sum_l\lambda_l^2$, and each
of the other eigenvalues contributes at most $1$. Hence the number $\nu$ of eigenvalues with
$|\lambda_l|\ge\frac9{10}$, counted with multiplicity, satisfies
$\nu\ge2r-C_1/d-\frac{28}{100}>2r-1$, that is, $\nu\ge2r$. By Lemma~\ref{lem:fine} each of
these eigenvalues satisfies $\lambda_l^2\ge1-M/d\ge0$. Thus
\[
  \tr(A^4)=d^4\sum_l\lambda_l^4\ge2rd^4\Bigl(1-\frac Md\Bigr)^2\ge2rd^4-4rMd^3 .
\]
Finally $\tr(\mathbf A^4)\ge\tr(A^4)$, because the closed walks of length four in the
induced subgraph $A$ are closed walks in $G$. This proves \eqref{eq:fourth} with $C=4rM$.

(ii) Since \eqref{eq:fourth} becomes weaker when $C$ increases, we may assume that $C$ is a
positive integer. Put
\[
  C_3=204\,C(r+1)
\]
and let $d\ge30\,C_3$. For a vertex $u$ let $\Gamma(u)$ be the set of its neighbours, and
for $u,v\in V$ let $c(u,v)=|\Gamma(u)\cap\Gamma(v)|=(\mathbf A^2)_{uv}$ be the
number of common neighbours, so that $c(u,v)=c(v,u)\le d$ and $c(u,u)=d$. We call an ordered
pair $(w,v)$ with $w\in\Gamma(u)$ and $v\in\Gamma(w)$ a \emph{walk from $u$ to $v$}. There are
$c(u,v)$ walks from $u$ to $v$ and $d^2$ walks from $u$ in all, so $\sum_vc(u,v)=d^2$. Put
\[
  D_u=\sum_{v}c(u,v)\bigl(d-c(u,v)\bigr)\ge0 .
\]
Since $\mathbf A^2$ is symmetric, $\tr(\mathbf A^4)=\sum_{u,v}c(u,v)^2$, and the hypothesis
\eqref{eq:fourth} says that
\begin{equation}\label{eq:Dsum}
  \sum_{u}D_u=2rd^4-\tr(\mathbf A^4)\le Cd^3 .
\end{equation}
Call a vertex $u$ \emph{good} if $D_u\le d^3/100$ and \emph{bad} otherwise; by
\eqref{eq:Dsum} there are fewer than $100C$ bad vertices. For a good vertex $u$ and
$0<\theta<1$, the number of walks from $u$ to vertices $v$ with $c(u,v)<(1-\theta)d$ is at
most $D_u/(\theta d)\le d^2/(100\theta)$, because
$c(u,v)\le c(u,v)(d-c(u,v))/(\theta d)$ for such $v$.

\emph{Step 1: a dichotomy.} Let $u,u'$ be good with $c(u,u')\ge d/4$ and let
$Q=\Gamma(u)\cap\Gamma(u')$. There are at least $d^2/4$ pairs $(w,v)$ with $w\in Q$ and $v\in\Gamma(w)$;
each is a walk from $u$ and a walk from $u'$. At most $\frac{8}{100}d^2$ of them have
$c(u,v)<\frac78d$, and at most $\frac{8}{100}d^2$ have $c(u',v)<\frac78d$. Hence there is $v$
with $c(u,v)\ge\frac78d$ and $c(u',v)\ge\frac78d$; as $\Gamma(u)\cap\Gamma(v)$ and $\Gamma(u')\cap\Gamma(v)$
are subsets of the set $\Gamma(v)$ of $d$ elements,
$c(u,u')\ge|\Gamma(u)\cap\Gamma(u')\cap\Gamma(v)|\ge\frac34d$. Thus for good $u,u'$ either
$c(u,u')<d/4$ or $c(u,u')\ge\frac34d$. Write $u\approx u'$ in the second case. This relation
on the good vertices is reflexive and symmetric, and it is transitive: if $u\approx u'$ and
$u'\approx u''$, then $\Gamma(u)$ and $\Gamma(u'')$ each contain at least $\frac34d$ of the $d$
elements of $\Gamma(u')$, so $c(u,u'')\ge d/2$ and hence $u\approx u''$. Let $Y_1,\dots,Y_s$ be
its equivalence classes.

\emph{Step 2: the sizes of the classes.} Let $Y$ be a class and $u\in Y$. At most
$\frac{4}{100}d^2$ walks from $u$ end at vertices $v$ with $c(u,v)<\frac34d$. The other
walks end at good vertices $v$ with $c(u,v)\ge\frac34d$, which belong to $Y$, or at bad
vertices, and at most $d$ walks from $u$ end at a given vertex. Hence
$d|Y|\ge\sum_{v\in Y}c(u,v)\ge\frac{96}{100}d^2-100Cd$, and $|Y|\ge d/2$ because
$d\ge250C$. For $u,v\in Y$ we have $c(u,v)\ge\frac34d$ and therefore
$d-c(u,v)\le\frac{4}{3d}c(u,v)(d-c(u,v))$, so by \eqref{eq:Dsum}
\[
  d|Y|^2-\tfrac43Cd^2\le\sum_{u,v\in Y}c(u,v)\le\sum_{u\in Y}\sum_vc(u,v)=|Y|d^2 .
\]
Thus $|Y|(|Y|-d)\le\frac43Cd$, which gives $|Y|\le d+2C$. For good vertices $u$ and $v$ in
different classes we have $c(u,v)<d/4$ and therefore
$c(u,v)\le\frac{4}{3d}c(u,v)(d-c(u,v))$. Let $e(u)$ be the number of walks from a good vertex
$u$ to vertices outside its class. By \eqref{eq:Dsum}, and since each of the fewer than
$100C$ bad vertices is the end of $d^2$ walks,
\begin{equation}\label{eq:esum}
  \sum_{u\text{ good}}e(u)\le\tfrac43Cd^2+100Cd^2\le102\,Cd^2 .
\end{equation}
Therefore
$d|Y|^2\ge\sum_{u,v\in Y}c(u,v)=\sum_{u\in Y}\bigl(d^2-e(u)\bigr)\ge|Y|d^2-102Cd^2$, that is,
$|Y|(d-|Y|)\le102Cd$, and with $|Y|\ge d/2$ we get $|Y|\ge d-204C$. The classes are disjoint
and contain all good vertices, so
\[
  s(d+2C)\ge2dr-100C\qquad\text{and}\qquad s(d-204C)\le2dr .
\]
If $s\le2r-1$, the first inequality gives $d\le(4r+98)C$; if $s\ge2r+1$, the second gives
$d\le204C(2r+1)$. Both are excluded by $d\ge30C_3$, so $s=2r$.

\emph{Step 3: the pairing.} For a vertex $w$ and a class $Y$ put $a_Y(w)=|\Gamma(w)\cap Y|$, and
let $a_*(w)=\max_Ya_Y(w)$ and $g(w)=\sum_Ya_Y(w)$, the number of good neighbours of $w$; thus
$g(w)\ge d-100C\ge d/2$. If $x$ and $y$ are neighbours of $w$ in two different classes, then
$(w,y)$ is a walk from the good vertex $x$ to a vertex outside its class, and the triple
$(w,x,y)$ is determined by $x$ and this walk. So by \eqref{eq:esum}
\[
  \sum_{w}\beta(w)\le102\,Cd^2,\qquad
  \beta(w)=\sum_{Y}a_Y(w)\bigl(g(w)-a_Y(w)\bigr)\ge g(w)\bigl(g(w)-a_*(w)\bigr),
\]
where $\beta(w)$ is the number of ordered pairs of good neighbours of $w$ in different
classes. Since $g(w)\ge d/2$, this gives
$d-a_*(w)\le100C+g(w)-a_*(w)\le100C+2\beta(w)/d$ and, summing over
the at most $2dr$ good vertices,
\begin{equation}\label{eq:Msum}
  \sum_{w\text{ good}}\bigl(d-a_*(w)\bigr)\le200\,Crd+204\,Cd\le C_3d .
\end{equation}
Call a good vertex $w$ \emph{tame} if $a_*(w)\ge\frac9{10}d$; by \eqref{eq:Msum} fewer than
$10C_3$ good vertices are not tame. For a tame vertex $w$ let $\pi(w)$ be the unique class
containing at least $\frac9{10}d$ of its neighbours; at most $\frac1{10}d$ neighbours of $w$
lie outside $\pi(w)$. If $w\approx w'$ are tame, then at least $\frac34d-\frac1{10}d$ of the
common neighbours of $w$ and $w'$ lie in $\pi(w)$; since $w'$ has at most $\frac1{10}d$
neighbours outside $\pi(w')$, we get $\pi(w')=\pi(w)$. Every class $Y$ contains at least
$d-204C-10C_3\ge d/2$ tame vertices, and we define $\tau(Y)=\pi(w)$ for any tame $w\in Y$.
Let $Y'=\tau(Y)$, and count the pairs $(w,x)$ of adjacent vertices with $w\in Y$ and
$x\in Y'$. The tame vertices of $Y$ have at least $\frac9{10}d$ neighbours in $Y'$ each, so
there are at least $\frac{9}{20}d^2$ such pairs. If $\tau(Y')\ne Y$, then each tame vertex
of $Y'$ has at most $\frac1{10}d$ neighbours in $Y$, and the number of pairs is at most
$\frac1{10}d(d+2C)+10C_3d$; this gives $\frac7{20}d\le\frac15C+10C_3$, which is excluded by
$d\ge30C_3$. Hence $\tau(\tau(Y))=Y$ for every class $Y$: the map $\tau$ is an involution
of the set of classes.

\emph{Step 4: conclusion.} Add the bad vertices to the class $Y_1$. The resulting $2r$
classes have sizes between $d-204C$ and $d+102C$; let $K_0$ be the model graph of this
partition and of $\tau$, the classes being numbered from $1$ to $2r$. Consider an edge $uw$ of $G$ which is not an edge of $K_0$. Either
one of its ends is bad, which happens for at most $100Cd$ edges; or both ends are good and
one of them is not tame, which happens for at most $10C_3d$ edges; or both ends are tame,
and then $u$ is a neighbour of $w$ outside $\pi(w)$, which by \eqref{eq:Msum} happens for at
most $C_3d$ edges. Since $204C\le C_3$, this is a cell structure with constant
$C'=100C+11C_3$, for all $d\ge d_0=30C_3$.

The last statement follows from (i) and (ii).
\end{proof}

\subsection{Edit expansion and residual counts}\label{ssec:residual}

For a graph $K$ and a set $D$ of vertices, $K-D$ denotes the graph induced on the
complement of $D$. For a set $S$ of edges, $V(S)$ is the set of their ends.

\begin{lemma}\label{lem:editexp}
Let $G$ and $K$ be graphs on the same vertex set, let $E_+=E(G)\setminus E(K)$,
$E_-=E(K)\setminus E(G)$ and $\mathcal E=E_+\cup E_-$. Then for every $k\ge0$
\begin{equation}\label{eq:editexp}
  m_k(G)=\sum_{S}(-1)^{|S\cap E_-|}\,m_{k-|S|}\bigl(K-V(S)\bigr),
\end{equation}
where the sum is over all matchings $S\subseteq\mathcal E$ with $|S|\le k$, the empty
matching included.
\end{lemma}

\begin{proof}
For a pair $e$ of vertices let $\one_G(e)$ indicate that $e$ is an edge of $G$. Then
$\one_G(e)=\one_K(e)+\epsilon_e\one_{\mathcal E}(e)$ with $\epsilon_e=1$ for $e\in E_+$ and
$\epsilon_e=-1$ for $e\in E_-$. Now $m_k(G)=\sum_M\prod_{e\in M}\one_G(e)$, the sum being over
all sets $M$ of $k$ disjoint pairs of vertices. Expanding the product gives a sum over the
subsets $S\subseteq M$ of
$\prod_{e\in S}\epsilon_e\one_{\mathcal E}(e)\prod_{e\in M\setminus S}\one_K(e)$. A term
vanishes unless $S\subseteq\mathcal E$, and then $S$ is a matching with at most $k$ edges and
$\prod_{e\in S}\epsilon_e=(-1)^{|S\cap E_-|}$. For a fixed matching $S\subseteq\mathcal E$
with $|S|\le k$, the sets $M\setminus S$ are the sets of $k-|S|$ disjoint pairs of vertices
outside $V(S)$, and those with nonzero contribution are the matchings of size $k-|S|$ of
$K-V(S)$.
\end{proof}

We call the edges of $E_+$ \emph{added}, those of $E_-$ \emph{missing}, and those of
$\mathcal E$ \emph{changed}. Next we count matchings in the model graphs. Let
\begin{equation}\label{eq:Tz}
  T(z)=\frac{1}{(2L)!}\Bigl(\sum_{j=1}^r\bigl(z_j+z_j^{-1}\bigr)\Bigr)^{2L},
  \qquad t(w)=\bigl\langle T(z)\,z^{-w}\bigr\rangle\quad(w\in\mathbb Z^r),
\end{equation}
where $z_j=e^{i\theta_j}$, $z^w=\prod_jz_j^{w_j}$, and $\langle\cdot\rangle$ denotes the
mean over $(\theta_1,\dots,\theta_r)\in[-\pi,\pi]^r$. Thus $t(w)$ is the coefficient of $z^w$
in $T$: it equals $1/(2L)!$ times the number of sequences of length $2L$ of vectors
$\pm e_j$, where $e_1,\dots,e_r$ are the unit vectors of $\mathbb Z^r$, with sum $w$. In
particular
\[
  c_0=t(0)>0,\qquad 0\le t(w)\le\frac{(2r)^{2L}}{(2L)!},\qquad t(-w)=t(w),
\]
and $T\ge0$ on the torus, because $\sum_j(z_j+z_j^{-1})=2\sum_j\cos\theta_j$ is real. For a
partition of $V$ into paired classes $X_j^\pm$ we define the \emph{charge} of a vertex by
$q(v)=e_j$ for $v\in X_j^+$ and $q(v)=-e_j$ for $v\in X_j^-$; for a set $D$ of vertices,
$q(D)=\sum_{v\in D}q(v)$. In particular the $j$-th coordinate of the total charge $q(V)$ is
$q(V)_j=|X_j^+|-|X_j^-|$.

\begin{lemma}\label{lem:residual}
Let $r,L\ge1$ and $C\ge0$. Let $V$ be a set of $2dr$ vertices partitioned into $2r$ classes
with sizes in $[d-C,d+C]$, let $\tau$ be an involution of the set of classes, and let $K_0$
be the model graph.
\begin{enumerate}
\item[\textup{(i)}] There are $C_2$ and $d_0$, depending only on $r,L,C$, such that for
$d\ge d_0$, every $h\le dr-L$ and every set $D\subseteq V$ of $2h$ vertices,
\[
  m_{dr-L-h}(K_0-D)\le C_2^{\,h+1}d^{-h}Z .
\]
\item[\textup{(ii)}] Suppose that $\tau$ has no fixed point. For every $h\ge0$ there are
$C'$ and $d_0$, depending only on $r,L,C,h$, such that for $d\ge d_0$ and every set
$D\subseteq V$ of $2h$ vertices,
\[
  \Bigl|\frac{d^{h}\,m_{dr-L-h}(K_0-D)}{Z}-t\bigl(q(V)-q(D)\bigr)\Bigr|\le\frac{C'}{d}.
\]
\item[\textup{(iii)}] In particular, for every $\eps>0$ there is $d_0$ such that
$|m_{dr-L}(rK_{d,d})-c_0Z|\le\eps Z$ for $d\ge d_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
A matching of size $dr-L-h$ of $K_0-D$ leaves a set $U$ of exactly $2L$ vertices of
$V\setminus D$ uncovered and is a perfect matching of $K_0-D-U$. Let $w_X=|X\setminus(D\cup U)|$
for a class $X$; then $\sum_Xw_X=2dr-2h-2L$. The graph $K_0-D-U$ is a disjoint union of
complete bipartite graphs and complete graphs, and the number of its perfect matchings is
the product of the numbers for these components. For a pair of distinct partner classes
$X,X'$ the number of perfect matchings of the corresponding component is $w_X!$ if
$w_X=w_{X'}$ and zero otherwise. For a class $X$ which is its own partner it is
$(w_X-1)(w_X-3)\cdots1$ if $w_X$ is even and zero otherwise.

(i) Let $d\ge\max\{C,1\}$. In every case the number of perfect matchings of $K_0-D-U$ is at
most $\prod_X\sqrt{w_X!}$, the product being over all $2r$ classes; for a class which is its
own partner we use $((w-1)(w-3)\cdots1)^2\le w!$. For $w\le d$ we have
$w!/d!\le(e/d)^{d-w}$, because the product of the $d-w$ largest of the first $d$ integers is
at least $(d!)^{(d-w)/d}\ge(d/e)^{d-w}$. For $d<w\le d+C$ we have
$w!/d!\le(2d)^{w-d}\le2^Cd^{w-d}$. Since $\sum_X(d-w_X)=2h+2L$ and each term is at least
$-C$, the sum of the positive terms is at most $2h+2L+2rC$. Hence
\[
  \prod_X\sqrt{w_X!}\le(d!)^r\,d^{-h-L}\,2^{rC}e^{h+L+rC} .
\]
There are at most $(2dr)^{2L}$ sets $U$, and $(2dr)^{2L}(d!)^rd^{-h-L}=(2r)^{2L}d^{-h}Z$. This
gives (i) with $C_2=\max\{e,(2r)^{2L}2^{rC}e^{L+rC}\}$.

(ii) Now the classes are $X_j^\pm$. Put $a=C+2h+2L$ and let $d\ge2(r+2)a^2$. We use the
following elementary fact: if $\rho$ is a product of at most $\ell$ factors, each of the
form $1+x$ or $(1+x)^{-1}$ with $|x|\le a/d$, and if $2a\ell\le d$, then
$|\rho-1|\le4a\ell/d$. Indeed, we may assume $\ell\ge1$, so that $a/d\le\frac12$; now
$e^{-2|x|}\le1+x\le e^{|x|}$ for $|x|\le\frac12$, hence
$e^{-2a\ell/d}\le\rho\le e^{2a\ell/d}$, and $e^y-1\le2y$, $1-e^{-y}\le y$ for $0\le y\le1$.

Let $u_X=|U\cap X|$. The component of the pair $X_j^+,X_j^-$ has a perfect matching exactly
when the two surviving sizes agree, that is, when $u_{X_j^+}-u_{X_j^-}=q(V)_j-q(D)_j$. So the
vectors $u=(u_X)$ of nonnegative integers which contribute are those with $\sum_Xu_X=2L$
and $\sum_Xu_X\,q(X)=q(V)-q(D)$, where $q(X)$ is the charge of the vertices of $X$. Fix such a
vector. The number of sets $U$ with $|U\cap X|=u_X$ for all $X$ is
\[
  \prod_X\binom{|X\setminus D|}{u_X},\qquad\text{where}\quad
  \binom\nu u=\frac{d^u}{u!}\prod_{i=0}^{u-1}\Bigl(1+\frac{\nu-i-d}{d}\Bigr);
\]
here $|\nu-i-d|\le a$ for $\nu=|X\setminus D|\in[d-C-2h,d+C]$ and $i<u_X\le2L$. For each of these
sets $U$ the number of perfect matchings of $K_0-D-U$ is $\prod_jw_j!$, where $w_j$ is the
common surviving size of $X_j^+$ and $X_j^-$. We have $|w_j-d|\le a$, and
$\sum_j(w_j-d)=-h-L$ because $\sum_Xw_X=2dr-2h-2L$. Moreover
\[
  \frac{w!}{d!}=d^{\,w-d}\prod_{i=1}^{w-d}\Bigl(1+\frac id\Bigr)\quad(w\ge d),\qquad
  \frac{w!}{d!}=d^{\,w-d}\prod_{i=0}^{d-w-1}\Bigl(1-\frac id\Bigr)^{-1}\quad(w<d).
\]
Hence the contribution of the vector $u$ to $m_{dr-L-h}(K_0-D)$ is
\[
  \frac{d^{2L}}{\prod_Xu_X!}\,(d!)^r\,d^{-h-L}\,\rho_u=\frac{d^{-h}Z}{\prod_Xu_X!}\,\rho_u ,
\]
where $\rho_u$ is a product of at most $2L+ra\le(r+2)a$ factors of the form $1+x$ or
$(1+x)^{-1}$ with $|x|\le a/d$. By the fact above with $\ell=(r+2)a$,
$|\rho_u-1|\le4(r+2)a^2/d$. Summing over
the contributing vectors we obtain
\[
  \Bigl|\frac{d^h\,m_{dr-L-h}(K_0-D)}{Z}-\sum_{u}\frac{1}{\prod_Xu_X!}\Bigr|
  \le\frac{4(r+2)a^2}{d}\sum_{u}\frac{1}{\prod_Xu_X!}.
\]
By the multinomial theorem,
\[
  T(z)=\frac1{(2L)!}\Bigl(\sum_Xz^{q(X)}\Bigr)^{2L}=\sum_{(u_X):\,\sum_Xu_X=2L}\frac{z^{\sum_Xu_Xq(X)}}{\prod_Xu_X!},
\]
so the sum of $1/\prod_Xu_X!$ over the contributing vectors is the coefficient
$t(q(V)-q(D))\le(2r)^{2L}$ of $z^{q(V)-q(D)}$ in $T(z)$. This proves (ii) with
$C'=4(r+2)a^2(2r)^{2L}$.

(iii) The graph $rK_{d,d}$ is the model graph of a partition into paired classes with $d$
elements each. For it $q(V)=0$, and (ii) with $C=0$, $h=0$ and $D=\emptyset$ gives
$|m_{dr-L}(rK_{d,d})/Z-c_0|\le C'/d\le\eps$ for large $d$.
\end{proof}

\begin{lemma}\label{lem:clique}
For all $r,L\ge1$, $C$ and $\eps>0$ there is $d_0$ such that the following holds for
$d\ge d_0$. If a $d$-regular graph $G$ on $2dr$ vertices has a cell structure with constant
$C$ whose involution has a fixed point, then $m_{dr-L}(G)\le\eps Z$.
\end{lemma}

\begin{proof}
Let $K_0$ be the model graph, and $E_\pm$, $\mathcal E$ as in Lemma~\ref{lem:editexp} with
$K=K_0$. We have $|E_+|\le Cd$. The graph $G$ has $d^2r$ edges, and $K_0$ has at most
$r(d+C)^2$ edges, because a pair of partner classes spans at most $(d+C)^2$ edges and a
class which is its own partner fewer than $(d+C)^2/2$. Since
$|E(K_0)|-|E_-|=|E(G)|-|E_+|$ is the number of common edges of $G$ and $K_0$, we get, for
$d\ge C$,
\begin{equation}\label{eq:changed}
  |E_-|=|E(K_0)|-|E(G)|+|E_+|\le(3r+1)Cd,\qquad|\mathcal E|\le C_4d,\quad C_4=(3r+2)C .
\end{equation}
Let $C_2$ and $d_0$ be the constants of Lemma~\ref{lem:residual}(i) and let $d\ge d_0$. By
that lemma,
\[
  \mu_h:=\max_{|D|=2h}\frac{m_{dr-L-h}(K_0-D)}{Z}\le C_2^{\,h+1}d^{-h}\qquad(h\le dr-L).
\]
The number of matchings of size $h$ in $\mathcal E$ is at most
$\binom{|\mathcal E|}{h}\le(C_4d)^h/h!$. In \eqref{eq:editexp} with $k=dr-L$, the term of a
matching $S$ with $h$ edges is at most $\mu_hZ$ in absolute value, since $|V(S)|=2h$. Hence,
for every $h_0\ge0$,
\[
  \frac{m_{dr-L}(G)}{Z}\le\sum_{h\le h_0}\frac{(C_4d)^h}{h!}\,\mu_h
  +C_2\sum_{h>h_0}\frac{(C_2C_4)^h}{h!}.
\]
Choose $h_0$ such that the last sum is at most $\eps/2$. We now improve the bound for
$\mu_h$ when $h\le h_0$. Let $X$ be a class which is its own partner, let
$d\ge2(C+2h_0+2L)$, and let $D$ and $U$ be as in the proof of Lemma~\ref{lem:residual}(i)
with $h\le h_0$. Then $w=w_X\ge d-C-2h-2L\ge d/2$. The graph $K_0-D-U$ has no perfect
matching if $w$ is odd. If $w$ is even, the component of $X$ has $(w-1)(w-3)\cdots1$ perfect
matchings, and
\[
  \frac{\bigl((w-1)(w-3)\cdots1\bigr)^2}{w!}=\prod_{j=1}^{w/2}\Bigl(1-\frac1{2j}\Bigr)
  \le\exp\Bigl(-\sum_{j=1}^{w/2}\frac1{2j}\Bigr)\le\Bigl(\frac w2\Bigr)^{-1/2}\le\Bigl(\frac d4\Bigr)^{-1/2},
\]
because $\sum_{j=1}^{\ell}1/j\ge\log\ell$ for $\ell\ge1$. So in the proof of Lemma~\ref{lem:residual}(i) the
factor $\sqrt{w_X!}$ may be replaced by $(d/4)^{-1/4}\sqrt{w_X!}$, which gives
$\mu_h\le(d/4)^{-1/4}C_2^{\,h+1}d^{-h}$ for $h\le h_0$. Therefore the first sum is at most
$C_2e^{C_2C_4}(d/4)^{-1/4}$, and this is at most $\eps/2$ for large $d$.
\end{proof}

\subsection{Reassignment and balance}\label{ssec:balance}

\begin{lemma}\label{lem:balance}
Let $G$ be a $d$-regular graph on $2dr$ vertices and let $X_j^\pm$ $(1\le j\le r)$ be a
partition of its vertex set into paired classes, with model graph $K_0$ and sets $E_\pm$
of added and missing edges.
\begin{enumerate}
\item[\textup{(i)}] For every vertex $v$, with partner class $X'$,
$\deg_{E_-}(v)+d=\deg_{E_+}(v)+|X'|$. Moreover
$|E_-|+rd^2=|E_+|+\sum_{j}|X_j^+|\,|X_j^-|$.
\item[\textup{(ii)}] For all $r\ge1$ and $C$ there are $C'$ and $d_0$ such that for
$d\ge d_0$ the following holds. If the partition is a paired cell structure for $G$ with
constant $C$, then $G$ has a paired cell structure with constant $C'$ in which every
vertex has at least $d/(4r)$ neighbours in its partner class.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The neighbours of $v$ in $K_0$ are the vertices of $X'$, so the degree of $v$ in $K_0$
is $|X'|$. The edges of $K_0$ at $v$ are the edges of $G$ at $v$ which are not added,
together with the missing edges at $v$; hence $|X'|=d-\deg_{E_+}(v)+\deg_{E_-}(v)$. In the
same way $|E(K_0)|=|E(G)|-|E_+|+|E_-|$, where $|E(G)|=rd^2$ and
$|E(K_0)|=\sum_j|X_j^+|\,|X_j^-|$.

(ii) Let $d\ge16rC$. Call a vertex \emph{poor} if it has fewer than $d/2$ neighbours in its
partner class. An edge of $G$ is added exactly when its ends do not lie in partner classes,
so a poor vertex is incident with more than $d/2$ added edges. Since the added edges have at
most $2Cd$ ends in all, there are at most $4C$ poor vertices. For each poor vertex $v$
choose a class $Y(v)$ containing at least $d/(2r)$ of the $d$ neighbours of $v$, and move
$v$ into the partner class of $Y(v)$; all poor vertices are moved simultaneously. The new
classes differ from the old ones in at most $4C$ vertices, so their sizes lie in
$[d-5C,d+5C]$. An edge of $G$ which is not in the new model graph is an added edge of the
old one or is incident with a moved vertex; there are at most $Cd+4Cd=5Cd$ such edges. The
new partner class of a moved vertex $v$ contains the vertices of $Y(v)$ which are not
moved, so $v$ has at least $d/(2r)-4C$ neighbours in it; a vertex which is not moved has
at least $d/2-4C$ neighbours in its new partner class. Both numbers are at least $d/(4r)$
because $d\ge16rC$. Thus (ii) holds with $C'=5C$ and $d_0=16rC$.
\end{proof}

In the situation of Lemma~\ref{lem:balance} a missing edge joins two partner classes and
has charge $q(e)=q(V(e))=0$. An added edge joins two vertices of one class or two vertices
whose classes belong to different pairs, so its charge is one of the vectors
\begin{equation}\label{eq:charges}
  \pm2e_j\quad(1\le j\le r),\qquad\pm e_j\pm e_l\quad(1\le j<l\le r).
\end{equation}
Writing $|X_j^+|=d+a_j$ and $|X_j^-|=d+a_j'$ we have $\sum_j(a_j+a_j')=0$ and therefore
$\sum_j|X_j^+|\,|X_j^-|-rd^2=\sum_ja_ja_j'$. So for a paired cell structure with constant
$C$ Lemma~\ref{lem:balance}(i) gives
\begin{equation}\label{eq:balance}
  \bigl||E_+|-|E_-|\bigr|\le rC^2,\qquad
  \bigl|\deg_{E_+}(v)-\deg_{E_-}(v)\bigr|\le C .
\end{equation}

\subsection{Strict loss at positive edit density}\label{ssec:strictloss}

Let $G$ be a graph on a set $V$ of $2dr$ vertices with a partition of $V$ into paired classes
$X_j^\pm$ $(1\le j\le r)$, and let $K_0$, $q$, $E_\pm$, $\mathcal E$ be as above. The
\emph{edit series} of $G$ with respect to this partition is
\begin{equation}\label{eq:editseries}
  \Sigma(G)=\sum_{S}(-1)^{|S\cap E_-|}\,d^{-|S|}\,t\bigl(q(V)-q(V(S))\bigr),
\end{equation}
the sum being over all matchings $S\subseteq\mathcal E$, the empty matching included.

We shall use the following properties of the function $T$ of \eqref{eq:Tz}. Put
\[
  \rho=\frac{\pi}{12r},\qquad\omega=1-\cos\frac{\pi}{6r}\in(0,1],
\]
and let $\mathfrak B$ be the set of all $\theta\in[-\pi,\pi]^r$ with
$(3j-2)\rho\le\theta_j\le(3j-1)\rho$ for $1\le j\le r$. Then, for $\theta\in\mathfrak B$ and
$z=(e^{i\theta_1},\dots,e^{i\theta_r})$,
\begin{equation}\label{eq:boxfacts}
  T(z)\ge\frac1{(2L)!}\qquad\text{and}\qquad
  \re z^q\le1-\omega\quad\text{for every $q$ in the list \eqref{eq:charges}.}
\end{equation}
Indeed, $0<\theta_j\le(3r-1)\rho<\pi/4$ for all $j$, so
$2\sum_j\cos\theta_j\ge\sqrt2\,r\ge1$, which gives the first inequality. For the second,
$\re z^q=\cos\phi$ with $\phi=\sum_jq_j\theta_j$. If $q=\pm2e_j$ then $|\phi|=2\theta_j$,
and if $q=\pm e_j\pm e_l$ with $j<l$ then $|\phi|$ is $\theta_j+\theta_l$ or
$\theta_l-\theta_j\ge(3l-2)\rho-(3j-1)\rho\ge2\rho$. In all cases
$2\rho\le|\phi|\le2(3r-1)\rho<\pi/2$, and the cosine is even and decreasing on $[0,\pi]$, so
$\cos\phi\le\cos2\rho=1-\omega$. The set $\mathfrak B$ is a product of $r$ intervals of
length $\rho$ and $T\ge0$, so by \eqref{eq:boxfacts}
\begin{equation}\label{eq:beta}
  \beta:=\bigl\langle T\,\one_{\mathfrak B}\bigr\rangle
  \ge\frac{1}{(2L)!}\Bigl(\frac{\rho}{2\pi}\Bigr)^{r}=\frac{1}{(2L)!\,(24r)^{r}}>0 .
\end{equation}
Moreover, for every $q$ in the list \eqref{eq:charges}, the number
$t(q)=t(-q)=\langle T(z)z^{q}\rangle$ is real, so $t(q)=\langle T(z)\re z^q\rangle$; the function $T(z)(1-\re z^q)$ is nonnegative on the torus
and at least $\omega T(z)$ on $\mathfrak B$, whence
\begin{equation}\label{eq:firstgain}
  c_0-t(q)=\bigl\langle T(z)\,(1-\re z^q)\bigr\rangle\ge\omega\beta .
\end{equation}

\begin{lemma}\label{lem:strictloss}
Let $r,L\ge1$ and $C\ge0$ be given.
\begin{enumerate}
\item[\textup{(i)}] For every $\eps>0$ there is $d_0$ such that for every $d\ge d_0$ and
every $d$-regular graph $G$ on $2dr$ vertices with a paired cell structure with constant
$C$, the edit series with respect to this cell structure satisfies
$\bigl|m_{dr-L}(G)/Z-\Sigma(G)\bigr|\le\eps$.
\item[\textup{(ii)}] For every $\eta>0$ there are $\delta>0$ and $d_0$ such that for
$d\ge d_0$ the following holds. If $G$ is a $d$-regular graph on $2dr$ vertices with a
paired cell structure with constant $C$ in which every vertex has at least $d/(4r)$
neighbours in its partner class, and if $|E_+|\ge\eta d$, then $\Sigma(G)\le c_0-\delta$.
\end{enumerate}
Consequently, for every $\eta>0$ there are $\delta>0$ and $d_0$ such that for $d\ge d_0$
every graph $G$ as in \textup{(ii)} with $|E_+|\ge\eta d$ satisfies
$m_{dr-L}(G)\le(c_0-\delta)Z$.
\end{lemma}

\begin{proof}
Let $G$ be a $d$-regular graph on $2dr$ vertices with a paired cell structure with constant
$C$, where $d\ge1$. By \eqref{eq:balance}, $|E_-|\le|E_+|+rC^2\le Cd+rC^2$, so
\begin{equation}\label{eq:changedpaired}
  |\mathcal E|\le C_5d,\qquad C_5=2C+rC^2 .
\end{equation}
In particular, for every $h\ge0$ the number of matchings with $h$ edges in $\mathcal E$ is
at most $\binom{|\mathcal E|}{h}\le(C_5d)^h/h!$.

(i) Let $k=dr-L$ and $c_T=(2r)^{2L}/(2L)!$, so that $0\le t(w)\le c_T$ for all $w$. Let $C_2>0$
be the constant of Lemma~\ref{lem:residual}(i) for $r,L,C$. The series
$\sum_hC_5^h(C_2^{h+1}+c_T)/h!$ converges; we choose $h_0$ such that
\begin{equation}\label{eq:tailchoice}
  \sum_{h>h_0}\frac{C_5^h\bigl(C_2^{h+1}+c_T\bigr)}{h!}\le\frac\eps2 .
\end{equation}
For $h\le h_0$ let $C'_h$ be the constant of Lemma~\ref{lem:residual}(ii) for $r,L,C,h$. Let
$d$ be at least $h_0+L$, at least the thresholds of Lemma~\ref{lem:residual}(i) and of
Lemma~\ref{lem:residual}(ii) for each $h\le h_0$, and so large that
$\sum_{h\le h_0}C_5^hC'_h/h!\le\eps d/2$. By Lemma~\ref{lem:editexp} with $K=K_0$ and by
\eqref{eq:editseries},
\[
  \frac{m_k(G)}{Z}-\Sigma(G)=\sum_{S}(-1)^{|S\cap E_-|}\,\Delta_S,
\]
the sum being over all matchings $S\subseteq\mathcal E$, where
\[
  \Delta_S=\frac{m_{k-|S|}(K_0-V(S))}{Z}-d^{-|S|}\,t\bigl(q(V)-q(V(S))\bigr)
\]
and the first term is to be read as $0$ when $|S|>k$. Let $S$ be such a matching and
$h=|S|$; the set $V(S)$ has $2h$ elements. If $h\le h_0$, then $h\le k$ and
$|\Delta_S|\le C'_hd^{-h-1}$ by Lemma~\ref{lem:residual}(ii). If $h>h_0$, then $\Delta_S$ is the
difference of two nonnegative numbers, the first of which is at most $C_2^{h+1}d^{-h}$ by
Lemma~\ref{lem:residual}(i), or zero if $h>k$, and the second of which is at most
$c_Td^{-h}$; hence $|\Delta_S|\le(C_2^{h+1}+c_T)d^{-h}$. Summing over the at most $(C_5d)^h/h!$
matchings with $h$ edges and then over $h$, we get from \eqref{eq:tailchoice}
\[
  \Bigl|\frac{m_k(G)}{Z}-\Sigma(G)\Bigr|
  \le\frac1d\sum_{h\le h_0}\frac{C_5^hC'_h}{h!}+\sum_{h>h_0}\frac{C_5^h\bigl(C_2^{h+1}+c_T\bigr)}{h!}
  \le\frac\eps2+\frac\eps2 .
\]

(ii) Let $\eta>0$, let $d\ge\max\{1,8rC\}$, and let $G$ satisfy the hypotheses of (ii),
including $|E_+|\ge\eta d$. For a point
$z=(e^{i\theta_1},\dots,e^{i\theta_r})$ of the torus put
\[
  w_e(z)=\frac{\epsilon_ez^{q(e)}}{d}\quad(e\in\mathcal E),\qquad
  W(z)=\sum_{S}\prod_{e\in S}w_e(z),
\]
where $\epsilon_e=1$ for $e\in E_+$, $\epsilon_e=-1$ for $e\in E_-$, and the sum is over
all matchings $S\subseteq\mathcal E$. Thus $|w_e|=1/d$, and $w_e=-1/d$ for $e\in E_-$,
because a missing edge has charge $0$. For a matching $S$ we have
$\prod_{e\in S}w_e(z)=(-1)^{|S\cap E_-|}d^{-|S|}z^{q(V(S))}$, so by \eqref{eq:Tz} and
\eqref{eq:editseries}, and because $\Sigma(G)$ is real, $T\ge0$ and $|z^{-q(V)}|=1$,
\begin{equation}\label{eq:SigmaW}
  \Sigma(G)=\bigl\langle T(z)\,z^{-q(V)}\,W(z)\bigr\rangle\le\bigl\langle T\,|W|\bigr\rangle .
\end{equation}
Let $0\le\varsigma\le1$ and let $z$ be a point of the torus such that
\begin{equation}\label{eq:rehyp}
  \re z^q\le1-\varsigma\qquad\text{for every $q$ in the list \eqref{eq:charges}.}
\end{equation}
We shall prove that
\begin{equation}\label{eq:Wbound}
  |W(z)|\le\exp\Bigl(\frac{C_6}{\sqrt d}-\frac{\varsigma\eta}{32r}\Bigr)+\frac{C_7}{d^{1/4}},
  \qquad C_6=rC^2+C_5+8C_5^2,\quad C_7=(4C_5^2+C_5)e^{C_5}.
\end{equation}

\emph{Step 1: a product formula.} For a vertex $u$ let $\deg_{\mathcal E}(u)$ be the number
of changed edges at $u$; then $\sum_u\deg_{\mathcal E}(u)=2|\mathcal E|\le2C_5d$. Let $J$ be
the set of vertices $u$ with $\deg_{\mathcal E}(u)>d^{3/4}$, so that
\begin{equation}\label{eq:Jsize}
  |J|\le2C_5d^{1/4}.
\end{equation}
Let $E_J$ be the set of changed edges with both ends in $J$, so $|E_J|\le|J|^2$; for
$v\in J$ let $E_v$ be the set of changed edges joining $v$ to the complement of $J$; and
let $E_0$ be the set of changed edges with no end in $J$. These sets are disjoint and their
union is $\mathcal E$. Put
\begin{equation}\label{eq:W2}
  W_2(z)=\prod_{e\in E_0}\bigl(1+w_e(z)\bigr)\prod_{v\in J}\Bigl(1+\sum_{e\in E_v}w_e(z)\Bigr).
\end{equation}
We claim that
\begin{equation}\label{eq:WW2}
  |W(z)-W_2(z)|\le C_7d^{-1/4}.
\end{equation}
Since $|w_e|=1/d$, for every set $F_0\subseteq\mathcal E$ we have, by
\eqref{eq:changedpaired},
\begin{equation}\label{eq:supersets}
  \sum_{F_0\subseteq F\subseteq\mathcal E}\ \prod_{e\in F}|w_e|
  =d^{-|F_0|}\Bigl(1+\frac1d\Bigr)^{|\mathcal E|-|F_0|}\le d^{-|F_0|}e^{C_5}.
\end{equation}
Expanding the products in \eqref{eq:W2}, we see that $W_2$ is the sum of
$\prod_{e\in F}w_e$ over the family $\mathcal F$ of all sets
$F\subseteq\mathcal E\setminus E_J$ which contain at most one edge of $E_v$ for each
$v\in J$. A matching $S\subseteq\mathcal E$ which contains no edge of $E_J$ belongs to
$\mathcal F$. Conversely, let $F\in\mathcal F$ and suppose that $F$ is not a matching, so
that two edges of $F$ have a common end $u$. If $u$ were in $J$, both edges would belong to
$E_u$; hence $u\notin J$. Therefore $W-W_2$ is the sum of $\prod_{e\in S}w_e$ over the
matchings $S\subseteq\mathcal E$ containing an edge of $E_J$, minus the sum of
$\prod_{e\in F}w_e$ over the sets $F\in\mathcal F$ which contain two changed edges with a
common end outside $J$. By \eqref{eq:supersets} and \eqref{eq:Jsize} the first sum is at
most $|E_J|\,d^{-1}e^{C_5}\le4C_5^2e^{C_5}d^{-1/2}$ in absolute value. The number of pairs of
changed edges with a common end outside $J$ is at most
\[
  \sum_{u\notin J}\binom{\deg_{\mathcal E}(u)}{2}\le\frac{d^{3/4}}2\sum_u\deg_{\mathcal E}(u)
  \le C_5d^{7/4},
\]
so by \eqref{eq:supersets} the second sum is at most $C_5d^{7/4}\cdot d^{-2}e^{C_5}$ in
absolute value. This proves \eqref{eq:WW2}.

\emph{Step 2: the factors.} Let $\nu_\pm=|E_0\cap E_\pm|$ and, for $v\in J$, let
$a_v^\pm=|E_v\cap E_\pm|/d$. For $e\in E_0\cap E_-$ we have
$0\le1+w_e=1-1/d\le e^{-1/d}$. For $e\in E_0\cap E_+$, by \eqref{eq:rehyp},
\[
  |1+w_e|^2=1+\frac{2\re z^{q(e)}}{d}+\frac1{d^2}\le\exp\Bigl(\frac{2(1-\varsigma)}{d}+\frac1{d^2}\Bigr).
\]
Now let $v\in J$. The factor of $v$ in \eqref{eq:W2} is $\gamma_v+\xi_v$, where
\[
  \gamma_v=1-a_v^-,\qquad\xi_v=\frac1d\sum_{e\in E_v\cap E_+}z^{q(e)} .
\]
The missing edges at $v$ join $v$ to the vertices of its partner class $X'$ which are not
neighbours of $v$. Since $|X'|\le d+C$ and $v$ has at least $d/(4r)$ neighbours in $X'$,
we get $da_v^-\le d+C-d/(4r)$, and as $d\ge8rC$,
\begin{equation}\label{eq:mv}
  \frac1{8r}\le\gamma_v\le1 .
\end{equation}
The added edges at $v$ are edges of $G$, so $a_v^+\le1$. Moreover $|\xi_v|\le a_v^+$, and
$\re\xi_v\le(1-\varsigma)a_v^+$ by \eqref{eq:rehyp}. Hence
\[
  |\gamma_v+\xi_v|^2=\gamma_v^2+2\gamma_v\re\xi_v+|\xi_v|^2
  \le(\gamma_v+a_v^+)^2-2\varsigma\gamma_va_v^+
  \le(\gamma_v+a_v^+)^2\Bigl(1-\frac{\varsigma\gamma_va_v^+}{2}\Bigr),
\]
where the last step uses $(\gamma_v+a_v^+)^2\le4$. With
$\gamma_v+a_v^+=1+a_v^+-a_v^-\le\exp(a_v^+-a_v^-)$, with $1-x\le e^{-x}$ and with
\eqref{eq:mv} this gives
\[
  |\gamma_v+\xi_v|\le\exp\Bigl(a_v^+-a_v^--\frac{\varsigma\gamma_va_v^+}{4}\Bigr)
  \le\exp\Bigl(a_v^+-a_v^--\frac{\varsigma a_v^+}{32r}\Bigr).
\]
Multiplying the bounds for all factors of \eqref{eq:W2}, and using
$1-\varsigma\le1-\varsigma/(32r)$, we obtain
\[
  |W_2(z)|\le\exp\Bigl(\frac{P_+-P_-}{d}+\frac{\nu_+}{2d^2}-\frac{\varsigma}{32r}\cdot\frac{P_+}{d}\Bigr),
  \qquad P_\pm=\nu_\pm+d\sum_{v\in J}a_v^\pm .
\]
Here $P_+=|E_+|-|E_+\cap E_J|$ and $P_-=|E_-|-|E_-\cap E_J|$. By \eqref{eq:balance},
$P_+-P_-\le|E_+|-|E_-|+|E_J|\le rC^2+|J|^2$; by hypothesis, $P_+\ge\eta d-|J|^2$; and
$\nu_+\le C_5d$. Since $\varsigma/(32r)\le1$ and $|J|^2\le4C_5^2d^{1/2}$ by \eqref{eq:Jsize},
\[
  |W_2(z)|\le\exp\Bigl(\frac{rC^2+C_5+2|J|^2}{d}-\frac{\varsigma\eta}{32r}\Bigr)
  \le\exp\Bigl(\frac{C_6}{\sqrt d}-\frac{\varsigma\eta}{32r}\Bigr).
\]
Together with \eqref{eq:WW2} this proves \eqref{eq:Wbound}.

\emph{Step 3: conclusion.} Put
\[
  u_d=\exp\bigl(C_6d^{-1/2}\bigr)-1+C_7d^{-1/4},
\]
a quantity which depends only on $r$, $C$ and $d$ and tends to $0$ as $d\to\infty$. Every
point $z$ of the torus satisfies \eqref{eq:rehyp} with $\varsigma=0$, so
$|W(z)|\le1+u_d$ by \eqref{eq:Wbound}. For $\theta\in\mathfrak B$ the point $z$ satisfies
\eqref{eq:rehyp} with $\varsigma=\omega$ by \eqref{eq:boxfacts}, so \eqref{eq:Wbound}
gives $|W(z)|\le e^{-\omega\eta/(32r)}+u_d$. By \eqref{eq:SigmaW}, since $T\ge0$,
$\langle T\rangle=c_0$ and $\langle T\one_{\mathfrak B}\rangle=\beta$,
\[
  \Sigma(G)\le(1+u_d)\,(c_0-\beta)+\bigl(e^{-\omega\eta/(32r)}+u_d\bigr)\beta
  =(1+u_d)\,c_0-\bigl(1-e^{-\omega\eta/(32r)}\bigr)\beta .
\]
Let $\delta=\frac12\bigl(1-e^{-\omega\eta/(32r)}\bigr)\beta$, which is positive by
\eqref{eq:beta}, and let $d_0\ge\max\{1,8rC\}$ be such that $u_dc_0\le\delta$ for
$d\ge d_0$. Then $\Sigma(G)\le c_0-\delta$ for $d\ge d_0$. This proves (ii).

For the last statement let $\delta$ and $d_0$ be as in (ii), and let $d_1$ be the threshold
of (i) for $\eps=\delta/2$. For $d\ge\max\{d_0,d_1\}$ and $G$ as in (ii) we get
$m_{dr-L}(G)/Z\le\Sigma(G)+\delta/2\le c_0-\delta/2$, so the statement holds with
$\delta/2$ in place of $\delta$.
\end{proof}

\subsection{The first edit scale}\label{ssec:firstscale}

\begin{lemma}\label{lem:firstscale}
For all $r,L\ge1$ and $C\ge0$ there are $\eta>0$ and $d_0$ such that the following holds for
$d\ge d_0$. Let $G$ be a $d$-regular graph on $2dr$ vertices and let $X_j^\pm$
$(1\le j\le r)$ be a partition of its vertex set into paired classes with sizes in
$[d-C,d+C]$, with at most $\eta d$ added edges. Then $m_{dr-L}(G)\le m_{dr-L}(rK_{d,d})$.
\end{lemma}

\begin{proof}
Let $C_2\ge1$ be a constant for which Lemma~\ref{lem:residual}(i) holds for $r,L,C$, let
$C'$ be the constant of Lemma~\ref{lem:residual}(ii) for $r,L,C$ and $h=1$, and let
$\omega$ and $\beta$ be as in \eqref{eq:firstgain}. Put
\[
  \eta=\min\Bigl\{\frac18,\ \frac1{2C_2},\ \frac{\omega\beta}{16\,C_2^3}\Bigr\},
\]
and let $d$ be at least the thresholds of Lemma~\ref{lem:residual}(i) and of
Lemma~\ref{lem:residual}(ii) for $h=1$, and
$d\ge\max\{2C+1,\,L+1,\,8C'/(\omega\beta)\}$. Let $G$ and the classes be as in the statement,
let $k=dr-L\ge1$ and $H=rK_{d,d}$.

\emph{The classes.} At most $2|E_+|\le2\eta d\le d/4$ vertices are incident with an added
edge, and every class has at least $d-C>d/4$ elements. Hence every class $X$ contains a
vertex $v$ with $\deg_{E_+}(v)=0$, and by Lemma~\ref{lem:balance}(i) the partner class $X'$
of $X$ has $d+\deg_{E_-}(v)\ge d$ elements. Every class is the partner class of a class, so
each of the $2r$ classes has at least $d$ elements; as their sizes add up to $2dr$, each
class has exactly $d$ elements. Consequently $q(V)=0$, the model graph $K_0$ is a disjoint
union of $r$ copies of $K_{d,d}$, so that $m_j(K_0)=m_j(H)$ for all $j$, and the second
identity of Lemma~\ref{lem:balance}(i) gives $|E_-|=|E_+|$. Let $a$ be this common number.
If $a=0$ then $G=K_0$ and $m_k(G)=m_k(H)$. Let $a\ge1$.

\emph{The expansion.} In \eqref{eq:editexp} with $K=K_0$, the term of the empty matching is
$m_k(K_0)=m_k(H)$, and the term of a single edge $e$ is $m_{k-1}(K_0-V(e))$ for $e\in E_+$
and $-m_{k-1}(K_0-V(e))$ for $e\in E_-$. Hence
\begin{equation}\label{eq:firstorder}
  m_k(H)-m_k(G)=\sum_{e\in E_-}m_{k-1}\bigl(K_0-V(e)\bigr)-\sum_{e\in E_+}m_{k-1}\bigl(K_0-V(e)\bigr)-\Xi ,
\end{equation}
where $\Xi$ is the sum of the terms of \eqref{eq:editexp} with $2\le|S|\le k$.

\emph{The terms of order one.} By Lemma~\ref{lem:residual}(ii) with $h=1$ and $q(V)=0$, for
every changed edge $e$,
\[
  \Bigl|\frac{d\,m_{k-1}(K_0-V(e))}{Z}-t\bigl(-q(e)\bigr)\Bigr|\le\frac{C'}{d}.
\]
A missing edge has charge $0$, and $t(0)=c_0$. The charge $q$ of an added edge belongs to
the list \eqref{eq:charges}, and $t(-q)=t(q)\le c_0-\omega\beta$ by \eqref{eq:firstgain}.
Since there are $a$ missing and $a$ added edges, the two sums in \eqref{eq:firstorder}
differ by at least
\[
  a\Bigl(c_0-\frac{C'}d\Bigr)\frac Zd-a\Bigl(c_0-\omega\beta+\frac{C'}d\Bigr)\frac Zd
  =\frac{aZ}{d}\Bigl(\omega\beta-\frac{2C'}{d}\Bigr)\ge\frac34\,\omega\beta\,\frac{aZ}{d}.
\]

\emph{The terms of higher order.} We have $|\mathcal E|=2a$, so there are at most
$\binom{2a}{h}\le(2a)^h/h!$ matchings with $h$ edges in $\mathcal E$, and by
Lemma~\ref{lem:residual}(i) the term of each of them in \eqref{eq:editexp} is at most
$C_2^{h+1}d^{-h}Z$ in absolute value. Let $x=2aC_2/d$; then $x\le2\eta C_2\le1$, and
\[
  |\Xi|\le C_2Z\sum_{h\ge2}\frac{x^h}{h!}\le C_2Z\,x^2\sum_{h\ge2}\frac1{h!}\le C_2Z\,x^2
  =4C_2^3\,\frac ad\cdot\frac{aZ}{d}\le4C_2^3\,\eta\,\frac{aZ}{d}\le\frac14\,\omega\beta\,\frac{aZ}{d}.
\]
By \eqref{eq:firstorder}, $m_k(H)-m_k(G)\ge\frac12\omega\beta\,aZ/d>0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fixed}}

Fix $r$ and $L$, let $H=rK_{d,d}$, and recall that $c_0=t(0)>0$. We choose constants in the
following order; each depends only on $r$, $L$ and the constants chosen before it.
\begin{enumerate}
\item[\textup{(a)}] By the last statement of Lemma~\ref{lem:partition} with $c=c_0/2$ there
are $C_8$ and $d_1$ such that for $d\ge d_1$ every $d$-regular graph $G$ on $2dr$ vertices
with $m_{dr-L}(G)\ge\frac12c_0Z$ has a cell structure with constant $C_8$.
\item[\textup{(b)}] Let $d_2$ be the threshold of Lemma~\ref{lem:clique} for the constant
$C_8$ and $\eps=c_0/4$.
\item[\textup{(c)}] Let $C_9$ and $d_3$ be given by Lemma~\ref{lem:balance}(ii) for the
constant $C_8$.
\item[\textup{(d)}] Let $\eta>0$ and $d_4$ be given by Lemma~\ref{lem:firstscale} for the
constant $C_9$.
\item[\textup{(e)}] Let $\delta>0$ and $d_5$ be given by the last statement of
Lemma~\ref{lem:strictloss} for the constant $C_9$ and this $\eta$.
\item[\textup{(f)}] Let $d_6$ be the threshold of Lemma~\ref{lem:residual}(iii) for
$\eps=\min\{c_0/4,\delta/2\}$.
\end{enumerate}
Let $d_0=\max\{d_1,\dots,d_6\}$, let $d\ge d_0$, and let $G$ be a $d$-regular graph on $2dr$
vertices. Suppose that $m_{dr-L}(G)>m_{dr-L}(H)$. By (f),
\begin{equation}\label{eq:Hlower}
  m_{dr-L}(H)\ge\bigl(c_0-\min\{c_0/4,\delta/2\}\bigr)Z .
\end{equation}
In particular $m_{dr-L}(G)>m_{dr-L}(H)\ge\frac34c_0Z\ge\frac12c_0Z$, so by (a) the graph
$G$ has a cell structure with constant $C_8$.

If the involution of this cell structure had a fixed point, then (b) would give
$m_{dr-L}(G)\le\frac14c_0Z<\frac34c_0Z\le m_{dr-L}(H)$, which is not the case. So the cell
structure is paired, and by (c) the graph $G$ has a paired cell structure with constant
$C_9$ in which every vertex has at least $d/(4r)$ neighbours in its partner class. Let
$E_+$ be the set of added edges of this cell structure; its classes have sizes in
$[d-C_9,d+C_9]$.

If $|E_+|\le\eta d$, then (d) gives $m_{dr-L}(G)\le m_{dr-L}(H)$. If $|E_+|>\eta d$, then
(e) and \eqref{eq:Hlower} give
$m_{dr-L}(G)\le(c_0-\delta)Z<(c_0-\delta/2)Z\le m_{dr-L}(H)$. In both cases we have a
contradiction. Hence $m_{dr-L}(G)\le m_{dr-L}(H)$ for every $d\ge d_0$ and every $d$-regular
graph $G$ on $2dr$ vertices. \qed

\section{Proof of the main theorem}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $C_*$ be the constant of Corollary~\ref{cor:localization}; we may assume that it is an
integer. For integers $1\le r,L\le C_*$ let $d_0(r,L)$ be the threshold of
Theorem~\ref{thm:fixed}, and put
\[
  d_*=\max_{1\le r,L\le C_*}d_0(r,L),\qquad n_0=2C_*d_*+1 .
\]
Let $n\ge n_0$, let $d$ be such that $2d$ divides $n$, let $G$ be a $d$-regular graph on
$n$ vertices, and let $r=n/(2d)$, $N=dr$ and $H=rK_{d,d}$. Suppose that $m_k(G)>m_k(H)$
for some $k$. By Corollary~\ref{cor:localization} we have $r\le C_*$ and $k<N$, and
$L=N-k$ satisfies $1\le L\le C_*$. Then
\[
  d=\frac{n}{2r}\ge\frac{n_0}{2C_*}>d_*\ge d_0(r,L),
\]
and Theorem~\ref{thm:fixed} gives $m_{dr-L}(G)\le m_{dr-L}(H)$, that is,
$m_k(G)\le m_k(H)$. This contradiction proves the theorem.
\end{proof}

\subsection*{What remains}

The argument shows more precisely where the conjecture is still open. By
Lemma~\ref{lem:low}, Corollary~\ref{cor:localization} and Theorem~\ref{thm:fixed}, every
$d$-regular graph $G$ on $n=2dr$ vertices with $m_k(G)>m_k(rK_{d,d})$ for some $k$
satisfies
\[
  1\le r\le C_*,\qquad1\le dr-k\le C_*,\qquad d<d_0(r,dr-k),\qquad k\ge3 .
\]
This is a finite set of triples $(d,r,k)$, and hence a finite set of graphs up to
isomorphism. The constants $C_*$ and $d_0(r,L)$ are not explicit. The constant $C_*$ is
obtained in Sections~\ref{sec:interior} and~\ref{sec:few} by arguments by contradiction
along sequences of graphs, and the thresholds of Section~\ref{sec:fixed} depend on
constants which we have not computed. A proof of the conjecture for all orders along the
present lines would require effective versions of these steps, with constants small enough
for the remaining graphs to be examined. Theorem~\ref{thm:main} gives no information on
whether the conjecture holds for the orders $n<n_0$.

\subsection*{Formal verification}
Theorem~\ref{thm:main} has been formally verified in Lean~4 \cite{dMU21} with the library
Mathlib \cite{Mat20}. The Lean development is available at
\url{https://github.com/cosecantai/upper-matching-conjecture}. It follows the proof given
here: the preliminaries of Section~\ref{sec:prelim}, the lemmas of
Sections~\ref{sec:interior} and~\ref{sec:few} leading to
Corollary~\ref{cor:localization}, the lemmas of Section~\ref{sec:fixed} leading to
Theorem~\ref{thm:fixed}, and the combination above. It also contains the computation of the
matching polynomial of $rK_{d,d}$, so that the formal statement of Theorem~\ref{thm:main}
compares the two numbers of matchings directly. The proof depends only on the three standard
axioms of Lean and Mathlib, namely \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

\subsection*{Use of AI tools}
The proof in this paper was obtained with cosecant.ai, an AI research agent, which proposed
the proof strategy and produced the argument. The agent cosecant.ai is a product of Coresource
AI, Inc., with which the authors are affiliated. Further AI assistance was used for the Lean
formalization and in preparing the manuscript. The authors directed the research and take
full responsibility for the content of the paper.

\end{document}